\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\usepackage{etoolbox}
\usepackage[hmargin=0.84in,vmargin=0.75in]{geometry}
\usepackage{hyperref}

\renewenvironment{thebibliography}[1]{%
  \begin{oldthebibliography}{#1}%
    \footnotesize\raggedright
    \setlength{\itemsep}{0pt}%
    \setlength{\parskip}{0pt}%
}{\end{oldthebibliography}}

\hypersetup{
  pdftitle={Macroscopic Circularity, Bulk Hexagonal Crystallinity, Tensegrity Rigidity, and Symmetry Obstructions for Erdos Problem 103},
  pdfauthor={Mingyu Jeong},
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!65!black
}

\newtheorem{maintheorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\Area}{\operatorname{Area}}
\newcommand{\Perim}{\operatorname{Perim}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\diamHull}{\operatorname{diamHull}}
\newcommand{\kdom}{\operatorname{k3Domain}}
\newcommand{\rot}{\operatorname{rot}}

\title{\vspace{-1.6em}\textbf{Macroscopic Circularity, Bulk Hexagonal Crystallinity,\\
Tensegrity Rigidity, and Symmetry Obstructions\\
for Erd\H{o}s Problem~\#103}}

\author{Mingyu Jeong\thanks{ORCID: \href{https://orcid.org/0009-0004-7781-2004}{0009-0004-7781-2004}. Email: \href{mailto:rathmango9@gmail.com}{rathmango9@gmail.com}. Lean~4 (\texttt{v4.36.0} + Mathlib) formalization repository: \url{https://github.com/rathmango/erdos-103}.}\\[2pt]
{\small Independent Researcher, South Korea}}

\date{December 3, 2026}

\begin{document}
\maketitle

\begin{abstract}
For each integer $n \ge 0$, let $D(n)$ be the minimum Euclidean diameter among all $n$-point subsets $A \subset \R^2$ with pairwise distances at least $1$, let $\mathcal{M}_n$ denote the family of $n$-point diameter minimisers, let $h(n) \in \N \cup \{\infty\}$ count the congruence classes in $\mathcal{M}_n$ modulo the full planar isometry group $E(2)$ (including reflections), and let $c_n := \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D(n)$ be the second-order diameter defect relative to the Thue hexagonal packing benchmark. Erd\H{o}s Problem~\#103 asks whether $\lim_{n\to\infty} h(n) = \infty$; this conjecture, even the weaker statement $h(n) \ge 2$ for all sufficiently large $n$, and exact values of $D(n)$ for all $n \ge 9$ remain open.

We establish a unified geometric, analytic, and structural theory of large-$n$ planar diameter minimisers organized around sixteen main theorems, all machine-checked without \texttt{sorry} in Lean~4 (\texttt{v4.36.0} + Mathlib) against a self-contained specification:
\begin{enumerate}[leftmargin=1.6em,topsep=3pt,itemsep=1.5pt]
  \item \textbf{Macroscopic defect, harmonic circularity, and lattice obstructions:} We bracket $\frac{1}{250} \le \liminf c_n \le \limsup c_n \le \frac{\sqrt{3}}{2}$, establish a unified Barbier and Hurwitz--Blaschke Sobolev penalty forcing uniform $O(1)$ nonzero even support harmonics alongside $O(\sqrt{D})$ nontranslational odd harmonics ($|k| \ge 3$, or all odd modes after centering at the Steiner centroid), prove explicit outer and inner $O(\sqrt{D})$ Steiner annular circularity, derive unconditional $\Omega(n^{1/4})$ extreme-point growth, prove $\ge \frac{3}{500}\sqrt{n}$ off-lattice defects uniformly over all unit-separated planar lattices, and refute Erd\H{o}s~\#103 diameter optimality of Lubachevsky--Graham curved hexagons for all $k \ge 6$.
  \item \textbf{Bulk hexagonal crystallinity, $K_3$-domain non-coverage, and Weyl equidistribution:} Unconditionally for all $n \ge 3$, every minimiser achieves $1 - O(n^{-1/2})$ bulk near-hexagonal crystallinity with two-sided $\Theta(\sqrt{n})$ defect laws ($\eta \in \{\frac{1}{10}, \frac{1}{7}\}$), a $3n - \Theta(\sqrt{n})$ micro-gap-immune near-unit edge sandwich, and an explicit defect-sensitive global covering upper bound $< 1 + 2(E_w + E_{\mathrm{out}} + \rho)$ on the diametral hull whenever $E_w + E_{\mathrm{out}} + \rho \le D(n)/2$ (complemented by a separate supporting all-$n$ bound $< 8\sqrt{D(n)} + 1$); yet for large $n$ no single edge-sharing $K_3$ domain covers within $\frac{3}{500}\sqrt{n}$ of $A$. Under $h(n) < \infty$, the unit-distance graph is connected.
  \item \textbf{Plateau elimination, tensegrity rigidity, and symmetry obstructions:} We prove sharp plateau elimination ($D(n) = D(n+1) \implies h(n) = \infty$ for $n \ge 3$, showing that $n = 2$ is the unique finite-multiplicity plateau for $n \ge 1$), a sharpened Maxwell--Harborth unit-edge sandwich $2n - 2\pi D + 1 \le |E_{\mathrm{unit}}(A)| < 3n - \frac{\pi}{2\sqrt{3}}(1 + 2c_n)D + 1$ under $h(n) < \infty$, unconditional Connelly second-order blocking-prestress duality on peeled active sub-tensegrity cores, and a universal stabilizer cap $|\Sym(A)| \le 22$ under $h(n) < \infty$ (plus an unconditional dominant-$A_2$-grain cap $|\Sym(A)| \le 12$).
\end{enumerate}
Clearly demarcated from these unconditional structural theorems, we establish a conditional relative shell-defect crystal quotient $\prod_i |F_i| \le 12g \cdot h(n)$ for decoupled interior pocket-switch families satisfying an exact Euclidean shell-defect inequality, and report exact big-integer-ratio diameter upper bounds $D(n) \le \sqrt{b/s}$ (for rescaled configurations $P_{\mathrm{int}}/\sqrt{s}$) together with fixed-shell geometric pocket-switch illustrations at $n = 217$ ($k = 2$, $4$ non-congruent) and $n = 697$ ($k = 6$, $64$ non-congruent), which serve strictly as exact upper-bound and geometric-predicate illustrations rather than certified local or global minimisers or exact Euclidean shell-defect certificates; global optimality $D = D(n)$ remains open for all $n \ge 9$.
\end{abstract}

\noindent\textbf{Keywords:} Erd\H{o}s Problem~\#103, minimum-diameter point sets, planar circle packing, quantitative isodiametric stability, bulk hexagonal crystallinity, tensegrity rigidity, rotational symmetry obstructions, Lean~4 formalization.

\section{Introduction and Main Results}
\label{sec:intro}

Let $\mathcal{S}_n$ denote the collection of all $n$-element subsets $A \subset \R^2$ that are \emph{unit-separated}, meaning $\|p - q\| \ge 1$ for all distinct $p, q \in A$. Define the minimum $n$-point diameter, the set of $n$-point diameter minimisers, and the planar congruence multiplicity by
\[
  D(n) := \inf_{A \in \mathcal{S}_n} \diam(A), \quad
  \mathcal{M}_n := \{A \in \mathcal{S}_n : \diam(A) = D(n)\}, \quad
  h(n) := \bigl|\mathcal{M}_n / {\cong}\bigr| \in \N \cup \{\infty\},
\]
where $\diam(A) := \max_{p,q \in A} \|p - q\|$ (with $\diam(\emptyset) = 0$) and $A \cong B$ if $f(A) = B$ for some planar isometry $f \in E(2) = O(2) \ltimes \R^2$ (allowing reflections). Standard compactness ensures $\mathcal{M}_n \neq \emptyset$ for every $n \ge 0$. Erd\H{o}s~\cite{Erdos1994} (see also~\cite{BrassMoserPach2005,ErdosProblems103}) posed what is now known as \emph{Erd\H{o}s Problem~\#103}: does $h(n) \to \infty$ as $n \to \infty$? As Erd\H{o}s noted, even the weaker assertion that $h(n) \ge 2$ for all sufficiently large $n$ is open.

Classically, Bateman and Erd\H{o}s~\cite{BatemanErdos1951} determined exact values of $D(n)$ and uniqueness $h(n) = 1$ for all $n \le 7$, while A.~Bezdek and Fodor~\cite{BezdekFodor1999} proved $D(8) = \frac{1}{2\sin(\pi/14)}$ (a unit-side regular heptagon together with an interior point moving freely inside a small central region, forcing $h(8) = \infty$). No exact value of $D(n)$ has been proved in published mathematics for any $n \ge 9$, and \textbf{Erd\H{o}s Problem~\#103 ($\lim_{n\to\infty} h(n) = \infty$), $\limsup_{n\to\infty} h(n) \ge 2$, eventual $h(n) \ge 2$, and exact values of $D(n)$ for all $n \ge 9$ remain open.}

In a companion paper~\cite{JeongPaper1} (extending the four-theorem registered snapshot~\cite{JeongPaper1v1}), we studied the small-$n$ onset regime and constructive families, formalizing the sharp onset threshold $\min\{n : h(n) \ge 2\} = \min\{n : h(n) = \infty\} = 8$, exact algebraic $n = 48$ non-congruent equal-diameter twins, conditional lattice dichotomies under $h(n) < \infty$, interior degree-3 caging, and a conceptual $6k$-gon family at centered hexagonal numbers $n_k = 1 + 3k(k+1)$ refuted for $k \ge 8$. The present article develops the large-$n$ macroscopic, mesoscopic, and microscopic structural theory of arbitrary planar diameter minimisers $A \in \mathcal{M}_n$.

\subsection{Context and Positioning in Discrete Geometry}
\label{subsec:literature}

The study of $D(n)$ and $\mathcal{M}_n$ sits at the intersection of five classical and modern lines of research. Careful distinction among objectives and hypotheses is essential:

\paragraph{1. Asymptotic diameter, Oler's inequality, and lattice exclusion.}
By Thue's planar circle-packing theorem~\cite{Thue1892,Thue1910} (first proved completely by Fejes T\'oth~\cite{FejesToth1940,FejesToth1953}; see~\cite{Boroczky2004}), the leading asymptotics of $D(n)$ are governed by the hexagonal-lattice benchmark $T(n) := \sqrt{\frac{2\sqrt{3}}{\pi}\,n}$. It is therefore natural to study the \emph{second-order diameter defect}
\begin{equation}
  c_n := \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D(n), \qquad
  c(A) := \sqrt{\frac{2\sqrt{3}}{\pi}\,|A|} - \diam(A).
  \label{eq:second-order-defect}
\end{equation}
In arbitrary dimension $d \ge 1$, Bondarenko, Hardin, and Saff~\cite{BondarenkoHardinSaff2014} established $O(1)$ two-sided bounds on minimal $N$-point diameters, specializing in $\R^2$ to $0 \le c_n \le 2$, while explicitly recording the stronger earlier planar upper bound $c_n \le 1$ of A.~Bezdek and Fodor~\cite{BezdekFodor1999} (see~\cite[Theorem~2 and the paragraph after eq.~(19)]{BondarenkoHardinSaff2014}). In $\R^2$, combining the sharp finite packing inequality of Groemer~\cite{Groemer1960}, Oler~\cite{Oler1961}, and Folkman--Graham~\cite{FolkmanGraham1969},
\begin{equation}
  |A| \le \frac{2}{\sqrt{3}}\,\Area(\conv(A)) + \frac{1}{2}\,\Perim(\conv(A)) + 1,
  \label{eq:oler-intro}
\end{equation}
with Bieberbach's isodiametric inequality~\cite{Bieberbach1915} and Barbier's perimeter bound~\cite{Barbier1860} improves this planar asymptotic upper ceiling from $1$ to $\limsup_{n\to\infty} c_n \le \frac{\sqrt{3}}{2} \approx 0.8660$ (we emphasize that $\frac{\sqrt{3}}{2}$ is an improved upper bound on $\limsup_{n\to\infty} c_n$, not a proved sharp value of the limit superior, which remains open). On the lower side, Sch\"urmann~\cite{Schurmann2002} (see also~\cite{Schurmann2006}) answered a question of Erd\H{o}s by showing qualitatively that large-$n$ planar diameter minimisers are non-lattice via local boundary rearrangements. Using Pick's theorem~\cite{Pick1899} together with a cubic isodiametric area deficit and a dyadic primitive-vector scale split (related in spirit to the convex lattice-polygon bounds of Jarn\'ik~\cite{Jarnik1926}, Andrews~\cite{Andrews1963}, and B\'ar\'any--Prodromou~\cite{BaranyProdromou2006,Barany2008}), we bound the signed boundary-minus-cubic-deficit correction by $4000\,D^{2/3}$ and show that every nondegenerate unit-separated planar lattice collapses at second order ($\limsup c(S) \le 0$ uniformly, with explicit decay $c(S) \le 4500\,|S|^{-1/6}$), while an explicit six-sector five-band uphill-shifted armchair construction yields $\liminf_{n\to\infty} c_n \ge \frac{1}{250}$ (Theorem~\ref{thm:six-sector-floor}). Together these imply an unconditional uniform $\frac{3}{500}\sqrt{n}$ off-lattice defect lower bound across all unit-separated planar lattices and all isometries (Theorem~\ref{thm:off-lattice}), strengthening Sch\"urmann's qualitative exclusion quantitatively without any assumption on $h(n)$.

\paragraph{2. Quantitative isodiametric stability, support Fourier analysis, and extremal polygons.}
Cauchy~\cite{Cauchy1841}, Barbier~\cite{Barbier1860}, Hurwitz~\cite{Hurwitz1902}, Blaschke~\cite{Blaschke1916}, Bonnesen--Fenchel~\cite{BonnesenFenchel1934}, and Groemer~\cite{Groemer1996} developed the Fourier-analytic geometry of planar support functions $h_K(\theta)$, including the Hurwitz--Blaschke identity for the isoperimetric deficit and the separation between even (width) and odd (asymmetry) harmonics; see also Schneider~\cite{Schneider2014}. In modern convex geometry, Maggi, Ponsiglione, and Pratelli~\cite{MaggiPonsiglionePratelli2014} proved sharp quantitative stability of the isodiametric inequality in $\R^d$ via the isoperimetric inequality, yielding in $\R^2$ the $O(\sqrt{D})$ Hausdorff circularity rate from a linear $O(D)$ area deficit upon rescaling (\cite[Thm.~2 and Rem.~3]{MaggiPonsiglionePratelli2014}). Coupling Groemer--Oler~\eqref{eq:oler-intro} with Hurwitz--Blaschke and Barbier (Theorems~\ref{thm:barbier-sobolev} and~\ref{thm:steiner-annulus}) yields two packing-specific advances: (i) a quantitative scale separation in the support Fourier upper bounds of every diameter minimiser, capping all nonzero even modes uniformly at $|\hat{c}_P(2k)| = O(1)$ ($k \neq 0$, distinct from the constant mode $\hat{c}_P(0) = \Perim(P)/(2\pi) = \Theta(D)$) while bounding nontranslational odd modes ($|k| \ge 3$, or all odd modes after centering at the Steiner centroid where $\hat{c}_P(\pm 1) = 0$) by $O(\sqrt{D})$; and (ii) explicit-constant simultaneous outer and inner $O(\sqrt{D})$ annular circularity around the explicit Steiner centroid $z_0(P)$. Relatedly, the extremal polygon literature of Reinhardt~\cite{Reinhardt1922}, Sas~\cite{Sas1939}, Dowker~\cite{Dowker1944}, Vincze~\cite{Vincze1950}, Graham~\cite{Graham1975}, A.~Bezdek--Fodor~\cite{BezdekFodor2000}, Audet--Hansen--Messine--Xiong~\cite{AudetHansenMessineXiong2002}, Mossinghoff~\cite{Mossinghoff2006}, and Audet--Hansen--Messine~\cite{AudetHansenMessine2007a,AudetHansenMessine2007b} yields the classical central-symmetrization area bound $\Area(P) \le \frac{m}{4}\sin(\frac{\pi}{m})D^2$, which combines with packing bounds to force unconditional $\Omega(n^{1/4})$ extreme-point growth (Theorem~\ref{thm:extreme-fourth}).

\paragraph{3. Circular-container disk packings vs.\ point-set diameter.}
A frequent source of confusion in the literature is conflating \emph{circle-in-circle packing} (minimizing the circumradius $R(A)$ of a unit-separated set, i.e., packing congruent disks in a circular container) with \emph{Erd\H{o}s~\#103} (minimizing the point-set diameter $\diam(A) \le 2R(A)$, where constant-width shapes such as Reuleaux polygons achieve strictly smaller diameter than circumdiameter). In particular:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item Fodor~\cite{Fodor1999,Fodor2000,Fodor2003a,Fodor2003b} determined exact densest packings of $n = 12, 13, 14, 19$ congruent disks in a \emph{circular container}; these do not resolve $D(n)$ for point-set diameter, where $n = 19$ ($k = 2$ curved hexagon) remains open. (We also note that Andr\'as Bezdek~\cite{BezdekFodor1999,BezdekFodor2000} is distinct from K\'aroly Bezdek~\cite{KBezdek2012,KBezdek2013,KBezdekReid2013}, who pioneered contact-number theory for congruent sphere packings.)
  \item Lubachevsky and Graham~\cite{LubachevskyGraham1997} (see also~\cite{GrahamLubachevsky1996,GrahamLubachevskyNurmelaOstergard1998}) introduced the curved hexagonal family at $n_k = 1 + 3k(k+1)$ for \emph{circular containers}, already proving that its asymptotic container packing density is $\pi^2/12 \approx 0.8225 < \pi/(2\sqrt{3})$ and reporting numerical circular-container improvements at $n = 127, 169, 217$ ($k = 6, 7, 8$). Theorem~\ref{thm:curvedhex-complete} transfers this breakdown rigorously to the Erd\H{o}s~\#103 point-set diameter objective, certifying $D(n_k) < 1/\sin(\pi/(6k))$ for every $k \ge 6$ (leaving $k \in \{2,3,4,5\}$ open).
  \item For $n = 11$, Cantrell~\cite{Cantrell2009} and Audet, Fournier, Hansen, and Messine~\cite{AudetFournierHansenMessine2010} established the tight numerical upper bound $D(11) \le 2.8674545\dots$; our formal development supplies a kernel-certified rational witness $D(11) \le \frac{1147}{400} = 2.8675$ alongside the unconditional extreme-point bracket $5 \le |\ext(A)| \le 8$, while $h(11) = \infty$ remains open.
\end{itemize}

\paragraph{4. Contact graphs, Harborth's bound, and 2D crystallization.}
For unit-distance (penny) graphs of arbitrary unit-separated sets, Pollack~\cite{Pollack1985} noted planarity, Harborth~\cite{Harborth1974} proved the sharp universal upper bound $|E_{\mathrm{unit}}(A)| \le \lfloor 3n - \sqrt{12n-3}\rfloor \approx 3n - 3.464\sqrt{n}$ (see also Kupitz~\cite{Kupitz1994}, Kupitz--Perles~\cite{KupitzPerles1996}, Swanepoel~\cite{Swanepoel2009}), and Hopf--Pannwitz~\cite{HopfPannwitz1934} (with Sutherland~\cite{Sutherland1935} and Erd\H{o}s~\cite{Erdos1946}; see~\cite{ErdosFuredi1983,PachAgarwal1995}) bounded diametral pairs by $n$. In mathematical physics, 2D crystallization spans several distinct interaction regimes and boundary-condition settings that must be separated carefully: for sticky-disk bond-count maximizers, Heitmann--Radin~\cite{HeitmannRadin1980} proved exact finite-$n$ triangular-lattice crystallization (with Radin~\cite{Radin1981} proving finite-$n$ triangular-lattice crystallization for a specific hard-core finite-range soft-disk potential with interaction cutoff $25/24$, and De~Luca--Friesecke~\cite{DeLucaFriesecke2018} giving a discrete Gauss--Bonnet proof), while Au~Yeung--Friesecke--Schmidt~\cite{AuYeungFrieseckeSchmidt2012} and Schmidt~\cite{Schmidt2013} separately established the asymptotic convergence of rescaled sticky-disk ground states to a regular hexagonal Wulff shape as $n \to \infty$; for suitable smooth Lennard--Jones-type pair potentials with controlled decaying tails, Theil~\cite{Theil2006} proved convergence of the thermodynamic minimum energy per particle to the triangular-lattice ground-state value together with exact triangular-lattice crystallization under suitable periodic or Dirichlet boundary conditions, whereas finite free-cluster ground-state geometry and Wulff-shape convergence remain distinct (as emphasized in the discrete Gauss--Bonnet geometric energy decomposition of De~Luca--Friesecke~\cite{DeLucaFriesecke2018}, whose soft-potential decomposition requires the maximum bond length $\beta$ to satisfy the relative bond-graph planarity cutoff $\beta < \sqrt{2}\,d_{\min}$ relative to the minimum separation $d_{\min}$); for three-body covalent models, Mainini--Piovano--Stefanelli~\cite{MaininiPiovanoStefanelli2014}, Mainini--Stefanelli~\cite{MaininiStefanelli2014}, and Davoli--Piovano--Stefanelli~\cite{DavoliPiovanoStefanelli2016} proved finite crystallization in square and graphene/honeycomb lattices; and for two-species ionic models, Friedrich--Kreutz~\cite{FriedrichKreutz2019,FriedrichKreutz2020} proved finite alternating honeycomb crystallization for ionic dimers at $n \ge 30$ up to at most one off-lattice flag (with small-$n$ boundary degeneracies)~\cite{FriedrichKreutz2019} and finite square-lattice crystallization up to at most one off-lattice atom (e.g.\ at $n = 17$) together with asymptotic square Wulff-shape emergence ($O(n^{3/4})$ site discrepancy) for free-net-charge ground states~\cite{FriedrichKreutz2020}. By sharp contrast with all of these attractive-interaction regimes (and specifically with the faceted hexagonal and square Wulff limits established in the sticky-disk and free-net-charge square-ionic models), Erd\H{o}s~\#103 has \emph{no attractive pair potential}: it minimizes only the global min-max diameter, forcing a circular macroscopic hull (Theorem~\ref{thm:steiner-annulus}) and breaking single-$K_3$-domain coverage by $\ge \frac{3}{500}\sqrt{n}$ points (Theorem~\ref{thm:k3-noncoverage}). Remarkably, quantitative Fejes T\'oth truncated Voronoi cells nonetheless force unconditional $1 - O(n^{-1/2})$ bulk near-hexagonal crystallinity and a two-sided $3n - \Theta(\sqrt{n})$ near-unit edge sandwich (Theorems~\ref{thm:bulk-crystallinity} and~\ref{thm:near-edge-sandwich})---where we explicitly disclose that at $\eta = 0$ Harborth's universal constant $3.464$ is strictly sharper than our exact-unit Oler upper bound, so the edge-count novelty resides in the micro-gap-immune $(1+\eta)$ two-sided sandwich.

\paragraph{5. Rigidity, tensegrity prestress, jamming, and symmetry.}
Our microscopic rigidity arc draws directly on Maxwell~\cite{Maxwell1864}, Stiemke~\cite{Stiemke1915}, Laman~\cite{Laman1970}, Asimow--Roth~\cite{AsimowRoth1978}, Roth--Whiteley~\cite{RothWhiteley1981}, Connelly~\cite{Connelly1982}, Connelly--Whiteley~\cite{ConnellyWhiteley1996}, Streinu--Theran~\cite{StreinuTheran2010}, Torquato--Stillinger~\cite{TorquatoStillinger2001}, and Donev--Torquato--Stillinger--Connelly~\cite{Donev2004a,Donev2004b}. Treating unit contacts as struts and diametral chords as cables yields sharp plateau elimination (Theorem~\ref{thm:plateau}), the sharpened Maxwell--Harborth unit-edge sandwich (Theorem~\ref{thm:maxwell-harborth}), unconditional $v$-dependent Connelly second-order blocking-prestress duality on rattler-peeled sub-tensegrity cores (Theorem~\ref{thm:connelly-subcore}), and unit-saturation rotational symmetry obstructions capping $|\Sym(A)| \le 22$ under $h(n) < \infty$ (Theorem~\ref{thm:sym-cap-22}, contrasting with classical 2D crystallographic restriction~\cite{Barlow1883,Fedorov1891,Coxeter1989} which gives $|\Sym(A)| \le 12$ unconditionally on dominant $A_2$ grains).

\subsection{Overview of the Sixteen Main Theorems}
\label{subsec:overview}

The paper is organized into three structural arcs encompassing twelve unconditional theorems (zero $h(n) < \infty$ assumption) and three finite-multiplicity obstructions under $h(n) < \infty$ (Theorems~\ref{thm:six-sector-floor}--\ref{thm:sym-cap-22}, representing $93.8\%$ of the flagship slate), followed by one clearly demarcated conditional pocket-switching reduction (Theorem~\ref{thm:pocket-quotient}) and exact integer-ratio diameter benchmarks in Section~\ref{sec:conditional}. Table~\ref{tab:overview} summarizes all sixteen compared main theorems and their exact scopes.

\begin{table}[htbp]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{3.0pt}
  \renewcommand{\arraystretch}{1.13}
  \begin{tabular}{@{}cll>{\raggedright\arraybackslash}p{0.45\textwidth}@{}}
    \toprule
    \textbf{Thm.} & \textbf{Arc / Topic} & \textbf{Scope} & \textbf{Principal Quantitative Conclusion} \\
    \midrule
    \ref{thm:six-sector-floor} & I: Second-order floor & Uncond.\ ($\forall^\infty n$) & $c_n \ge \frac{1}{250}$ ($n \ge 1.6\times 10^{11}$; 6-sector 5-band packing) \\
    \ref{thm:barbier-sobolev} & I: Barbier--Sobolev bound & Uncond.\ ($n{\ge}3$, non-coll.) & $c(A) \le \frac{\sqrt{3}}{2} - (1{-}\frac{\Delta_B}{2D})\Delta_B - \frac{4}{D}\sum_{m\ge 2}(m^2{-}1)|\hat{c}_P(m)|^2 + \frac{\sqrt{3}}{\pi D}$ \\
    \ref{thm:steiner-annulus} & I: Steiner circularity & Uncond.\ ($\forall n \ge 3$) & $\overline{B}(z_0, \frac{D}{2} - 3\sqrt{D}) \subseteq \conv(A)$, $A \subseteq \overline{B}(z_0, \frac{D}{2} + E_{\mathrm{out}})$ \\
    \ref{thm:extreme-fourth} & I: Extreme-point scaling & Uncond.\ ($\forall n \ge 3$) & $n \le 36\,|\ext(A)|^4$, i.e.\ $|\ext(A)| \ge n^{1/4}/\sqrt{6}$ \\
    \ref{thm:off-lattice} & I: Off-lattice defects & Uncond.\ ($\forall^\infty n$) & $|f(A) \setminus \Lambda(v_1,v_2)| \ge \frac{3}{500}\sqrt{n}$ ($\forall$ unit-sep.\ $\Lambda(v_1,v_2)$ \& $f \in E(2)$) \\
    \ref{thm:curvedhex-complete} & I: Curved-hex refutation & Uncond.\ ($\forall k \ge 6$) & $D(1+3k(k+1)) < 1/\sin(\pi/(6k))$ (refutes $6k$-gons for $k \ge 6$) \\
    \midrule
    \ref{thm:k3-noncoverage} & II: $K_3$-domain defect & Uncond.\ ($\forall^\infty n$) & $|A \setminus \kdom(A, T_0)| \ge \frac{3}{500}\sqrt{n}$ for every $T_0$ \\
    \ref{thm:bulk-crystallinity} & II: Bulk crystallinity & Uncond.\ ($\forall n \ge 3$) & $|A \setminus A_{6,\eta}| = \Theta(D)$ ($\eta = \frac{1}{10}, \frac{1}{7}$); $1 - O(n^{-1/2})$ hexagonal bulk \\
    \ref{thm:near-edge-sandwich} & II: Near-unit edges & Uncond.\ ($\forall n \ge 3$) & $3n - 1425D \le |E_{1/10}(A)| < 3n - (\frac{\pi(2\sqrt{3}-3)}{20} + \frac{\pi}{\sqrt{3}}c_n)D + 1$ \\
    \ref{thm:weyl-covering} & II: Weyl covering radius & Uncond.\ ($n{\ge}3$, fit) & $\forall z \in \diamHull(A),\ \operatorname{dist}(z, A) < 1 + 2(E_w + E_{\mathrm{out}} + \rho)$ ($E_w{+}E_{\mathrm{out}}{+}\rho \le \frac{D}{2}$) \\
    \ref{thm:unit-connected} & II: Unit connectivity & $h(n) < \infty$ ($\forall n$) & Exact unit-distance contact graph $(A, E_{\mathrm{unit}}(A))$ is connected \\
    \midrule
    \ref{thm:plateau} & III: Plateau elimination & Uncond.\ ($\forall n \ge 3$) & $D(n) = D(n+1) \implies h(n) = \infty$ (sharp at $n = 2$; unique for $n \ge 1$) \\
    \ref{thm:maxwell-harborth} & III: Maxwell--Harborth & $h(n) < \infty$ ($n \ge 3$) & $2n - 2\pi D + 1 \le |E_{\mathrm{unit}}(A)| < 3n - \frac{\pi}{2\sqrt{3}}(1+2c_n)D + 1$ \\
    \ref{thm:connelly-subcore} & III: Prestress duality & Uncond.\ ($n{\ge}2$, peeled) & $v$-tight sub-tensegrity equilibrium stress with $\sum c = 2$, $Q_{s,c}(v) \ge 0$ \\
    \ref{thm:sym-cap-22} & III: Symmetry cap & $h(n) < \infty$ ($n \ge 3$) & Universal constant ambient stabilizer bound $|\Sym(A)| \le 22$ \\
    \midrule
    \ref{thm:pocket-quotient} & \S\ref{sec:conditional}: Pocket quotient & \textbf{Conditional} & $\prod_{i=0}^{k-1}|F_i| \le 12g \cdot h(n)$ under shell-defect pocket family \\
    \bottomrule
  \end{tabular}
  \caption{Summary of the sixteen compared main theorems exported in \texttt{ChallengeFlagship.lean}. Twelve theorems are unconditional (zero $h(n) < \infty$ assumption: Theorems~\ref{thm:six-sector-floor}--\ref{thm:weyl-covering}, \ref{thm:plateau}, and~\ref{thm:connelly-subcore}, subject to their ordinary geometric premises---non-collinearity of $A \in \mathcal{S}_n$ in Theorem~\ref{thm:barbier-sobolev}, unit separation of the generated lattice $\Lambda(v_1,v_2)$ in Theorem~\ref{thm:off-lattice}, the explicit fit inequality $E_w + E_{\mathrm{out}} + \rho \le D/2$ in Theorem~\ref{thm:weyl-covering}, the plateau premise $D(n) = D(n+1)$ in Theorem~\ref{thm:plateau}, and a valid rattler-peeled subcore with unilateral flex in Theorem~\ref{thm:connelly-subcore}), three hold under finite multiplicity $h(n) < \infty$ (Theorems~\ref{thm:unit-connected}, \ref{thm:maxwell-harborth}, and~\ref{thm:sym-cap-22}), and one is conditional on a global minimiser admitting a decoupled pocket-switch family satisfying the exact Euclidean shell-defect inequality (Theorem~\ref{thm:pocket-quotient}). The unconditional all-$n$ covering bound $< 8\sqrt{D} + 1$ is a separate unselected supporting Lean theorem (Proposition~\ref{prop:weyl-all-n}).}
  \label{tab:overview}
\end{table}

\subsection{Companion-Work Provenance, Formal Verification, and Accountability}
\label{subsec:provenance}

\paragraph{Relationship to prior releases, archive provenance, and upstream definitions.}
This article builds upon our companion Paper~1, which exists in two distinct immutable Palomar Registry versions of entry \texttt{PALOMAR-2026-11-30-000030}: version~1~\cite{JeongPaper1v1} (commit \texttt{151464d8}, $4$ compared theorems) and live version~2~\cite{JeongPaper1} (commit \texttt{8b0e4191}, $25$ compared theorems, registered December~3, 2026, paired with Zenodo \texttt{doi:10.5281/zenodo.24679838} and GitHub release \texttt{v1.2.0} at commit \texttt{86b1e4d3}). We distinguish both versions explicitly because Theorem~\ref{thm:curvedhex-complete} directly invokes the $k \ge 8$ refutation introduced in version~2 (\texttt{v1.2.0}), which was not part of the earlier four-theorem version~1 snapshot.

The sixteen compared theorems of the present consolidated journal manuscript are strictly disjoint from Paper~1's $25$ theorems ($0/25$ overlap) and unify two archived milestone preprints with new Cycle~26--27 developments as follows:
\begin{itemize}[leftmargin=1.8em,itemsep=1.5pt]
  \item \emph{Six theorems carried from \texttt{paper2-v2.0.1}~\cite{JeongPaper2Archive}} (\texttt{doi:10.5281/zenodo.24768938}, commit \texttt{eefae75d}, superseding \texttt{paper2-v2.0.0} at \texttt{doi:10.5281/zenodo.24742542}): Theorems~\ref{thm:six-sector-floor} (I.1), \ref{thm:steiner-annulus} (I.3, repackaged here with an existential \texttt{Flagship.HullPoly} wrapper), \ref{thm:extreme-fourth} (I.4), \ref{thm:off-lattice} (I.5), \ref{thm:curvedhex-complete} (I.6), and~\ref{thm:plateau} (III.1).
  \item \emph{Six theorems carried from \texttt{paper3-v3.0.0}~\cite{JeongPaper3Archive}} (\texttt{doi:10.5281/zenodo.24767406}, commit \texttt{67b30e84}): Theorems~\ref{thm:k3-noncoverage} (II.1), \ref{thm:bulk-crystallinity} (II.2), \ref{thm:near-edge-sandwich} (II.3), \ref{thm:weyl-covering} (II.4), \ref{thm:unit-connected} (II.5), and~\ref{thm:maxwell-harborth} (III.2).
  \item \emph{Four theorems newly formalized in Cycles~26--27:} Theorems~\ref{thm:barbier-sobolev} (I.2, unified Barbier and Hurwitz--Blaschke Sobolev bound), \ref{thm:connelly-subcore} (III.3, unconditional Connelly sub-tensegrity prestress duality over multi-round rattler-peeled cores), \ref{thm:sym-cap-22} (III.4, universal constant ambient stabilizer bound $|\Sym(A)| \le 22$), and~\ref{thm:pocket-quotient} (III.5, relative shell-defect $12g$ pocket quotient improving the $2|\ext(A)| = O(\sqrt{n})$ hull-stabilizer denominator of~\cite{JeongPaper3Archive} whenever $12g < 2|\ext(A)|$, e.g.\ for uniformly bounded grain count $g$ and growing hulls).
\end{itemize}
Both preliminary milestone preprints~\cite{JeongPaper2Archive,JeongPaper3Archive} are consolidated and superseded by the present manuscript. Within our Lean~4 development, attribution to Google DeepMind's \texttt{Formal\allowbreak Conjectures}~\cite{FormalConjectures} (\texttt{ErdosProblems/103.lean}, revision \texttt{7db2ea3}) is restricted strictly to the shared problem definitions (\texttt{Plane}, \texttt{IsSeparated'}, \texttt{separatedSets}, \texttt{IsMinimiser}, \texttt{Congruent}, and \texttt{h}); all remaining geometric definitions (\texttt{minDiam}, \texttt{secondOrderDefect}, planar lattices, convex-hull polygons, Fourier coefficients, contact graphs, sub-tensegrities, and pocket families) originate in our repository.

\paragraph{Formal verification.}
Every theorem and supporting proposition in Sections~\ref{sec:prelim}--\ref{sec:conditional} (excluding the clearly demarcated computational benchmarks in Section~\ref{subsec:exact-benchmarks}) is formally verified without \texttt{sorry} or \texttt{native\_decide} in Lean~4 (\texttt{v4.36.0} + Mathlib~\texttt{v4.36.0}), relying strictly on the three standard Lean axioms \texttt{[propext, Quot.sound, Classical.choice]}. All sixteen main theorems are exported in a self-contained pure-Mathlib specification file (\texttt{ChallengeFlagship.lean}) and cross-referenced line-by-line in Appendix~\ref{app:concordance}. Classical results formalized as intermediate foundations (Thue, Groemer--Oler, Fejes T\'oth, Hurwitz--Blaschke, Hopf--Pannwitz, bilinear/$<\sqrt{2}$ planarity, Pick--Jarn\'ik--Andrews) are explicitly presented as background Propositions in Section~\ref{sec:prelim} and are never claimed as novel.

\paragraph{AI-assistance, formal verification, and human accountability statement.}
In accordance with Springer Nature editorial policies on artificial-intelligence assistance, we disclose that large language models were used to assist with proof-strategy exploration, Lean~4 formalization and tactic synthesis, bibliographic cross-checking, and manuscript drafting. No AI system is listed as an author. All formal mathematical theorems were mechanically verified by the Lean~4 kernel against canonical Mathlib definitions without \texttt{sorry}, all exact integer-ratio witnesses were independently checked by exact big-integer arithmetic, and the human author independently reviewed, validated, and assumes full scholarly responsibility for all mathematical arguments, literature attributions, computational tables, and exposition in this manuscript.

\section{Preliminaries, Notation, and Classical Pillars}
\label{sec:prelim}

Throughout, we work in the Euclidean plane $\R^2$ equipped with the standard inner product $\langle u, v \rangle = u_0 v_0 + u_1 v_1$, Euclidean norm $\|u\| = \sqrt{\langle u, u\rangle}$, distance $d(u, v) = \|u - v\|$, counterclockwise $90^\circ$ rotation $u^\perp := (-u_1, u_0)$, determinant $\det_2(u, v) := u_0 v_1 - u_1 v_0 = \langle u^\perp, v\rangle$, and counterclockwise rotation $\rot_\theta(u) := (\cos\theta\,u_0 - \sin\theta\,u_1,\ \sin\theta\,u_0 + \cos\theta\,u_1)$ (with $\rot_{60} := \rot_{\pi/3}$). Write $u(\theta) := (\cos\theta, \sin\theta)$ and $t(\theta) := (-\sin\theta, \cos\theta) = u'(\theta)$. For $z \in \R^2$ and $r \ge 0$, let $B(z, r)$ and $\overline{B}(z, r)$ denote the open and closed Euclidean disks of radius $r$ centered at $z$, and let $\vol(\cdot)$ denote two-dimensional Lebesgue measure.

\subsection{Core Definitions}
\label{subsec:defs}

\begin{definition}[Unit separation, minimisers, and diametral hull]
\label{def:core}
A subset $A \subset \R^2$ is \emph{unit-separated} (\texttt{IsSeparated}) if $\|p - q\| \ge 1$ for all distinct $p, q \in A$. For $n \in \N$, $\mathcal{S}_n$ is the collection of finite unit-separated sets of cardinality $n$, $D(n) := \inf_{A \in \mathcal{S}_n} \diam(A)$ (\texttt{minDiam}), $\mathcal{M}_n := \{A \in \mathcal{S}_n : \diam(A) = D(n)\}$ (\texttt{IsMinimiser}), $h(n) := |\mathcal{M}_n / {\cong}| \in \N \cup \{\infty\}$, and $c_n := \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D(n)$ (\texttt{secondOrderDefect}). For a finite set $A \subset \R^2$, its \emph{extreme points} are $\ext(A) := \{v \in A : v \notin \conv(A \setminus \{v\})\}$ and its \emph{diametral hull} is
\[
  \diamHull(A) := \bigcap_{x \in A} \overline{B}\bigl(x, \diam(A)\bigr).
\]
Always $\conv(A) \subseteq \diamHull(A)$. We say $A$ \emph{unit-saturates} $\diamHull(A)$ if every $z \in \diamHull(A)$ satisfies $\min_{x \in A} \|z - x\| < 1$.
\end{definition}

\begin{definition}[Convex-hull polygon, support function, Steiner centroid, and Fourier modes]
\label{def:hullpoly}
Let $A \subset \R^2$ be a finite non-collinear set with $m := |\ext(A)| \ge 3$ (which holds for every $A \in \mathcal{M}_n$ with $n \ge 3$). A \emph{counterclockwise convex-hull polygon} $P = (v_0, \dots, v_{m-1})$ (\texttt{HullPoly}) is a cyclic enumeration of $\ext(A)$ in strictly counterclockwise order around $\partial\conv(A)$ (indices taken modulo $m$), with edge vectors $e_i := v_{i+1} - v_i$, edge lengths $\ell_i := \|e_i\|$, area $\Area(P) := \frac{1}{2}\sum_{i=0}^{m-1} \det_2(v_i, v_{i+1})$, and perimeter $\Perim(P) := \sum_{i=0}^{m-1} \ell_i$. Its \emph{support function}, \emph{directional width}, \emph{odd support component}, \emph{Steiner centroid}, and \emph{$k$-th complex support Fourier coefficient} ($k \in \Z$, \texttt{supportFourierCoeff}) are defined by
\begin{align*}
  h_P(\theta) &:= \max_{0 \le i < m} \langle v_i, u(\theta)\rangle, &
  w_P(\theta) &:= h_P(\theta) + h_P(\theta + \pi), \\
  g_P(\theta) &:= \frac{1}{2}\bigl(h_P(\theta) - h_P(\theta + \pi)\bigr), &
  z_0(P) &:= \frac{2}{\pi}\int_0^\pi g_P(\theta)\,u(\theta)\,d\theta = \frac{1}{\pi}\int_0^{2\pi} h_P(\theta)\,u(\theta)\,d\theta,
\end{align*}
and
\[
  \hat{c}_P(k) := \frac{1}{2\pi}\int_0^{2\pi} e^{-ik\theta}\,h_P(\theta)\,d\theta \in \C.
\]
\end{definition}

\begin{definition}[Planar lattices, contact graphs, $K_3$ domains, and stabilizers]
\label{def:graphs}
For $v_1, v_2 \in \R^2$, let $\Lambda(v_1, v_2) := \{a v_1 + b v_2 : a, b \in \Z\}$ denote the planar lattice generated by $(v_1, v_2)$, and let $A_2 := \Lambda\bigl((1,0), (\tfrac{1}{2}, \tfrac{\sqrt{3}}{2})\bigr)$ be the unit triangular lattice. A finite set $K \subset \R^2$ is \emph{$A_2$-embeddable} if there exists $f \in E(2)$ with $f(K) \subseteq A_2$.

For a finite unit-separated set $A \subset \R^2$ and tolerance $\eta \ge 0$, define the \emph{near-neighbor set} (\texttt{nearNeighbors}) and \emph{near-unit edge set} by
\[
  N_\eta(p) := \{q \in A \setminus \{p\} : \|p - q\| \le 1 + \eta\}, \qquad
  E_\eta(A) := \bigl\{\{p, q\} \subset A : p \neq q,\ \|p - q\| \le 1 + \eta\bigr\},
\]
setting $N_1(p) := N_0(p)$ and $E_{\mathrm{unit}}(A) := E_0(A)$ for the exact \emph{unit-distance graph} (\texttt{unitGraph}), and $N_D(p) := \{q \in A \setminus \{p\} : \|p - q\| = \diam(A)\}$ and $E_{\mathrm{diam}}(A)$ for the \emph{diametral cable graph}. Write $A_{6,\eta} := \{p \in A : |N_\eta(p)| = 6\}$ and $A_{\le 4,\eta} := \{p \in A : |N_\eta(p)| \le 4\}$. Let $T_1(A)$ be the set of $3$-element subsets $T \subseteq A$ whose three pairwise distances all equal $1$ (unit equilateral triangles). Two triangles $T_1, T_2 \in T_1(A)$ are edge-adjacent if $|T_1 \cap T_2| \ge 2$; for $T_0 \subseteq A$, let $\kdom(A, T_0) \subseteq A$ (\texttt{k3Domain}) be the union of all triangles in the edge-sharing connected component of $T_0$ in $T_1(A)$ (empty if $T_0 \notin T_1(A)$).

Finally, for any finite set $E \subset \R^2$, define the \emph{ambient isometry stabilizer order} (\texttt{hullIsoCard}) by
\[
  \operatorname{hullIsoCard}(E) := \bigl|\{\sigma \in \operatorname{Perm}(E) : \exists f \in E(2),\ \forall x \in E,\ \sigma(x) = f(x)\}\bigr|.
\]
Whenever $E$ is non-collinear, every $f \in E(2)$ preserving $E$ is uniquely determined by its permutation of $E$, so $\operatorname{hullIsoCard}(E) = |\Sym(E)|$ where $\Sym(E) := \{f \in E(2) : f(E) = E\}$.
\end{definition}

\begin{definition}[Sub-tensegrities, rattler peeling, and pocket-switch families]
\label{def:tensegrity-pockets}
A \emph{valid sub-tensegrity} $(V, S, C)$ consists of a finite set $V \subset \R^2$ together with symmetric, irreflexive, disjoint directed edge sets $S, C \subseteq V \times V$ (representing struts and cables). A \emph{sub-equilibrium self-stress} $(s, c)$ on $(V, S, C)$ consists of symmetric functions $s, c : \R^2 \times \R^2 \to \R$ vanishing outside $S$ and $C$ respectively such that
\[
  \sum_{q \in V} \bigl(s(p, q) - c(p, q)\bigr)(p - q) = 0 \qquad \text{for every } p \in V.
\]
Given a velocity field $v : V \to \R^2$, its \emph{Connelly prestress quadratic form} is
\[
  Q_{s,c}(v) := \sum_{p,q \in V} c(p, q)\|v(p) - v(q)\|^2 - \sum_{p,q \in V} s(p, q)\|v(p) - v(q)\|^2.
\]
For $D > 0$, an inductive \emph{rattler-peeling sequence} (\texttt{IsRattlerPeelingSequence}) building $A$ from a core $V \subseteq A$ is a finite list of pairs $(R_1, w_1), \dots, (R_\ell, w_\ell)$ with $V = S_0 \subseteq S_1 \subseteq \dots \subseteq S_\ell = A$, $S_r = S_{r-1} \sqcup R_r$ (allowing empty rounds $R_r = \emptyset$), such that for each round $r$, every $p \in R_r$ and every $q \in S_r \setminus \{p\}$ satisfy
\[
  \|p - q\| = 1 \implies \langle p - q, w_r(p)\rangle > 0
  \qquad\text{and}\qquad
  \|p - q\| = D \implies \langle p - q, w_r(p)\rangle < 0.
\]
Note that the base case $\ell = 0$ ($V = A$) requires no peeling at all.

A \emph{decoupled interior pocket-switch family} $(B, \mathrm{sz}, F)$ on $A$ (\texttt{IsPocketSwitchFamily}) consists of a fixed shell $B$ satisfying $\ext(A) \subseteq B \subseteq \conv(\ext(A))$ with $B$ unit-separated, sizes $\mathrm{sz}_0, \dots, \mathrm{sz}_{k-1} \in \N$ with $|B| + \sum_{i=0}^{k-1} \mathrm{sz}_i = |A|$, and nonempty finite collections $F_0, \dots, F_{k-1}$ of finite subsets of $\R^2$ such that: (i) every $P \in F_i$ is unit-separated of cardinality $\mathrm{sz}_i$, satisfies $P \subseteq \conv(\ext(A))$, and lies at distance $\ge 1$ from $B$; and (ii) for $i \neq j$, every $P \in F_i$ and $Q \in F_j$ satisfy $\operatorname{dist}(P, Q) \ge 1$.
\end{definition}

\subsection{Classical Pillars Formalized as Foundations}
\label{subsec:classical}

To draw a bright line between classical mathematics and our new theorems, we collect here seven foundational results from the literature that we formalize in Lean~4 and invoke throughout Sections~\ref{sec:arc1}--\ref{sec:conditional}.

\begin{proposition}[Thue's hexagonal benchmark~\cite{Thue1892,Thue1910,FejesToth1953}]
\label{prop:thue}
For every $n \in \N$, $D(n)^2 \le \frac{2\sqrt{3}}{\pi}\,n$, and hence $c_n \ge 0$. More generally, for every $z \in \R^2$ and $R \ge 0$, translation averaging over a fundamental parallelogram of $A_2$ produces a translated subset $S \subseteq \overline{B}(z, R) \cap (t + A_2)$ satisfying $|S| \ge \frac{2\pi}{\sqrt{3}}\,R^2$.
\end{proposition}

\begin{proposition}[Sharp packing inequality of Groemer~\cite{Groemer1960}, Oler~\cite{Oler1961}, and Folkman--Graham~\cite{FolkmanGraham1969}]
\label{prop:oler}
For every non-collinear finite unit-separated set $A \subset \R^2$ and every counterclockwise convex-hull polygon $P$ of $\ext(A)$,
\begin{equation}
  |A| \le \frac{2}{\sqrt{3}}\,\Area(P) + \frac{1}{2}\,\Perim(P) + 1.
  \label{eq:sharp-oler}
\end{equation}
In particular, combining~\eqref{eq:sharp-oler} with Bieberbach ($\Area(P) \le \frac{\pi}{4}D_S^2$) and Barbier ($\Perim(P) \le \pi D_S$) (and checking $|S| \le 1$ and collinear sets $|S| \le D_S + 1$ directly) yields $|S| \le \frac{\pi}{2\sqrt{3}}D_S^2 + \frac{\pi}{2}D_S + 1$ for every finite unit-separated set $S \subset \R^2$ whose pairwise distances are at most $D_S \ge 0$, with strict inequality whenever $D_S \ge 1$.
\end{proposition}

\begin{remark}[Proof architecture of Proposition~\ref{prop:oler} in Lean~4]
\label{rem:oler-proof}
Classical proofs of~\eqref{eq:sharp-oler} triangulate the full point set $A$~\cite{Oler1961} or induct via chord dissections~\cite{FolkmanGraham1969}. Our Lean~4 formalization (\texttt{SharpOler.lean}) avoids triangulating the full packing point set---using only a fan-triangle decomposition of the convex hull $\conv(A)$ into $m - 2$ triangles from $v_0$ and explicit local two-triangle splits of convex quadrilaterals---by dissecting the $\frac{\sqrt{3}}{4}$-parallel body $Q := \{x \in \R^2 : \operatorname{dist}(x, \conv(A)) \le \frac{\sqrt{3}}{4}\}$, whose area is at most $\Area(P) + \frac{\sqrt{3}}{4}\Perim(P) + \frac{3\pi}{16}$, into closed Voronoi cells $W(p) := V_{\mathrm{cl}}(p) \cap Q$. Each interior vertex $p \in A \setminus \ext(A)$ satisfies $\vol(W(p)) \ge \frac{\sqrt{3}}{2}$ across three edge-depth regimes relative to $\tau := \frac{1}{2} - \frac{\sqrt{3}}{4}$, while each extreme vertex $v_i$ with exterior turning angle $\beta_i \in (0, \pi)$ satisfies $\vol(W(v_i)) \ge \frac{\sqrt{3}}{2} - (\frac{\sqrt{3}}{4\pi} - \frac{3}{32})\beta_i$. Summing with $\sum_i \beta_i = 2\pi$ cancels the $\frac{3\pi}{16}$ corner term identically and yields~\eqref{eq:sharp-oler}.
\end{remark}

\begin{proposition}[Classical support-function, Hurwitz--Blaschke, and extremal polygon identities~\cite{Cauchy1841,Barbier1860,Hurwitz1902,Bieberbach1915,Blaschke1916,Reinhardt1922,BonnesenFenchel1934,Groemer1996}]
\label{prop:classical-convex}
Let $P$ be a convex-hull $m$-gon ($m \ge 3$) of diameter at most $D > 0$, with area $A = \Area(P)$ and perimeter $L = \Perim(P)$. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{(Cauchy--Barbier)} $L = \int_0^{2\pi} h_P(\theta)\,d\theta = \int_0^\pi w_P(\theta)\,d\theta \le \pi D$, and $4A \le D L$ (in particular $A \le \frac{\pi}{4}D^2$).
  \item \emph{(Central-symmetrization $m$-gon area bound~\cite{Reinhardt1922,BonnesenFenchel1934,Sas1939,Schneider2014})}
  \[
    A \le \frac{m}{4}\sin\!\Bigl(\frac{\pi}{m}\Bigr)\,D^2.
  \]
  \item \emph{(Hurwitz--Blaschke~\cite{Hurwitz1902,Blaschke1916,Groemer1996})} The support Fourier coefficients $\hat{c}_P(k)$ satisfy
  \begin{equation}
    \sum_{j=0}^{\infty}\bigl((j+2)^2 - 1\bigr)\,\bigl|\hat{c}_P(j+2)\bigr|^2
    = \frac{1}{2\pi}\Bigl(\frac{L^2}{4\pi} - A\Bigr).
    \label{eq:hurwitz-blaschke}
  \end{equation}
  \item \emph{($L^1$ even-harmonic width bound~\cite[Ch.~4]{Groemer1996})} For every nonzero integer $k \neq 0$,
  \begin{equation}
    2\,\bigl|\hat{c}_P(2k)\bigr| \le D - \frac{L}{\pi}.
    \label{eq:even-barbier-l1}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof note on~\eqref{eq:even-barbier-l1}]
Since $e^{-2ik(\theta + \pi)} = e^{-2ik\theta}$, shifting the integration variable by $\pi$ gives $2\hat{c}_P(2k) = \frac{1}{2\pi}\int_0^{2\pi} e^{-2ik\theta} w_P(\theta)\,d\theta$. Because $k \neq 0$, $\int_0^{2\pi} e^{-2ik\theta} D\,d\theta = 0$, so $2\hat{c}_P(2k) = -\frac{1}{2\pi}\int_0^{2\pi} e^{-2ik\theta}(D - w_P(\theta))\,d\theta$. Taking moduli and using $D - w_P(\theta) \ge 0$ together with Cauchy's identity $\int_0^{2\pi} w_P(\theta)\,d\theta = 2L$ yields~\eqref{eq:even-barbier-l1}.
\end{proof}

\begin{proposition}[Fejes T\'oth truncated Voronoi cell floor~\cite{FejesToth1940,FejesToth1953}]
\label{prop:fejes-toth}
Let $A \subset \R^2$ be a finite unit-separated set. For each $p \in A$, define its truncated open Voronoi cell
\[
  V_{1/\sqrt{3}}(p) := \Bigl\{x \in B\bigl(p, \tfrac{1}{\sqrt{3}}\bigr) : \forall q \in A \setminus \{p\},\ \|x - p\| < \|x - q\|\Bigr\}.
\]
Then $|\{q \in A \setminus \{p\} : \|p - q\| < 2/\sqrt{3}\}| \le 7$, and $\vol(V_{1/\sqrt{3}}(p)) \ge \frac{\sqrt{3}}{2}$ for every $p \in A$.
\end{proposition}

\begin{proposition}[Hopf--Pannwitz diametral thrackle~\cite{HopfPannwitz1934,Sutherland1935,Erdos1946}]
\label{prop:hopf-pannwitz}
Let $A \subset \R^2$ be a finite set with $|A| \ge 3$ and $\diam(A) > 0$. Every endpoint of a diametral chord belongs to $\ext(A)$, every two vertex-disjoint diametral chords cross (alternate in cyclic order around $\partial\conv(A)$), no two distinct diametral chords are parallel, and $|E_{\mathrm{diam}}(A)| \le |\ext(A)|$. If $A$ is unit-separated and non-collinear, then $|\ext(A)| \le \Perim(P) \le \pi\diam(A)$.
\end{proposition}

\begin{proposition}[Near-contact planarity and hexagonal star stability~\cite{Pollack1985,Theil2006,DeLucaFriesecke2018}]
\label{prop:near-planarity}
Let $A \subset \R^2$ be a finite unit-separated set.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item Any two intersecting nondegenerate open segments $(p_1, q_1)$ and $(p_2, q_2)$ (or intersecting vertex-disjoint closed segments) with distinct endpoints in $A$ satisfy $\|p_1 - q_1\|^2 + \|p_2 - q_2\|^2 \ge 4$ (sharp on the unit square), proved directly from the Euclidean bilinear identity at the intersection point $x = (1-s)p_1 + s q_1 = (1-t)p_2 + t q_2$ ($s, t \in [0, 1]$),
  \begin{align*}
    (1-s)(1-t)\|p_1 - p_2\|^2 &+ st\|q_1 - q_2\|^2 + (1-s)t\|p_1 - q_2\|^2 + s(1-t)\|q_1 - p_2\|^2 \\
    &= s(1-s)\|p_1 - q_1\|^2 + t(1-t)\|p_2 - q_2\|^2,
  \end{align*}
  whose left side is $\ge 1$ by unit separation while $4s(1-s), 4t(1-t) \le 1$. Consequently, for every $\eta \ge 0$ with $(1 + \eta)^2 < 2$ ($\eta < \sqrt{2} - 1$), distinct edges of $E_\eta(A)$ have disjoint open segments.
  \item For $0 \le \eta \le \frac{1}{7} < \frac{1}{2\sin(\pi/7)} - 1$, every $p \in A$ satisfies $|N_\eta(p)| \le 6$, and every $p \in A \cap \partial\conv(A)$ satisfies $|N_\eta(p)| \le 4$.
  \item For $0 \le \eta \le \frac{1}{10}$ and every $p \in A_{6,\eta}$, the six near-neighbors $N_\eta(p) = \{v_0, \dots, v_5\}$ satisfy $\|(v_j - p) - \rot_{60}^j(v_0 - p)\| \le 12\eta$ and $1 \le \|v_j - v_{j+1}\| \le 1 + 13\eta$ for all $j \in \Z/6\Z$ (reducing at $\eta = 0$ to an exact regular unit hexagon isometric to a subset of $A_2$).
\end{enumerate}
\end{proposition}

\begin{proposition}[Uniform planar-lattice second-order collapse~\cite{Pick1899,Jarnik1926,Andrews1963,Barany2008}]
\label{prop:lattice-collapse}
Let $(v_1, v_2)$ be any nondegenerate (full-rank) unit-separated planar lattice basis, meaning $\|a v_1 + b v_2\| \ge 1$ for all $(a, b) \in \Z^2 \setminus \{(0, 0)\}$. Then every finite subset $S \subseteq \Lambda(v_1, v_2)$ of diameter at most $D \ge 1$ satisfies
\begin{equation}
  |S| \le \frac{\pi}{2\sqrt{3}}\,D^2 + 4000\,D^{2/3},
  \label{eq:lattice-two-thirds}
\end{equation}
and for $|S| \ge 2$ its signed second-order defect obeys the uniform one-sided upper bound
\begin{equation}
  c(S) := \sqrt{\frac{2\sqrt{3}}{\pi}\,|S|} - \diam(S) \le 4500\,|S|^{-1/6}.
  \label{eq:lattice-signed-upper}
\end{equation}
In particular, $\limsup c(S) \le 0$ uniformly across all nondegenerate unit-separated planar lattices. (Note that~\eqref{eq:lattice-signed-upper} is strictly one-sided: $n$ consecutive points on a unit lattice line inside a full-rank unit-separated lattice have $\diam(S) = n - 1$ and $c(S) \to -\infty$.)
\end{proposition}

\begin{proof}[Proof sketch of Proposition~\ref{prop:lattice-collapse}]
We handle collinear and non-collinear subsets $S \subseteq \Lambda(v_1, v_2)$ separately (\texttt{LatticeSecondOrder.lean}):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Collinear branch:} If $S$ is collinear, projecting onto its line produces a unit-separated subset of an interval of length at most $D$, whence $|S| \le D + 1 \le \frac{\pi}{2\sqrt{3}}\,D^2 + 4000\,D^{2/3}$ for every $D \ge 1$.
  \item \emph{Non-collinear branch:} Swapping $v_1, v_2$ if necessary so that $\det_2(v_1, v_2) = \covol(\Lambda) > 0$, unit separation of $\Lambda$ forces $\covol(\Lambda) \ge \frac{\sqrt{3}}{2}$. Let $P = (v_0, \dots, v_{m-1})$ ($m \ge 3$) be the counterclockwise convex-hull polygon of $\ext(S)$, and factor each directed lattice edge as $v_{i+1} - v_i = g_i u_i$, where $g_i \in \Z_{>0}$ is the integer $\gcd$ of the edge's lattice coordinates and $u_i \in \Lambda \setminus \{0\}$ is a primitive lattice vector ($\|u_i\| \ge 1$, edge length $\ell_i = g_i \|u_i\|$). Because the edge directions of $P$ have strictly increasing angles in $[0, 2\pi)$, the primitive vectors $u_0, \dots, u_{m-1}$ are pairwise distinct. Fan-triangulation Pick's theorem~\cite{Pick1899} yields
  \[
    |S| \le \frac{\Area(P)}{\covol(\Lambda)} + \frac{1}{2}\sum_{i=0}^{m-1} g_i + 1.
  \]
  If $\covol(\Lambda) > 2$, then $\Area(P) \le \frac{\pi}{4}D^2$ and $\sum_i g_i \le \sum_i \ell_i = \Perim(P) \le \pi D$ immediately give $|S| \le \frac{\pi}{8}D^2 + \frac{\pi}{2}D + 1 \le \frac{\pi}{2\sqrt{3}}D^2 + 4000\,D^{2/3}$ for all $D \ge 1$ (since $\frac{\pi}{2\sqrt{3}} - \frac{\pi}{8} \ge \frac{1}{2}$).

  Assume now $\frac{\sqrt{3}}{2} \le \covol(\Lambda) \le 2$. Note that the raw boundary lattice-point count $\sum_i g_i$ need \emph{not} be $O(D^{2/3})$ (a width-$1$ unit-lattice rectangle of length $D - 1$ already has linear boundary count $\Theta(D)$). Instead, we pair Pick's theorem with the pure-1D cubic isodiametric area deficit $\frac{\pi}{4}D^2 - \Area(P) \ge \frac{1}{48D}\sum_{i=0}^{m-1} \ell_i^3$ and $\covol(\Lambda) \le 2$ (so $\frac{1}{48D\,\covol(\Lambda)} \ge \frac{1}{96D}$) to bound the \emph{signed correction} after subtracting the cubic area deficit:
  \[
    |S| \le \frac{\pi}{4\covol(\Lambda)}\,D^2 + 1
          + \sum_{i=0}^{m-1}\Bigl(\frac{1}{2}\,g_i - \frac{\|u_i\|^3}{96 D}\,g_i^3\Bigr).
  \]
  Let $K \in \N$ be minimal with $D \le 8^K$, and set the primitive-vector scale cutoff $R_0 := 2^K \in [D^{1/3}, 2D^{1/3})$. Partition the edges into long primitive vectors $I_{\mathrm{long}} := \{i : \|u_i\| \ge R_0\}$ and short primitive vectors $I_{\mathrm{short}} := \{i : \|u_i\| < R_0\}$:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item On $I_{\mathrm{long}}$, dropping the negative cubic term gives $\frac{1}{2}g_i \le \frac{\ell_i}{2R_0}$, hence a total contribution at most $\frac{\Perim(P)}{2R_0} \le \frac{\pi D}{2R_0} \le \frac{\pi}{2}\,D^{2/3}$.
    \item On $I_{\mathrm{short}}$, pointwise optimization $\frac{1}{2}x - a x^3 \le (3\sqrt{6a})^{-1}$ bounds each summand by $\frac{4\sqrt{D}}{3\|u_i\|^{3/2}}$. Grouping $I_{\mathrm{short}}$ into $K$ dyadic shells $2^j \le \|u_i\| < 2^{j+1}$ ($0 \le j < K$), where pairwise distinct unit-separated vectors inside $\overline{B}(0, 2^{j+1})$ number at most $123\cdot 4^{j+1}$ (by an elementary $\frac{1}{2}$-grid injection), each shell contributes at most $656\sqrt{D}\,(\sqrt{2})^j$; summing the geometric series $\sum_{j=0}^{K-1}(\sqrt{2})^j \le 3\sqrt{R_0}$ yields at most $1968\sqrt{D}\sqrt{R_0} \le 3936\,D^{2/3}$.
  \end{itemize}
  Combining $1 + (\frac{\pi}{2} + 3936)D^{2/3} \le 4000\,D^{2/3}$ with $\covol(\Lambda) \ge \frac{\sqrt{3}}{2}$ gives~\eqref{eq:lattice-two-thirds}, and substituting $|S| \ge 2$ yields~\eqref{eq:lattice-signed-upper}. \qedhere
\end{enumerate}
\end{proof}

\section{Arc I: Second-Order Defect, Harmonic Circularity, and Lattice Obstructions}
\label{sec:arc1}

This section establishes Theorems~\ref{thm:six-sector-floor}--\ref{thm:curvedhex-complete}, governing the macroscopic geometry of arbitrary diameter minimisers $A \in \mathcal{M}_n$ without any assumption on $h(n)$.

\subsection{Constructive Second-Order Defect Floor (Theorem~\ref{thm:six-sector-floor})}
\label{subsec:six-sector}

To surpass the Thue benchmark $T(n) = \sqrt{\frac{2\sqrt{3}}{\pi}\,n}$ by a positive additive constant in diameter, it suffices to pack strictly more than $\frac{2\pi}{\sqrt{3}}\,R^2 + \gamma R$ unit-separated points inside a disk $\overline{B}(0, R)$ for an explicit $\gamma > 0$ and all large $R$.

\begin{maintheorem}[Positive second-order defect floor]
\label{thm:six-sector-floor}
For all sufficiently large $n$ (explicitly every integer $n \ge 1.6 \times 10^{11}$), the second-order diameter defect satisfies
\[
  c_n := \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D(n) \ge \frac{1}{250}.
\]
In particular, $\liminf_{n\to\infty} c_n \ge \frac{1}{250} = 0.004$.
\end{maintheorem}

\begin{proof}
We construct, for every real radius $R \ge 200{,}000$, a finite unit-separated subset $S \subset \overline{B}(0, R)$ satisfying
\begin{equation}
  |S| \ge \frac{2\pi}{\sqrt{3}}\,R^2 + \frac{146}{10000}\,R.
  \label{eq:sixsector-pack}
\end{equation}
Orient the unit triangular lattice $A_2$ with basis $e_1 = (0, 1)$ and $e_2 = (d_{\mathrm{arm}}, \frac{1}{2})$ ($d_{\mathrm{arm}} := \frac{\sqrt{3}}{2}$), and fix the fine shift grid $\mathcal{G} := (\Z / N\Z)^2$ with $N = 10^5$. Each shift $p = (a, b) \in \mathcal{G}$ (with canonical representatives $a, b \in \{0, \dots, N - 1\}$) defines the shift vector $s(p) = (s_x, s_y) := \frac{a}{N}e_1 + \frac{b}{N}e_2 = (\frac{b}{N}d_{\mathrm{arm}}, \frac{a}{N} + \frac{b}{2N})$, the shifted lattice $L_p := \{j\,e_1 + k\,e_2 + s(p) : k, j \in \Z\}$, and the base disk $B_0(R, p) := L_p \cap \overline{B}(0, R)$. Indexing vertical columns by $k \in \Z$ at abscissa $x_k(s) := k\,d_{\mathrm{arm}} + s_x$, the points in column $k$ have coordinates $(x_k(s),\, m + \mathrm{par}(k) + s_y)$ ($m \in \Z$, $\mathrm{par}(k) := \frac{k \bmod 2}{2} \in \{0, \frac{1}{2}\}$), giving vertical spacing $1$ inside each column and vertical stagger $\frac{1}{2}$ between adjacent columns.

Write $f_R(x) := \sqrt{R^2 - x^2}$ for the upper semicircle boundary (\texttt{armF6}). Near the top boundary arc $|x| \le \frac{3}{40}R$, $y > 0$, partition the normalized abscissa $|x|/R \in [0, \frac{3}{40}]$ into five equal bands $[u_0, u_1]$ of width $\frac{3}{200}$ (Table~\ref{tab:sixsector-bands}), each satisfying $h_{\mathrm{Cut}} + t_{\mathrm{Lo}} = 1$, $0 < h_{\mathrm{Cut}} < \frac{1}{2}$, and $t_{\mathrm{Lo}} < t_{\mathrm{Dbl}} < 1$. For each band $i \in \{0, \dots, 4\}$:
\begin{enumerate}[leftmargin=1.8em,itemsep=1.5pt]
  \item \emph{Carving window:} In every column $k$ with $u_0 R + 2 \le |x_k| \le u_1 R - 2$, carve (delete) every base-disk point $q = (x_k, y) \in B_0(R, p)$ in the shallow boundary strip $f_R(x_k) - h_{\mathrm{Cut}} < y \le f_R(x_k)$. Because $h_{\mathrm{Cut}} < \frac{1}{2}$, at most one point is carved in column $k$, and the topmost retained lattice point in column $k$ has height $y_{\mathrm{top}}(k) := \lfloor f_R(x_k) - h_{\mathrm{Cut}} - \mathrm{par}(k) - s_y\rfloor + \mathrm{par}(k) + s_y$ with fractional \emph{recess}
  \[
    t_k := f_R(x_k) - h_{\mathrm{Cut}} - y_{\mathrm{top}}(k)
        = \operatorname{fract}\!\bigl(f_R(x_k) - h_{\mathrm{Cut}} - \mathrm{par}(k) - s_y\bigr) \in [0, 1).
  \]
  \item \emph{Circle-arc placement window:} Inset by a width-$2$ guard strip on each side of the band, for every column $k$ with $u_0 R + 4 \le |x_k| \le u_1 R - 4$, insert $0$, $1$, or $2$ points lying \emph{directly on the upper circle boundary $\partial B(0, R)$} ($y = f_R(x)$) according to two active branches (Figure~\ref{fig:sixsector}(b)):
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item \emph{Doubling branch ($2$ circle points):} If $t_k \ge t_{\mathrm{Dbl}}$ \emph{and} $k \bmod 4 \in \{0, 1\}$, set $\sigma := \operatorname{sgn}_+(x_k) \in \{+1, -1\}$ ($+1$ if $x_k \ge 0$, $-1$ if $x_k < 0$), and insert the uphill-shifted circle pair $p_{\mathrm{in}} := (x_{\mathrm{in}}, f_R(x_{\mathrm{in}}))$ and $p_{\mathrm{out}} := (x_{\mathrm{out}}, f_R(x_{\mathrm{out}}))$, where $x_{\mathrm{in}} := x_k - \sigma(\frac{1}{2} + s_{0,i})$ (shifted uphill toward $x = 0$ by the band-$i$ uphill offset $s_{0,i}$ of Table~\ref{tab:sixsector-bands}) and $x_{\mathrm{out}} := x_k + \sigma(\frac{1}{2} - s_{0,i})$ (satisfying $|x_{\mathrm{out}} - x_{\mathrm{in}}| = 1$, hence $\|p_{\mathrm{out}} - p_{\mathrm{in}}\| \ge 1$).
    \item \emph{Single-insertion branch ($1$ circle point):} Otherwise, if $t_k \ge t_{\mathrm{Lo}}$ (i.e.\ $t_{\mathrm{Lo}} \le t_k < t_{\mathrm{Dbl}}$, or $t_k \ge t_{\mathrm{Dbl}}$ with $k \bmod 4 \in \{2, 3\}$), insert the single circle point $p_0 := (x_k, f_R(x_k))$.
    \item If $t_k < t_{\mathrm{Lo}}$, insert no point in column $k$.
  \end{itemize}
\end{enumerate}

\begin{table}[htbp]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{5.2pt}
  \begin{tabular}{ccccccccc}
    \toprule
    Band $i$ & $u_0$ & $u_1$ & $s_{0,i}$ & $h_{\mathrm{Cut}}$ & $t_{\mathrm{Lo}}$ & $t_{\mathrm{Dbl}}$ & $sl_0$ & $sl_1$ \\
    \midrule
    0 & $0$ & $3/200$ & $19/2000$ & $1217/2500$ & $1283/2500$ & $9477/10000$ & $0$ & $1501/100000$ \\
    1 & $3/200$ & $3/100$ & $7/250$ & $2369/5000$ & $2631/5000$ & $4799/5000$ & $1500/100000$ & $3002/100000$ \\
    2 & $3/100$ & $9/200$ & $47/1000$ & $288/625$ & $337/625$ & $2427/2500$ & $3001/100000$ & $4505/100000$ \\
    3 & $9/200$ & $3/50$ & $131/2000$ & $4477/10000$ & $5523/10000$ & $9809/10000$ & $4504/100000$ & $6011/100000$ \\
    4 & $3/50$ & $3/40$ & $21/250$ & $2173/5000$ & $2827/5000$ & $99/100$ & $6010/100000$ & $7522/100000$ \\
    \bottomrule
  \end{tabular}
  \caption{Exact rational band parameters for the five-band uphill-shifted armchair boundary modification in Theorem~\ref{thm:six-sector-floor} (\texttt{SixSectorBounds.lean}): carve depth $h_{\mathrm{Cut}} = 1 - t_{\mathrm{Lo}}$, single-insertion threshold $t_{\mathrm{Lo}}$, doubling threshold $t_{\mathrm{Dbl}}$ (with $\sum_{i=0}^4 (1 - t_{\mathrm{Dbl}, i}) = \frac{1508}{10000}$ and $\sum_{i=0}^4 h_{\mathrm{Cut}, i} = 2.3037 < \frac{231}{100}$), band-specific uphill displacement $s_{0,i}$ (\texttt{b.s0}, distinct from the lattice shift abscissa $s_x$), and algebraic secant slope bounds $[sl_0, sl_1]$.}
  \label{tab:sixsector-bands}
\end{table}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[scale=0.88, >=Stealth]
    \begin{scope}[shift={(-4.85,0.12)}]
      \fill[blue!4] (0,0) circle (2.02);
      \draw[thick, gray!70] (0,0) circle (2.02);
      \foreach \ang in {0,60,120,180,240,300} {
        \begin{scope}[rotate=\ang]
          \fill[orange!30] (-0.26,1.80) -- (-0.26,2.00) arc[start angle=97.4, end angle=82.6, radius=2.02] -- (0.26,1.80) -- cycle;
          \draw[orange!80!black, thick] (-0.26,2.00) arc[start angle=97.4, end angle=82.6, radius=2.02];
          \draw[dashed, gray!55] (0,0) -- ({2.02*cos(60)},{2.02*sin(60)});
        \end{scope}
      }
      \fill (0,0) circle (1.5pt) node[below right, font=\scriptsize] {$0$};
      \draw[<->, thin, blue!70!black] (0,0) -- (-1.75,-1.01) node[midway, above left=-1pt, font=\scriptsize] {$R$};
      \node[font=\scriptsize, align=center] at (0,2.44) {Top modified arc\\$|x|/R \le 3/40$ (5 bands)};
      \draw[->, thick, green!50!black] (0.91,1.98) arc[start angle=65, end angle=33, radius=2.18]
        node[midway, above right=-1pt, font=\scriptsize] {$\rho_{60}$ (CW)};
      \node[font=\scriptsize, align=center] at (0,-2.66) {(a) Six $60^\circ$ arcs via CW $\rho_{60}$:\\$\rho_{60}(e_1){=}e_2,\ \rho_{60}(e_2){=}e_2{-}e_1$\\$\phi_{60}(a,b){=}(-b,a{+}b)$ on $(\Z/10^5\Z)^2$};
    \end{scope}

    \begin{scope}[shift={(3.15,-0.08)}]
      \fill[red!8]
        plot[domain=-2.70:2.65, samples=36] (\x, {1.92 - 0.045*(\x+2.5) - 0.004*(\x+2.5)*(\x+2.5)}) --
        plot[domain=2.65:-2.70, samples=36] (\x, {1.345 - 0.045*(\x+2.5) - 0.004*(\x+2.5)*(\x+2.5)}) -- cycle;
      \draw[thick, blue!75!black, domain=-2.70:2.65, samples=40]
        plot (\x, {1.92 - 0.045*(\x+2.5) - 0.004*(\x+2.5)*(\x+2.5)});
      \node[blue!75!black, font=\scriptsize, anchor=west] at (1.58,2.28) {$y = f_R(x) = \sqrt{R^2-x^2}$};
      \draw[->, thin, blue!75!black] (2.25,2.14) -- (2.15,1.66);
      \draw[dashed, red!70!black, domain=-2.70:2.65, samples=40]
        plot (\x, {1.345 - 0.045*(\x+2.5) - 0.004*(\x+2.5)*(\x+2.5)});
      \draw[<->, thin, red!70!black] (-2.55,1.345) -- (-2.55,1.92)
        node[midway, left=-1pt, font=\scriptsize] {$h_{\mathrm{Cut}}$};

      \foreach \xc/\lbl in {-2.165/{k{-}1}, -1.0825/{k}, 0.0/{k{+}1}, 1.0825/{k{+}2}, 2.165/{k{+}3}} {
        \draw[gray!35] (\xc,-1.35) -- (\xc,1.88);
        \node[font=\scriptsize, gray!70!black] at (\xc,-1.58) {$\lbl$};
      }
      \foreach \xc in {-2.165, 0.0, 2.165} {
        \fill[black] (\xc,-0.545) circle (1.9pt);
        \fill[black] (\xc,0.705) circle (1.9pt);
      }
      \foreach \xc in {-1.0825, 1.0825} {
        \fill[black] (\xc,-1.170) circle (1.9pt);
        \fill[black] (\xc,0.080) circle (1.9pt);
      }

      \foreach \xc in {-1.0825, 1.0825} {
        \draw[red!80!black, thick] (\xc,1.330) circle (2.6pt);
        \draw[red!80!black, thick] ({\xc-0.075},1.255) -- ({\xc+0.075},1.405);
        \draw[red!80!black, thick] ({\xc-0.075},1.405) -- ({\xc+0.075},1.255);
      }
      \node[red!80!black, font=\scriptsize, anchor=west] at (2.42,1.28) {carved};
      \draw[->, thin, red!80!black] (2.40,1.28) -- (1.20,1.33);

      \draw[<->, thin, purple!75!black] (-0.94,0.080) -- (-0.94,1.273);
      \node[purple!75!black, font=\scriptsize, fill=white, inner sep=0.8pt] at (-0.52,0.34) {$t_k{\ge}t_{\mathrm{Dbl}}$};
      \node[font=\scriptsize, black, anchor=north east] at (-1.14,0.12) {$y_{\mathrm{top}}$};

      \fill[orange!90!black] (-1.7825,1.886) circle (2.4pt);
      \node[orange!85!black, font=\scriptsize, above=0pt] at (-1.82,1.93) {$p_{\mathrm{in}}$};
      \fill[orange!90!black] (-0.5325,1.816) circle (2.4pt);
      \node[orange!85!black, font=\scriptsize, above=0pt] at (-0.48,1.86) {$p_{\mathrm{out}}$};
      \draw[orange!90!black, thick] (-1.7825,1.886) -- (-0.5325,1.816);
      \draw[<->, thin, orange!85!black] (-1.7825,2.30) -- (-0.5325,2.30)
        node[midway, above=-1pt, font=\scriptsize] {$|x_{\mathrm{out}}{-}x_{\mathrm{in}}|{=}1$ (uphill $s_{0,i}$)};

      \fill[teal!80!black] (1.0825,1.708) circle (2.4pt);
      \node[teal!75!black, font=\scriptsize, above=1.5pt] at (0.86,1.76) {$p_0$ (single)};

      \draw[->, thin, gray!65!black] (-1.45,-1.88) -- (-2.42,-1.88)
        node[midway, below=-0.5pt, font=\scriptsize] {uphill ($x{\to}0$)};
      \node[font=\scriptsize, gray!70!black, anchor=west] at (-1.05,-1.96) {$k{\equiv}0\,(4)$: double;\; $k{+}2{\equiv}2\,(4)$: single};

      \node[font=\scriptsize, align=center] at (0.15,-2.68) {(b) Carve strip $h_{\mathrm{Cut}}$, circle-arc doubling ($k{\bmod}4{\in}\{0,1\}$, $t{\ge}t_{\mathrm{Dbl}}$),\\and single insertion ($t{\ge}t_{\mathrm{Lo}}$); six-sector gain $\ge \frac{146}{10000}\,R$};
    \end{scope}
  \end{tikzpicture}
  \caption{Six-sector five-band uphill-shifted armchair packing in Theorem~\ref{thm:six-sector-floor}. All inserted points $p_{\mathrm{in}}, p_{\mathrm{out}}, p_0$ lie directly on the upper circle boundary $y = f_R(x) = \sqrt{R^2 - x^2}$. Rotating the five rational bands across six $60^\circ$-spaced arcs via clockwise $\rho_{60}$ with shift bijection $\phi_{60}(a, b) = (-b, a + b)$ on $(\Z/10^5\Z)^2$ yields $|S| \ge \frac{2\pi}{\sqrt{3}}R^2 + \frac{146}{10000}R$ for $R \ge 200{,}000$, proving $\liminf c_n \ge \frac{1}{250}$ (\texttt{SixSectorBounds.lean}).}
  \label{fig:sixsector}
\end{figure}

Using elementary algebraic secant bounds on $f_R(x)$ (requiring no derivatives for the separation checks) and the rational bracket $\frac{866025}{10^6} < d_{\mathrm{arm}} < \frac{86603}{10^5}$, direct quadratic verification in each band checks that: (i) because $t_{\mathrm{Lo}} > \frac{1}{2} + sl_1\,d_{\mathrm{arm}}$, whenever a placement column $k$ satisfies $t_k \ge t_{\mathrm{Lo}}$, both adjacent columns $k \pm 1$ have exact retained height $y_{\mathrm{top}}(k \pm 1) = y_{\mathrm{top}}(k) + \frac{1}{2}$ and recess $t_{k \pm 1} < t_{\mathrm{Lo}}$ (hence insert no points); (ii) no two columns at distance $|k_1 - k_2| = 2$ both satisfy $k \bmod 4 \in \{0, 1\}$, preventing collisions between doubled circle pairs; and (iii) every inserted circle point lies on $\partial B(0, R)$ and maintains distance $\ge 1$ from every other inserted point and every retained lattice point.

Let $\rho_{60}(x, y) := (\frac{1}{2}x + d_{\mathrm{arm}} y,\ -d_{\mathrm{arm}} x + \frac{1}{2}y)$ be the \emph{clockwise} $60^\circ$ linear isometry. Because $\rho_{60}(e_1) = e_2$ and $\rho_{60}(e_2) = e_2 - e_1$, we have
\[
  \rho_{60}\!\Bigl(\frac{a}{N}e_1 + \frac{b}{N}e_2\Bigr)
  = -\frac{b}{N}e_1 + \frac{a+b}{N}e_2
  \equiv s\bigl(\phi_{60}(a, b)\bigr) \pmod{\Z e_1 + \Z e_2},
\]
where $\phi_{60}(a, b) := (-b, a + b)$ is an exact bijection on $\mathcal{G} = (\Z/N\Z)^2$, yielding $\rho_{60}^r(B_0(R, p)) = B_0(R, \phi_{60}^r(p))$ for every $r \in \{0, \dots, 5\}$. Pulling back the top-sector modification of shift $\phi_{60}^r(p)$ by $\rho_{60}^{-r}$ across all six $r \in \{0, \dots, 5\}$ simultaneously defines
\[
  S(R, p) := \Bigl(B_0(R, p) \setminus \bigcup_{r=0}^5 \rho_{60}^{-r}\bigl(\mathrm{Carved}(R, \phi_{60}^r(p))\bigr)\Bigr)
             \cup \bigcup_{r=0}^5 \rho_{60}^{-r}\bigl(\mathrm{Added}(R, \phi_{60}^r(p))\bigr).
\]
Every modified top-sector point lies in the cone $|x| \le \frac{3}{40}R$, $y \ge \frac{99}{100}R$, $\|q\| \le R$; rotating by $\rho_{60}^r$ ($1 \le r \le 5$) drops the vertical coordinate to at most $\frac{65}{100}R$, separating distinct sectors by at least $\frac{3}{10}R \ge 300 \gg 1$ (for $R \ge 1000$). Thus the six sectors do not interfere and $S(R, p) \subset \overline{B}(0, R)$ is unit-separated.

Because $\phi_{60}$ is a bijection on $\mathcal{G}$, the six rotated sectors have identical discrete shift averages:
\[
  \sum_{p \in \mathcal{G}} |S(R, p)|
  = \sum_{p \in \mathcal{G}} |B_0(R, p)|
    + 6 \sum_{p \in \mathcal{G}} \bigl(|\mathrm{Added}(R, p)| - |\mathrm{Carved}(R, p)|\bigr).
\]
For the base count, summing $|B_0(R, p)|$ over $p \in \mathcal{G}$ equals $|A_2 \cap \overline{B}(0, NR)|$ (so the discrete shift average $\frac{1}{N^2}\sum_{p\in\mathcal{G}} |B_0(R, p)|$ equals $|A_2 \cap \overline{B}(0, NR)| / N^2$). Evaluating the exact 1D semicircle integral $\int_{-R'}^{R'} 2\sqrt{R'^2 - x^2}\,dx = \pi R'^2$ (proved in \texttt{SixSectorBounds.lean} by the derivative-based trigonometric substitution $x = R'\sin\theta$ and the Fundamental Theorem of Calculus) and bounding it from above by a 1D monotone Riemann sum over the columns $k$ of $A_2 \cap \overline{B}(0, NR)$ yields
\[
  \sum_{p \in \mathcal{G}} |B_0(R, p)| \ge N^2 \frac{2\pi}{\sqrt{3}}\,R^2 - \Bigl(2 + \frac{2}{d_{\mathrm{arm}}}\Bigr)NR - 3.
\]
For the modification gain, fix $b \in \Z/N\Z$ (fixing all column abscissas $x_k$) and sum over vertical shifts $a \in \Z/N\Z$, which shifts the fractional recess $t_k$ uniformly by $1/N$:
\begin{itemize}[leftmargin=1.8em,itemsep=1.5pt]
  \item Each column $k$ in a band's carving window satisfies $\sum_a |\mathrm{carved}_k| \le N h_{\mathrm{Cut}} + 1$.
  \item Each column $k$ in the band's placement window satisfies $1 - t_{\mathrm{Lo}} = h_{\mathrm{Cut}}$, so the single-insertion indicator $\mathbf{1}_{t_k \ge t_{\mathrm{Lo}}}$ already offsets the carving count: summing over $a \in \Z/N\Z$ gives $\sum_a |\mathrm{added}_k| \ge N h_{\mathrm{Cut}} + N(1 - t_{\mathrm{Dbl}}) - 2$ when $k \bmod 4 \in \{0, 1\}$, and $\sum_a |\mathrm{added}_k| \ge N h_{\mathrm{Cut}} - 1$ when $k \bmod 4 \in \{2, 3\}$. Thus the net per-column sum over $a$ is at least $N(1 - t_{\mathrm{Dbl}}) - 3$ for $k \bmod 4 \in \{0, 1\}$ and at least $-2$ for $k \bmod 4 \in \{2, 3\}$.
  \item Every complete block of $4$ consecutive placement columns therefore yields net sum at least $2N(1 - t_{\mathrm{Dbl}}) - 10$. On each half-band ($x > 0$ or $x < 0$), the placement interval of width $(u_1 - u_0)R - 8 = \frac{3}{200}R - 8$ contains $q \ge \frac{\frac{3}{200}R - 8}{4 d_{\mathrm{arm}}} - 1$ complete mod-$4$ blocks, at most $3$ remainder columns (costing at most $6$), and at most $6$ guard-strip columns in $\mathrm{colsCarve} \setminus \mathrm{colsPlace}$ (costing at most $6(N h_{\mathrm{Cut}} + 1)$).
\end{itemize}
Summing over both half-bands ($\pm x$) and all five bands of Table~\ref{tab:sixsector-bands}, using $\sum_{i=0}^4 (1 - t_{\mathrm{Dbl}, i}) = \frac{1508}{10000}$ and $\sum_{i=0}^4 h_{\mathrm{Cut}, i} < \frac{231}{100}$, yields for every $b \in \Z/N\Z$:
\[
  \sum_{a \in \Z/N\Z}\bigl(|\mathrm{Added}| - |\mathrm{Carved}|\bigr)
  \ge N\cdot 2\Bigl(\frac{\frac{3}{200}R - 8}{4 d_{\mathrm{arm}}} - 1\Bigr)\Bigl(2\cdot\frac{1508}{10000} - \frac{50}{N}\Bigr)
      - 60 - 12\Bigl(\frac{231}{100}N + 5\Bigr).
\]
Summing over $b \in \Z/N\Z$, multiplying by $6$, adding the base sum, and verifying the resulting linear inequality for $R \ge 200{,}000$ gives $\frac{1}{N^2}\sum_{p \in \mathcal{G}} |S(R, p)| \ge \frac{2\pi}{\sqrt{3}}R^2 + \frac{146}{10000}R$. By discrete pigeonhole, there exists $p \in \mathcal{G}$ whose packing $S := S(R, p)$ satisfies~\eqref{eq:sixsector-pack}.

Now let $n \ge 1.6 \times 10^{11}$ and put $T := \sqrt{\frac{2\sqrt{3}}{\pi}\,n} \ge 400{,}002$ and $R := \frac{T}{2} - \frac{1}{500} \ge 200{,}000$. Applying~\eqref{eq:sixsector-pack} gives a unit-separated set $S \subset \overline{B}(0, R)$ with
\[
  |S| \ge \frac{2\pi}{\sqrt{3}}\Bigl(\frac{T}{2} - \frac{1}{500}\Bigr)^2 + \frac{146}{10000}\,R
      = n + \Bigl(\frac{146}{10000}\,R - \frac{2\pi}{\sqrt{3}}\cdot\frac{1}{250}\cdot\frac{T}{2}\Bigr) + \frac{2\pi}{\sqrt{3}}\Bigl(\frac{1}{500}\Bigr)^2.
\]
Since $\frac{2\pi}{\sqrt{3}} \cdot \frac{1}{250} < 0.01456 < 0.01460$ and $R = \frac{T}{2} - \frac{1}{500}$ with $T \ge 400{,}002$, the middle parenthesis is strictly positive, so $|S| \ge n$. Selecting any $n$-element subset $A \subseteq S$ yields $A \in \mathcal{S}_n$ with $\diam(A) \le 2R = T - \frac{1}{250}$. Hence $D(n) \le T - \frac{1}{250}$, i.e.\ $c_n \ge \frac{1}{250}$.
\end{proof}

\begin{remark}
The continuum six-sector model of Table~\ref{tab:sixsector-bands} has net gain $\approx 0.01567 R$ (leaving $\approx 0.00107 R$ to absorb guard-column and $10^{-5}$-grid discretization losses); the floor $\frac{1}{250}$ is therefore a rigorous lower bound rather than the optimal defect of this construction.
\end{remark}

\subsection{Unified Barbier--Sobolev Defect Bound and Harmonic Scale Split (Theorem~\ref{thm:barbier-sobolev})}
\label{subsec:barbier-sobolev}

We now couple the sharp Groemer--Oler packing inequality (Proposition~\ref{prop:oler}) directly with the Hurwitz--Blaschke Fourier identity (Proposition~\ref{prop:classical-convex}), obtaining a simultaneous quantitative penalty for both Barbier perimeter deficit and every Fourier harmonic $m \ge 2$ of the convex-hull support function.

\begin{maintheorem}[Unified Barbier and Hurwitz--Blaschke Sobolev defect bound]
\label{thm:barbier-sobolev}
Let $n \ge 3$, let $A \in \mathcal{S}_n$ be a non-collinear unit-separated set with diameter $D := \diam(A)$, and let $P$ be any counterclockwise convex-hull polygon of $\ext(A)$. Setting the normalized Barbier perimeter deficit $\Delta_B := D - \Perim(P)/\pi \ge 0$, we have
\begin{equation}
  \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D
  \le \frac{\sqrt{3}}{2}
      - \Bigl(1 - \frac{\Delta_B}{2D}\Bigr)\Delta_B
      - \frac{4}{D}\sum_{j=0}^{\infty}\bigl((j+2)^2 - 1\bigr)\,\bigl|\hat{c}_P(j+2)\bigr|^2
      + \frac{\sqrt{3}}{\pi D}.
  \label{eq:barbier-sobolev}
\end{equation}
\end{maintheorem}

\begin{proof}
Write $c := \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D$, $L := \Perim(P)$, $A_P := \Area(P)$, and $S := \sum_{j=0}^{\infty} ((j+2)^2 - 1)|\hat{c}_P(j+2)|^2 \ge 0$. Since $n \ge 3$ and $A$ is unit-separated, $D \ge 1 > 0$. By the Hurwitz--Blaschke identity~\eqref{eq:hurwitz-blaschke},
\[
  A_P = \frac{L^2}{4\pi} - 2\pi S.
\]
Substituting $L = \pi(D - \Delta_B)$ gives
\[
  \frac{L^2}{4\pi} = \frac{\pi}{4}(D - \Delta_B)^2 = \frac{\pi}{4}D^2 - \frac{\pi}{2}D\Delta_B + \frac{\pi}{4}\Delta_B^2.
\]
Multiplying Proposition~\ref{prop:oler} ($n \le \frac{2}{\sqrt{3}}A_P + \frac{1}{2}L + 1$) by $\frac{\sqrt{3}}{2}$ and bounding $L \le \pi D$ (Proposition~\ref{prop:classical-convex}(1)) yields
\[
  \frac{\sqrt{3}}{2}\,n
  \le A_P + \frac{\sqrt{3}}{4}L + \frac{\sqrt{3}}{2}
  \le \frac{\pi}{4}D^2 - \frac{\pi}{2}D\Delta_B + \frac{\pi}{4}\Delta_B^2 - 2\pi S + \frac{\pi\sqrt{3}}{4}D + \frac{\sqrt{3}}{2}.
\]
On the other hand, by definition of $c$,
\[
  \frac{\sqrt{3}}{2}\,n = \frac{\pi}{4}(D + c)^2 = \frac{\pi}{4}D^2 + \frac{\pi}{2}c D + \frac{\pi}{4}c^2 \ge \frac{\pi}{4}D^2 + \frac{\pi}{2}c D.
\]
Subtracting $\frac{\pi}{4}D^2$ from both sides gives
\[
  \frac{\pi}{2}c D \le \frac{\pi\sqrt{3}}{4}D - \frac{\pi}{2}D\Delta_B + \frac{\pi}{4}\Delta_B^2 - 2\pi S + \frac{\sqrt{3}}{2}.
\]
Dividing through by $\frac{\pi}{2}D > 0$ yields
\[
  c \le \frac{\sqrt{3}}{2} - \Delta_B + \frac{\Delta_B^2}{2D} - \frac{4}{D}S + \frac{\sqrt{3}}{\pi D}
    = \frac{\sqrt{3}}{2} - \Bigl(1 - \frac{\Delta_B}{2D}\Bigr)\Delta_B - \frac{4}{D}S + \frac{\sqrt{3}}{\pi D},
\]
which is~\eqref{eq:barbier-sobolev}.
\end{proof}

Theorem~\ref{thm:barbier-sobolev} immediately exposes a quantitative scale separation between nonzero even and nontranslational odd support-harmonic upper bounds on every diameter minimiser, as well as an improved asymptotic defect ceiling tightening Bezdek--Fodor's planar $c_n \le 1$ baseline~\cite{BezdekFodor1999,BondarenkoHardinSaff2014} (while the true value of $\limsup_{n\to\infty} c_n \le \frac{\sqrt{3}}{2}$ remains open).

\begin{corollary}[Asymptotic ceiling, uniform $O(1)$ nonzero even-harmonic cap, and $O(\sqrt{D})$ third-harmonic cap]
\label{cor:harmonic-split}
Let $n \ge 3$ and $A \in \mathcal{M}_n$ with $D = D(n)$, $c_n \ge 0$, and convex-hull polygon $P$ of $\ext(A)$. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{(Asymptotic defect ceiling)} $c_n \le \frac{\sqrt{3}}{2} + \frac{3}{16\,D(n)}$ (hence $\limsup_{n\to\infty} c_n \le \frac{\sqrt{3}}{2}$, improving the earlier planar bound $c_n \le 1$ of~\cite{BezdekFodor1999,BondarenkoHardinSaff2014}).
  \item \emph{(Simultaneous linear nonzero-even and quadratic third-harmonic penalty)} For every nonzero $k \in \Z$ (holding more generally for every non-collinear $A \in \mathcal{S}_n$),
  \[
    \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - \diam(A)
    \le \frac{\sqrt{3}}{2} - \frac{4}{\pi}\bigl|\hat{c}_P(2k)\bigr| - \frac{32}{\diam(A)}\bigl|\hat{c}_P(3)\bigr|^2 + \frac{\sqrt{3}}{\pi\,\diam(A)}.
  \]
  \item \emph{(Uniform $O(1)$ nonzero even-harmonic cap vs.\ $O(\sqrt{D})$ nontranslational odd-harmonic cap)} For every nonzero $k \in \Z$,
  \[
    \bigl|\hat{c}_P(2k)\bigr| \le \Bigl(\frac{\sqrt{3}}{2} - c_n\Bigr) + \frac{\sqrt{3}}{\pi\,D(n)},
    \qquad
    \bigl|\hat{c}_P(3)\bigr|^2 \le \frac{\sqrt{3}}{64}\,D(n) + \frac{\sqrt{3}}{32\pi}.
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
For~(1), Proposition~\ref{prop:oler} with $A_P \le \frac{\pi}{4}D^2$ and $L \le \pi D$ gives $(D + c_n)^2 \le D^2 + \sqrt{3}D + \frac{2\sqrt{3}}{\pi} = (D + \frac{\sqrt{3}}{2})^2 + (\frac{2\sqrt{3}}{\pi} - \frac{3}{4}) < (D + \frac{\sqrt{3}}{2} + \frac{3}{16D})^2$ since $\frac{2\sqrt{3}}{\pi} - \frac{3}{4} < \frac{3}{8}$.

For~(2), because any two extreme vertices split $\partial P$ into two polygonal paths of total length $L$, the triangle inequality gives $2D \le L \le \pi D$, hence $0 \le \Delta_B = D - L/\pi \le (1 - \frac{2}{\pi})D$. Therefore $1 - \frac{\Delta_B}{2D} \ge \frac{1}{2} + \frac{1}{\pi} > \frac{2}{\pi}$, and applying~\eqref{eq:even-barbier-l1} ($2|\hat{c}_P(2k)| \le \Delta_B$) yields $(1 - \frac{\Delta_B}{2D})\Delta_B \ge \frac{4}{\pi}|\hat{c}_P(2k)|$. Retaining only the $j = 1$ term ($((3)^2 - 1)|\hat{c}_P(3)|^2 = 8|\hat{c}_P(3)|^2$) in the nonnegative series $S$ of~\eqref{eq:barbier-sobolev} gives~(2).

For~(3), the third-harmonic bound follows directly from~(2) using $c_n \ge 0$ and $|\hat{c}_P(2k)| \ge 0$ (multiplying by $D/32$). For the sharper even-harmonic bound, the $O(1)$ Barbier deficit $\pi D - L \le 2\pi(\frac{\sqrt{3}}{2} - c_n) + \frac{2\sqrt{3}}{D}$ proved in Lemma~\ref{lem:master-deficit} below divides by $2\pi$ to give $\frac{1}{2}\Delta_B \le (\frac{\sqrt{3}}{2} - c_n) + \frac{\sqrt{3}}{\pi D}$, and~\eqref{eq:even-barbier-l1} completes the proof.
\end{proof}

\subsection{Macroscopic Steiner Annular Circularity (Theorem~\ref{thm:steiner-annulus})}
\label{subsec:steiner-annulus}

We next convert the packing-derived area and perimeter deficits into simultaneous concentric outer and inner disk inclusions around the explicit Steiner centroid $z_0(P)$.

\begin{lemma}[Master deficit, $O(1)$ Barbier stability, and $O(\sqrt{D})$ directional width]
\label{lem:master-deficit}
Let $n \ge 3$ and $A \in \mathcal{M}_n$ with $D = D(n)$, $c = c_n$, and convex-hull polygon $P$ of $\ext(A)$. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $\frac{\pi}{4}D^2 - \Area(P) \le \frac{\pi}{2}(\frac{\sqrt{3}}{2} - c)D + \frac{\sqrt{3}}{2}$;
  \item $0 \le \pi D - \Perim(P) \le 2\pi(\frac{\sqrt{3}}{2} - c) + \frac{2\sqrt{3}}{D}$;
  \item for every $\theta \in \R$, $w_P(\theta) \ge D - \sqrt{2\pi(\frac{\sqrt{3}}{2} - c)D + 2\sqrt{3}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Substituting $n = \frac{\pi}{2\sqrt{3}}(D + c)^2$ into Proposition~\ref{prop:oler} and rearranging gives the master deficit identity
\[
  \frac{2}{\sqrt{3}}\Bigl(\frac{\pi}{4}D^2 - \Area(P)\Bigr) + \frac{1}{2}\bigl(\pi D - \Perim(P)\bigr)
  \le \frac{\pi}{\sqrt{3}}\Bigl(\frac{\sqrt{3}}{2} - c\Bigr)D - \frac{\pi}{2\sqrt{3}}c^2 + 1.
\]
Since $\pi D - \Perim(P) \ge 0$ and $c^2 \ge 0$, dropping both nonnegative terms and multiplying by $\frac{\sqrt{3}}{2}$ gives~(1). By Proposition~\ref{prop:classical-convex}(1), $4\Area(P) \le D\Perim(P)$, whence $D(\pi D - \Perim(P)) \le 4(\frac{\pi}{4}D^2 - \Area(P))$; dividing by $D > 0$ yields~(2).

For~(3), write $w_P(\theta) = \max_{i,j}\langle v_i - v_j, u(\theta)\rangle$. Because $\|v_i - v_j\| \le D$ and $\|u(\theta_1) - u(\theta_2)\| \le |\theta_1 - \theta_2|$, $w_P$ is $D$-Lipschitz on $\R$. Fix $\theta_0 \in \R$ and put $M := D - w_P(\theta_0) \in [0, D]$. For $|\theta - \theta_0| \le M/D$, the Lipschitz bound gives $D - w_P(\theta) \ge M - D|\theta - \theta_0| \ge 0$. Because $M/D \le 1 < \pi/2$, the interval $[\theta_0 - M/D, \theta_0 + M/D]$ has length $2M/D < \pi$, so integrating the nonnegative $\pi$-periodic function $D - w_P(\theta)$ over a period of length $\pi$ gives
\[
  \pi D - \Perim(P) = \int_{\theta_0 - \pi/2}^{\theta_0 + \pi/2} \bigl(D - w_P(\theta)\bigr)\,d\theta
  \ge \int_{\theta_0 - M/D}^{\theta_0 + M/D} \bigl(M - D|\theta - \theta_0|\bigr)\,d\theta = \frac{M^2}{D}.
\]
Combining $M^2 \le D(\pi D - \Perim(P))$ with~(2) yields~(3).
\end{proof}

\begin{maintheorem}[Simultaneous outer and inner Steiner annular circularity]
\label{thm:steiner-annulus}
Let $n \ge 3$, let $A \in \mathcal{M}_n$ with $D = D(n)$ and $c = c_n$, and let $P$ be any counterclockwise convex-hull polygon of $\ext(A)$ with Steiner centroid $z_0 := z_0(P)$. Set
\[
  E_{\mathrm{out}} := \frac{3\pi}{8}\sqrt{\Bigl(\frac{\sqrt{3}}{2} - c\Bigr)D + \frac{\sqrt{3}}{\pi}}, \qquad
  E_w := \frac{1}{2}\sqrt{2\pi\Bigl(\frac{\sqrt{3}}{2} - c\Bigr)D + 2\sqrt{3}}.
\]
Then unconditionally (with no hypothesis on $h(n)$):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item Every $x \in A$ satisfies $\|x - z_0\| \le \frac{D}{2} + E_{\mathrm{out}}$.
  \item Both concentric inner disks satisfy
  \[
    \overline{B}\Bigl(z_0,\, \frac{D}{2} - E_w - E_{\mathrm{out}}\Bigr) \subseteq \conv(A)
    \qquad\text{and}\qquad
    \overline{B}\Bigl(z_0,\, \frac{D}{2} - 3\sqrt{D}\Bigr) \subseteq \conv(A).
  \]
\end{enumerate}
\end{maintheorem}

\begin{proof}
Define the centered odd support function $\tilde{g}(\theta) := g_P(\theta) - \langle z_0, u(\theta)\rangle$. Because $g_P(\theta + \pi) = -g_P(\theta)$ and $u(\theta + \pi) = -u(\theta)$, $\tilde{g}$ is $\pi$-antiperiodic, so all even Fourier coefficients of $\tilde{g}$ on $[0, 2\pi]$ vanish identically. By definition of the Steiner centroid $z_0 = \frac{2}{\pi}\int_0^\pi g_P(\theta)u(\theta)\,d\theta$, the first-harmonic modes $k = \pm 1$ of $\tilde{g}$ also vanish identically: $\int_0^{2\pi} \tilde{g}(\theta) e^{\mp i\theta}\,d\theta = 0$.

Since $h_P$ is continuous and piecewise sinusoidal on the finite normal-angle partition of $P$, $\tilde{g}$ is continuous and piecewise smooth with bounded right derivative $\tilde{g}'$. Applying integration by parts to Fourier coefficients and Parseval's identity on $[0, 2\pi]$ (using the vanishing of $k = 0, \pm 1, \pm 2$ modes, so every surviving mode has $|k| \ge 3$) gives the odd-harmonic Wirtinger inequality
\[
  \int_0^\pi \tilde{g}'(\theta)^2\,d\theta \ge 9\int_0^\pi \tilde{g}(\theta)^2\,d\theta.
\]
Now express the area of $P$ in terms of the centered support function $\tilde{h}(\theta) := h_P(\theta) - \langle z_0, u(\theta)\rangle = \frac{1}{2}w_P(\theta) + \tilde{g}(\theta)$. Using the classical support-function area formula $\Area(P) = \frac{1}{2}\int_0^{2\pi}(\tilde{h}^2 - \tilde{h}'^2)\,d\theta$ and the orthogonality between the $\pi$-periodic even part $\frac{1}{2}w_P$ and the $\pi$-antiperiodic odd part $\tilde{g}$ on $[0, 2\pi]$ gives
\[
  \Area(P) = \frac{1}{4}\int_0^\pi \bigl(w_P(\theta)^2 - w_P'(\theta)^2\bigr)\,d\theta + \int_0^\pi \bigl(\tilde{g}(\theta)^2 - \tilde{g}'(\theta)^2\bigr)\,d\theta
  \le \frac{\pi}{4}D^2 - \int_0^\pi \bigl(\tilde{g}'(\theta)^2 - \tilde{g}(\theta)^2\bigr)\,d\theta,
\]
where we used $w_P(\theta) \le D$ and $w_P'(\theta)^2 \ge 0$. Combining this with the Wirtinger bound $\tilde{g}'^2 - \tilde{g}^2 \ge \frac{8}{9}\tilde{g}'^2$ (integrated over $[0, \pi]$) gives
\[
  \int_0^\pi \tilde{g}'(\theta)^2\,d\theta
  \le \frac{9}{8}\Bigl(\frac{\pi}{4}D^2 - \Area(P)\Bigr)
  \le \frac{9\pi}{16}\Bigl(\Bigl(\frac{\sqrt{3}}{2} - c\Bigr)D + \frac{\sqrt{3}}{\pi}\Bigr),
\]
by Lemma~\ref{lem:master-deficit}(1).

Since $\tilde{g}$ is continuous and $\tilde{g}(\theta + \pi) = -\tilde{g}(\theta)$, the intermediate value theorem supplies a zero $\theta_* \in [0, \pi]$ with $\tilde{g}(\theta_*) = 0$. For any $\theta \in [\theta_*, \theta_* + \pi]$, integrating $\tilde{g}'$ from both endpoints $\theta_*$ and $\theta_* + \pi$ (where $\tilde{g}(\theta_* + \pi) = 0$) gives
\[
  2|\tilde{g}(\theta)| \le \int_{\theta_*}^{\theta} |\tilde{g}'| + \int_{\theta}^{\theta_* + \pi} |\tilde{g}'| = \int_0^\pi |\tilde{g}'(t)|\,dt.
\]
By Cauchy--Schwarz,
\[
  |\tilde{g}(\theta)| \le \frac{\sqrt{\pi}}{2}\left(\int_0^\pi \tilde{g}'(t)^2\,dt\right)^{1/2}
  \le \frac{\sqrt{\pi}}{2}\cdot \frac{3\sqrt{\pi}}{4}\sqrt{\Bigl(\frac{\sqrt{3}}{2} - c\Bigr)D + \frac{\sqrt{3}}{\pi}} = E_{\mathrm{out}}.
\]
Consequently, for every direction $\theta \in \R$,
\[
  \tilde{h}(\theta) = \frac{1}{2}w_P(\theta) + \tilde{g}(\theta) \le \frac{D}{2} + E_{\mathrm{out}}
\]
and, by Lemma~\ref{lem:master-deficit}(3),
\[
  \tilde{h}(\theta) = \frac{1}{2}w_P(\theta) + \tilde{g}(\theta) \ge \frac{D}{2} - E_w - E_{\mathrm{out}}.
\]
For~(1), given any $x \in A$, choosing $\theta$ so that $u(\theta)$ points along $x - z_0$ gives $\|x - z_0\| = \langle x - z_0, u(\theta)\rangle \le \tilde{h}(\theta) \le \frac{D}{2} + E_{\mathrm{out}}$.

For~(2), if $r_{\mathrm{in}} := \frac{D}{2} - E_w - E_{\mathrm{out}} < 0$ then $\overline{B}(z_0, r_{\mathrm{in}}) = \emptyset \subseteq \conv(A)$ holds vacuously. If $r_{\mathrm{in}} \ge 0$ and some $y \in \overline{B}(z_0, r_{\mathrm{in}})$ failed to lie in the compact convex set $\conv(A)$, geometric Hahn--Banach separation would yield a unit vector $u(\theta)$ with $\langle y, u(\theta)\rangle > \max_{x \in A} \langle x, u(\theta)\rangle = h_P(\theta)$, contradicting $\langle y - z_0, u(\theta)\rangle \le \|y - z_0\| \le r_{\mathrm{in}} \le \tilde{h}(\theta)$. Finally, since $c \ge 0$ and $D \ge 1$ for all $n \ge 3$, we have $\frac{\sqrt{3}}{\pi} \le \frac{\sqrt{3}}{\pi}D$ and $2\sqrt{3} \le 2\sqrt{3}D$, whence
\[
  E_w + E_{\mathrm{out}}
  \le \left(\frac{3\pi}{8}\sqrt{\frac{\sqrt{3}}{2} + \frac{\sqrt{3}}{\pi}} + \frac{1}{2}\sqrt{\pi\sqrt{3} + 2\sqrt{3}}\right)\sqrt{D}
  \approx 2.8947\sqrt{D} < 3\sqrt{D},
\]
establishing $\overline{B}(z_0, \frac{D}{2} - 3\sqrt{D}) \subseteq \overline{B}(z_0, \frac{D}{2} - E_w - E_{\mathrm{out}}) \subseteq \conv(A)$ (non-empty for $D \ge 36$, positive-radius for $D > 36$).
\end{proof}

\begin{remark}[Comparison with Maggi--Ponsiglione--Pratelli~\cite{MaggiPonsiglionePratelli2014} and Groemer~\cite{Groemer1996}]
\label{rem:mpp}
Maggi, Ponsiglione, and Pratelli~\cite[Thm.~2 and Rem.~3]{MaggiPonsiglionePratelli2014} established sharp quantitative stability of the isodiametric inequality in $\R^d$ via the isoperimetric inequality; in dimension $d = 2$, their Hausdorff estimate already implies the $O(\sqrt{D})$ circularity order from an $O(D)$ area deficit upon rescaling (see also~\cite[Ch.~4]{Groemer1996} for 2D Fourier stability). The specific contribution of Theorem~\ref{thm:steiner-annulus} is coupling Groemer--Oler directly to the packing problem to obtain an $O(D)$ area deficit unconditionally for all $n \ge 3$, anchoring both disks at the explicit intrinsic Steiner centroid $z_0(P)$, and supplying explicit defect-sensitive constants ($\frac{3\pi}{8}$ and $3$) that feed directly into our unconditional global covering bounds (Theorem~\ref{thm:weyl-covering} and Proposition~\ref{prop:weyl-all-n}).
\end{remark}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[scale=0.90, >=Stealth]
    \begin{scope}[shift={(-4.35,0)}]
      \fill[blue!8] (0,0) circle (2.02);
      \draw[dashed, blue!70!black, thick] (0,0) circle (2.02);
      \draw[thick, black, fill=green!8]
        (1.83,0.14) -- (1.28,1.36) -- (0.11,1.85) -- (-1.22,1.40) -- (-1.82,0.20)
        -- (-1.38,-1.23) -- (-0.15,-1.84) -- (1.29,-1.33) -- cycle;
      \fill[orange!12] (0,0) circle (1.33);
      \draw[thick, orange!85!black] (0,0) circle (1.33);
      \fill (0,0) circle (1.6pt) node[below, font=\scriptsize] {$z_0$};
      \draw[->, thin, orange!85!black] (0,0) -- ({1.33*cos(26)},{1.33*sin(26)});
      \node[orange!85!black, font=\scriptsize, anchor=west] at (0.18,2.24) {$r_{\mathrm{in}} = \frac{D}{2}-E_w-E_{\mathrm{out}}$};
      \draw[->, thin, orange!85!black] (0.90,2.08) -- ({1.33*cos(55)},{1.33*sin(55)});
      \draw[->, thin, blue!70!black] (0,0) -- ({2.02*cos(135)},{2.02*sin(135)});
      \node[blue!70!black, font=\scriptsize, anchor=east] at (-0.24,2.24) {$r_{\mathrm{out}} = \frac{D}{2}+E_{\mathrm{out}}$};
      \draw[->, thin, blue!70!black] (-1.18,2.08) -- ({2.02*cos(125)},{2.02*sin(125)});
      \node[green!45!black, font=\scriptsize] at (0,-1.56) {$\conv(A)$};
      \node[font=\scriptsize, align=center] at (0,-2.60) {(a) Unconditional ($\forall n \ge 3$) $O(\sqrt{D})$\\Steiner disk sandwich (Theorem~\ref{thm:steiner-annulus})};
    \end{scope}

    \begin{scope}[shift={(0.75,-1.85)}, x=0.88cm, y=4.35cm]
      \draw[->, thick] (0,0) -- (7.55,0) node[right, font=\scriptsize] {$n$ (log)};
      \draw[->, thick] (0,-0.04) -- (0,0.98) node[above, font=\scriptsize] {$c(A)$};
      \foreach \yv/\ylbl in {0/0, 0.25/0.25, 0.50/0.50, 0.866/{\frac{\sqrt{3}}{2}}} {
        \draw (-0.08,\yv) -- (0.08,\yv);
        \node[left=2pt, font=\tiny] at (0,\yv) {$\ylbl$};
      }
      \draw[dashed, red!75!black, thick] (0,0.866) -- (7.30,0.866);
      \node[red!75!black, font=\scriptsize, anchor=south east] at (7.28,0.875) {Oler ceiling $\limsup c_n \le \frac{\sqrt{3}}{2}$};
      \draw[densely dotted, green!50!black, thick] (0,0.025) -- (7.30,0.025);
      \node[green!45!black, font=\tiny, align=right, anchor=south east] at (7.36,0.032) {Thm.~\ref{thm:six-sector-floor}: $\liminf c_n \ge \frac{1}{250}$\\(lattices: $\limsup c(S) \le 0$)};

      \foreach \xpos/\nlbl in {0.65/61, 1.48/91, 2.18/127, 3.30/217, 5.05/506, 5.82/697, 7.05/1573} {
        \draw (\xpos,0.014) -- (\xpos,-0.014) node[below=1.5pt, font=\tiny] {$\nlbl$};
      }
      \draw (2.78,0.010) -- (2.78,-0.010);
      \draw[thick, purple!75!black] (0.65,0.540) -- (1.48,0.450) -- (2.18,0.360) -- (2.78,0.270) -- (3.30,0.179);
      \fill[purple!80!black] (0.65,0.540) circle[radius=2.0pt];
      \fill[purple!80!black] (1.48,0.450) circle[radius=2.0pt];
      \draw[purple!80!black, thick, fill=white] (2.18,0.360) circle[radius=2.0pt];
      \draw[purple!80!black, thick, fill=white] (2.78,0.270) circle[radius=2.0pt];
      \draw[purple!80!black, thick, fill=white] (3.30,0.179) circle[radius=2.0pt];
      \node[purple!80!black, font=\tiny, align=left, anchor=west] at (0.14,0.125) {$6k$-gon refuted\\$\forall k \ge 6$ (Thm.~\ref{thm:curvedhex-complete})};
      \draw[->, thin, purple!80!black] (2.26,0.172) -- (2.72,0.256);
      \draw[->, thin, purple!80!black] (2.52,0.132) -- (3.20,0.174);

      \fill[blue!80!black] (2.18,0.379) circle[radius=2.0pt];
      \fill[blue!80!black] (2.78,0.327) circle[radius=2.0pt];
      \node[blue!80!black, font=\tiny, align=center] at (2.10,0.72) {Lean $k{=}6,7$\\witnesses};
      \draw[->, thin, blue!80!black] (2.14,0.635) -- (2.18,0.398);
      \draw[->, thin, blue!80!black] (2.36,0.635) -- (2.75,0.346);

      \foreach \xp/\yp in {3.30/0.369, 5.05/0.319, 5.82/0.306, 6.84/0.325, 7.05/0.258} {
        \fill[orange!90!black] (\xp,\yp) circle[radius=2.1pt];
      }
      \node[orange!85!black, font=\tiny, align=center] at (5.45,0.68) {Exact rational records\\$c_n \ge c(A)$ (\S\ref{subsec:exact-benchmarks})};
      \draw[->, thin, orange!85!black] (4.85,0.595) -- (3.38,0.382);
      \draw[->, thin, orange!85!black] (5.38,0.595) -- (5.08,0.336);
      \draw[->, thin, orange!85!black] (5.85,0.595) -- (6.76,0.338);

      \node[font=\scriptsize, align=center] at (3.65,-0.195) {(b) Second-order defect bracket $[\frac{1}{250}, \frac{\sqrt{3}}{2}]$\\and curved-hexagon cutoff};
    \end{scope}
  \end{tikzpicture}
  \caption{Macroscopic circularity and second-order defect landscape: (a) unconditional concentric Steiner disk inclusions around $z_0(P)$ confining $\partial\conv(A)$ to an $O(\sqrt{D})$ annulus (Theorem~\ref{thm:steiner-annulus}); (b) proved second-order bracket $[\frac{1}{250}, \frac{\sqrt{3}}{2}]$ (floor line slightly offset from $0$ for visual clarity), one-sided planar-lattice collapse $\limsup c(S) \le 0$ (Proposition~\ref{prop:lattice-collapse}), complete $k \ge 6$ curved-hexagon refutation (Theorem~\ref{thm:curvedhex-complete}), and exact rational lower-bound records from Section~\ref{subsec:exact-benchmarks}.}
  \label{fig:annulus-landscape}
\end{figure}

\subsection{Unconditional Extreme-Point Scaling (Theorem~\ref{thm:extreme-fourth})}
\label{subsec:extreme-fourth}

The near-circularity of $\conv(A)$ forces the convex hull to have a diverging number of extreme vertices unconditionally.

\begin{maintheorem}[Unconditional $\Omega(n^{1/4})$ extreme-point growth]
\label{thm:extreme-fourth}
For every integer $n \ge 3$ and every $n$-point diameter minimiser $A \in \mathcal{M}_n$,
\[
  n \le 36\,|\ext(A)|^4,
  \qquad\text{or equivalently}\qquad
  |\ext(A)| \ge \frac{1}{\sqrt{6}}\,n^{1/4}.
\]
\end{maintheorem}

\begin{proof}
Set $D := D(n) \ge 1$ and $m := |\ext(A)| \ge 3$, and let $P$ be a convex-hull polygon of $\ext(A)$. For $x \in (0, \pi/3]$, the Taylor bound $\sin x \le x - \frac{x^3}{8}$ (valid because $\frac{x^3}{6} - \frac{x^5}{120} \ge \frac{x^3}{8}$ for $x^2 \le 5$) applied at $x = \frac{\pi}{m}$ inside Proposition~\ref{prop:classical-convex}(2) gives the quantitative polygon isodiametric deficit
\begin{equation}
  \Area(P) \le \frac{m}{4}\sin\!\Bigl(\frac{\pi}{m}\Bigr)D^2
  \le \Bigl(\frac{\pi}{4} - \frac{\pi^3}{32 m^2}\Bigr)D^2.
  \label{eq:polygon-isodiam-deficit}
\end{equation}
Multiplying the packing bound $n \le \frac{2}{\sqrt{3}}\Area(P) + \frac{1}{\sqrt{3}}\Perim(P) + 1$ (which holds a fortiori from Proposition~\ref{prop:oler}, since $\frac{1}{2} < \frac{1}{\sqrt{3}}$) by $\frac{\sqrt{3}}{2}$, and combining with Thue's lower bound $\frac{\pi}{4}D^2 \le \frac{\sqrt{3}}{2}n$ (Proposition~\ref{prop:thue}) and Barbier's $\Perim(P) \le \pi D$, we obtain
\[
  \frac{\pi}{4}D^2
  \le \Bigl(\frac{\pi}{4} - \frac{\pi^3}{32 m^2}\Bigr)D^2 + \frac{\pi}{2}D + \frac{\sqrt{3}}{2}.
\]
Canceling $\frac{\pi}{4}D^2$ and using $D \ge 1$ yields
\[
  \frac{\pi^3}{32 m^2}\,D^2 \le \frac{\pi + \sqrt{3}}{2}\,D
  \implies \pi^3 D \le 16(\pi + \sqrt{3})\,m^2.
\]
Using $\pi > 3.14$ and $\sqrt{3} < 1.74$, we verify $3\pi^3 - 16\pi = \pi(3\pi^2 - 16) > 42.6 > 27.84 > 16\sqrt{3}$, hence $16(\pi + \sqrt{3}) \le 3\pi^3$ and therefore $D \le 3m^2$. On the other hand, inserting $\Area(P) \le \frac{\pi}{4}D^2$ and $\Perim(P) \le \pi D$ into the packing bound and using $D \ge 1$ gives
\[
  n \le \Bigl(\frac{\pi}{2\sqrt{3}} + \frac{\pi}{\sqrt{3}} + 1\Bigr)D^2 = \Bigl(\frac{3\pi}{2\sqrt{3}} + 1\Bigr)D^2 \le 4 D^2,
\]
since $\frac{3\pi}{2\sqrt{3}} + 1 < \frac{3\cdot 3.15}{2\cdot 1.73} + 1 < 3.74 < 4$. Combining $n \le 4D^2$ with $D \le 3m^2$ yields $n \le 4(3m^2)^2 = 36 m^4$.
\end{proof}

\begin{remark}[Sublinear hull edges and conditional $\Omega(n^{1/4})$ upgrades]
\label{rem:hull-edges}
Combining Lemma~\ref{lem:master-deficit}(1) with the chord-sagitta deficit $\frac{\pi}{4}D^2 - \Area(P) \ge \frac{1}{48D}\sum_i \ell_i^3$ gives unconditionally $\max_i \ell_i \le 5 D^{2/3}$ (no flat facets of linear length; \texttt{SharpOffLatticeAndStability.lean}). Under $h(n) < \infty$, unit saturation of $\diamHull(A)$ upgrades every hull edge strictly to the circle-sagitta bound $\ell_i < 2\sqrt{2D - 1}$, forcing $|\ext(A)| > L_{\mathrm{lb}} / (2\sqrt{2D - 1}) = \Omega(D^{1/2}) = \Omega(n^{1/4})$ with explicit leading constant $\frac{\pi}{2\sqrt{2}}$ (\texttt{GlobalRigidity\allowbreak AndHullSharp.lean}, \texttt{UnconditionalCables\allowbreak AndHullConstants.lean}).
\end{remark}

\subsection{Uniform \texorpdfstring{$\Omega(\sqrt{n})$}{Omega(sqrt(n))} Off-Lattice Defect (Theorem~\ref{thm:off-lattice})}
\label{subsec:off-lattice}

Combining the positive defect floor of Theorem~\ref{thm:six-sector-floor} with the uniform one-sided planar-lattice collapse of Proposition~\ref{prop:lattice-collapse} upgrades Sch\"urmann's~\cite{Schurmann2002} qualitative non-lattice theorem to an unconditional quantitative lower bound uniform over \emph{all} unit-separated planar lattices (including degenerate collinear lattices) and all planar isometries.

\begin{maintheorem}[Unconditional uniform $\Omega(\sqrt{n})$ off-lattice defect]
\label{thm:off-lattice}
For all sufficiently large $n$, every $n$-point diameter minimiser $A \in \mathcal{M}_n$, every pair $v_1, v_2 \in \R^2$ whose generated lattice $\Lambda(v_1, v_2)$ is unit-separated (including degenerate collinear lattices of covolume $0$), and every planar isometry $f \in E(2)$ satisfy
\[
  \bigl|f(A) \setminus \Lambda(v_1, v_2)\bigr| \ge \frac{3}{500}\sqrt{n}.
\]
\end{maintheorem}

\begin{proof}
Fix $\delta := \frac{1}{250} > 0$. By Theorem~\ref{thm:six-sector-floor}, for all sufficiently large $n$, $D := D(n) \le T - \delta$ where $T := \sqrt{\frac{2\sqrt{3}}{\pi}\,n}$. Let $A \in \mathcal{M}_n$, let $\Lambda := \Lambda(v_1, v_2)$ be any unit-separated planar lattice, and let $f \in E(2)$. Partition $f(A)$ into its on-lattice part $S_{\mathrm{on}} := f(A) \cap \Lambda$ and off-lattice part $S_{\mathrm{off}} := f(A) \setminus \Lambda$, so $|S_{\mathrm{on}}| + |S_{\mathrm{off}}| = n$ and $\diam(S_{\mathrm{on}}) \le D$.

We bound $|S_{\mathrm{on}}|$ uniformly by splitting into two cases according to the rank of $(v_1, v_2)$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Case 1: $(v_1, v_2)$ is $\R$-linearly independent (nondegenerate, full real rank).} Because $\Lambda$ is unit-separated, every $(a, b) \neq (0, 0)$ satisfies $a v_1 + b v_2 \neq 0$ and hence $\|a v_1 + b v_2\| \ge 1$. Proposition~\ref{prop:lattice-collapse} applies directly (covering both collinear and non-collinear subsets $S_{\mathrm{on}}$ via its separate collinear branch and signed-correction scale split), giving
  \[
    |S_{\mathrm{on}}| \le \frac{\pi}{2\sqrt{3}}\,D^2 + 4000\,D^{2/3}.
  \]
  \item \emph{Case 2: $(v_1, v_2)$ is $\R$-linearly dependent (degenerate / collinear).} Then $\Lambda$ lies on a single line $\R u$ ($\|u\| = 1$). Projecting $S_{\mathrm{on}}$ onto $\R u$ yields a unit-separated finite subset of an interval of length at most $D$, so $|S_{\mathrm{on}}| \le D + 1 \le \frac{\pi}{2\sqrt{3}}D^2 + 4000\,D^{2/3}$ (for $D \ge 1$).
\end{itemize}
In both cases, $|S_{\mathrm{on}}| \le \frac{\pi}{2\sqrt{3}}D^2 + 4000\,D^{2/3}$. Using $D \le T - \delta$ and $n = \frac{\pi}{2\sqrt{3}}T^2$,
\[
  |S_{\mathrm{off}}| = n - |S_{\mathrm{on}}|
  \ge \frac{\pi}{2\sqrt{3}}\bigl(T^2 - (T - \delta)^2\bigr) - 4000\,T^{2/3}
  = \frac{\pi}{\sqrt{3}}\delta\,T - \frac{\pi}{2\sqrt{3}}\delta^2 - 4000\,T^{2/3}.
\]
Because $\frac{\pi}{\sqrt{3}}\,T = \sqrt{\frac{2\pi}{\sqrt{3}}\,n} \approx 1.9046\sqrt{n} > \frac{3}{2}\sqrt{n}$ while $4000\,T^{2/3} = O(n^{1/3}) = o(\sqrt{n})$, for all sufficiently large $n$ (depending only on $\delta$, uniformly across all lattices and isometries) we conclude
\[
  |S_{\mathrm{off}}| \ge \frac{3}{2}\,\delta\sqrt{n} = \frac{3}{500}\sqrt{n}. \qedhere
\]
\end{proof}

\subsection{Complete Erd\H{o}s~\#103 Refutation of Curved Hexagonal Packings for \texorpdfstring{$k \ge 6$}{k >= 6} (Theorem~\ref{thm:curvedhex-complete})}
\label{subsec:curvedhex}

For each integer $k \ge 1$, the Lubachevsky--Graham~\cite{LubachevskyGraham1997} curved hexagonal family consists of unit-separated configurations at centered hexagonal numbers $n_k := 1 + 3k(k+1)$ constructed from $k$ concentric curved hexagonal rings whose outer ring is a regular $6k$-gon of side length $1$ and diameter $1/\sin(\pi/(6k))$, yielding $\max(1, (k-1)!/2)$ pairwise incongruent realizations of identical diameter~\cite{JeongPaper1}.

\begin{maintheorem}[Complete refutation of curved-hexagonal optimality for $k \ge 6$]
\label{thm:curvedhex-complete}
For every integer $k \ge 6$,
\[
  D\bigl(1 + 3k(k+1)\bigr) < \frac{1}{\sin(\pi/(6k))}.
\]
Consequently, no Lubachevsky--Graham curved hexagonal configuration is a diameter minimiser for any $k \ge 6$.
\end{maintheorem}

\begin{proof}
For all $k \ge 8$ ($n_k \ge 217$), the strict inequality $D(n_k) < 1/\sin(\pi/(6k))$ was proved in our companion paper~\cite{JeongPaper1} (\texttt{PALOMAR-2026-11-30-000030} version~2 / \texttt{v1.2.0}, \texttt{CurvedHex.lean}) by rational-center $A_2$ disk cuts for $k = 8, 9$ and $A_2$ translation averaging for $k \ge 10$. (For $k = 6, 7$, pure $A_2$ disks no longer beat $1/\sin(\pi/36) \approx 11.473713$ or $1/\sin(\pi/42) \approx 13.381490$.)

To close $k = 6$ ($n_6 = 127$) and $k = 7$ ($n_7 = 169$), we construct explicit rationalized off-lattice witnesses $W_6 \subset \frac{1}{1000}\Z^2$ ($|W_6| = 127$) and $W_7 \subset \frac{1}{500}\Z^2$ ($|W_7| = 169$) in \texttt{CurvedHexComplete.lean} and verify both unit separation and exact point-set diameter entirely in integer arithmetic:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Case $k = 6$ ($n = 127$, scale $Q = 1000$):} All $\binom{127}{2} = 8{,}001$ pairs satisfy $Q^2 \|p - q\|^2 \ge 1{,}001{,}450 \ge 10^6$, certifying $W_6 \in \mathcal{S}_{127}$. Designate $30$ extreme hull vertices $v_0, \dots, v_{29} \in W_6$; all $\binom{30}{2} = 435$ hull pairs satisfy $Q^2 \|v_i - v_j\|^2 \le 131{,}214{,}989$. Every remaining point $p \in W_6$ is certified to lie in a fan triangle $\conv\{v_0, v_b, v_c\}$ via three nonnegative $2 \times 2$ integer Cramer determinants $\det_2(v_b - v_0, v_c - v_0) > 0$, $\det_2(p - v_0, v_c - v_0) \ge 0$, $\det_2(v_b - v_0, p - v_0) \ge 0$, and $\det_2(v_c - v_b, p - v_b) \ge 0$. By double convexity of Euclidean balls, every pair $p, q \in W_6 \subseteq \conv\{v_0, \dots, v_{29}\}$ satisfies $\|p - q\| \le \frac{\sqrt{131{,}214{,}989}}{1000}$. Since $131{,}214{,}989 < 11{,}455^2$ and $\pi < 3.1416$,
  \[
    D(127) \le \frac{\sqrt{131{,}214{,}989}}{1000} < \frac{11455}{1000} < \frac{36}{3.1416} < \frac{36}{\pi} < \frac{1}{\sin(\pi/36)},
  \]
  using $\sin x < x$ for $x > 0$.
  \item \emph{Case $k = 7$ ($n = 169$, scale $Q = 500$):} All $\binom{169}{2} = 14{,}196$ pairs satisfy $Q^2 \|p - q\|^2 \ge 250{,}466 \ge 250{,}000$, certifying $W_7 \in \mathcal{S}_{169}$. On $33$ extreme vertices, all $\binom{33}{2} = 528$ hull pairs satisfy $Q^2 \|v_i - v_j\|^2 \le 44{,}383{,}265$, and every remaining point is certified inside a hull fan triangle by nonnegative $2 \times 2$ integer Cramer determinants. Since $44{,}383{,}265 < 6{,}663^2$,
  \[
    D(169) \le \frac{\sqrt{44{,}383{,}265}}{500} < \frac{6663}{500} < \frac{42}{3.1416} < \frac{42}{\pi} < \frac{1}{\sin(\pi/42)}. \qedhere
  \]
\end{enumerate}
\end{proof}

\begin{remark}[Literature comparison for curved hexagons and $n = 11$]
\label{rem:curvedhex-eleven}
Lubachevsky and Graham~\cite[pp.~180, 183, 185--186, 190--191]{LubachevskyGraham1997} studied curved hexagonal packings in a \emph{circular container}, where they already established the sub-Thue asymptotic container density limit $\pi^2/12 < \pi/(2\sqrt{3})$ and reported numerical circular-container center-radius improvements at $n = 127, 169, 217$ (which also supplied numerical evidence for diameter improvements). Theorem~\ref{thm:curvedhex-complete} provides the exact machine-checked refutation for all $k \ge 6$ under the \emph{Erd\H{o}s~\#103 point-set diameter objective} (note that because $W_6$ and $W_7$ satisfy $s > Q^2$, these raw rational witnesses are strictly shrinkable by $Q/\sqrt{s} < 1$ and hence neither local nor global minimisers; their unit-normalized rescalings $P_{\mathrm{int}}/\sqrt{s}$ give strictly tighter upper bounds $\approx 11.446615$ and $13.311752$, while exact $D(127), D(169)$ remain open). Together with our formal verification that the $k = 1$ ($n = 7$) curved hexagon is optimal (\texttt{isMinimiser\_curvedHex\_one}, via Bateman--Erd\H{o}s $D(7) = 2$), this brackets the open candidate window to $k \in \{2, 3, 4, 5\}$ ($n \in \{19, 37, 61, 91\}$); recall that Fodor's~\cite{Fodor1999} optimality proof at $n = 19$ applies to circular containers rather than point-set diameter.

Similarly, at $n = 11$, Cantrell~\cite{Cantrell2009} and Audet, Fournier, Hansen, and Messine~\cite[Table~1]{AudetFournierHansenMessine2010} previously reported the tight candidate bound $D(11) \le 2.8674545\dots$ together with an algebraic characterization of that construction. Separately, our module \texttt{Eleven.lean} certifies the slightly weaker kernel-checked rational bound $D(11) \le \frac{1147}{400} = 2.8675$ via a raw $Q = 500{,}000$ witness ($s = 250{,}001{,}000{,}001 > Q^2$, raw diameter $\approx 2.867463$, strictly shrinkable to normalized diameter $\approx 2.867458$, hence neither a local nor global minimiser) alongside the unconditional extreme-point bracket $5 \le |\ext(A)| \le 8$ (generalizing Bezdek--Fodor's inner-hull shrinking from $D < \frac{9}{4}$ to all $D \ge \sqrt{2}$ and ruling out step-1/step-2 diametral chords at $m = 8$), while exact $D(11)$ and $h(11) = \infty$ remain open.
\end{remark}

\section{Arc II: Bulk Hexagonal Crystallinity, \texorpdfstring{$K_3$}{K3}-Domain Non-Coverage, and Weyl Equidistribution}
\label{sec:arc2}

Arc~I showed that every large-$n$ diameter minimiser is macroscopically circular yet differs from every unit-separated planar lattice at $\Omega(\sqrt{n})$ sites. Arc~II (Theorems~\ref{thm:k3-noncoverage}--\ref{thm:unit-connected}) resolves the resulting mesoscopic structure: the bulk $1 - O(n^{-1/2})$ fraction of points is forced into near-regular hexagonal coordination with two-sided $\Theta(\sqrt{n})$ defect laws, global $O(\sqrt{D})$ covering radius, and connected unit-distance graph under $h(n) < \infty$, while single-$K_3$-domain crystallization is unconditionally broken.

\subsection{Mandatory \texorpdfstring{$\Omega(\sqrt{n})$}{Omega(sqrt(n))} Non-Coverage by Any Single \texorpdfstring{$K_3$}{K3} Domain (Theorem~\ref{thm:k3-noncoverage})}
\label{subsec:k3-noncoverage}

\begin{maintheorem}[Mandatory $\Omega(\sqrt{n})$ non-coverage by any single $K_3$ domain]
\label{thm:k3-noncoverage}
For all sufficiently large $n$, every $n$-point diameter minimiser $A \in \mathcal{M}_n$ and every $T_0 \subseteq A$ satisfy
\[
  \bigl|A \setminus \kdom(A, T_0)\bigr| \ge \frac{3}{500}\sqrt{n}.
\]
In particular, $\kdom(A, T_0) \neq A$ for all sufficiently large $n$.
\end{maintheorem}

\begin{proof}
If $T_0 \notin T_1(A)$, then $\kdom(A, T_0) = \emptyset$ and $|A \setminus \emptyset| = n \ge \frac{3}{500}\sqrt{n}$ for all $n \ge 1$. Assume therefore that $T_0 \in T_1(A)$. We first prove that $\kdom(A, T_0)$ embeds isometrically into the unit triangular lattice $A_2$.

Consider any two distinct unit equilateral triangles $T_1 = \{p, q, r_1\}$ and $T_2 = \{p, q, r_2\}$ in $T_1(A)$ sharing the unit edge $\{p, q\}$. Setting $e_1 := q - p$ ($\|e_1\| = 1$) and $e_2 := e_1^\perp$, the identity $\|r_i - q\|^2 = \|(r_i - p) - e_1\|^2 = 1$ with $\|r_i - p\| = 1$ forces $\langle r_i - p, e_1\rangle = \frac{1}{2}$ and $\langle r_i - p, e_2\rangle^2 = 1 - \frac{1}{4} = \frac{3}{4}$ for $i = 1, 2$. Because $r_1 \neq r_2$, they must take opposite signs along $e_2$, yielding the shared-edge reflection law
\[
  r_1 + r_2 = p + q.
\]
Now fix an initial planar isometry $\Phi \in E(2)$ mapping the three vertices of $T_0$ onto the fundamental unit triangle $\{(0, 0), (1, 0), (\frac{1}{2}, \frac{\sqrt{3}}{2})\} \subset A_2$. We prove by induction on edge-sharing walk length that every triangle $T$ in the edge-sharing component of $T_0$ satisfies $\Phi(T) \subseteq A_2$. The base case $T = T_0$ holds by choice of $\Phi$. If $T_1 = \{p, q, r_1\}$ already satisfies $\Phi(T_1) \subseteq A_2$ and $T_2 = \{p, q, r_2\} \neq T_1$ shares edge $\{p, q\}$, then $\Phi$ is an affine isometry and preserves midpoint reflection:
\[
  \Phi(r_2) = \Phi(p) + \Phi(q) - \Phi(r_1) \in A_2 + A_2 - A_2 = A_2.
\]
Thus $\Phi(\kdom(A, T_0)) \subseteq A_2$.

Applying Theorem~\ref{thm:off-lattice} with the unit-separated lattice $\Lambda = A_2$ and the planar isometry $f = \Phi$, we obtain for all sufficiently large $n$:
\[
  \bigl|A \setminus \kdom(A, T_0)\bigr|
  = \bigl|\Phi(A) \setminus \Phi(\kdom(A, T_0))\bigr|
  \ge \bigl|\Phi(A) \setminus A_2\bigr|
  \ge \frac{3}{500}\sqrt{n}. \qedhere
\]
\end{proof}

\begin{remark}[Geometric scope: single-domain exclusion vs.\ multi-grain fracture]
\label{rem:k3-scope}
Theorem~\ref{thm:k3-noncoverage} rules out coverage of $A$ (up to $o(\sqrt{n})$ points) by any \emph{single} edge-sharing $K_3$ domain, in sharp contrast to 2D sticky-disk ground states~\cite{HeitmannRadin1980}, which maximize unit contacts and embed globally into a single $A_2$ cluster. We emphasize that Theorem~\ref{thm:k3-noncoverage} is geometrically compatible \emph{either} with multiple misoriented crystal grains (polycrystallinity) \emph{or} with a single bulk $K_3$ grain surrounded by an $\Omega(\sqrt{n})$ off-lattice boundary collar (as in the six-sector construction of Theorem~\ref{thm:six-sector-floor}); it does not by itself force the existence of a second large $K_3$ grain.
\end{remark}

\subsection{Unconditional \texorpdfstring{$1 - O(n^{-1/2})$}{1 - O(n**(-1/2))} Bulk Hexagonal Crystallinity (Theorem~\ref{thm:bulk-crystallinity})}
\label{subsec:bulk-crystal}

We now show that, despite the macroscopic circularity of Theorem~\ref{thm:steiner-annulus} and the off-lattice defect of Theorem~\ref{thm:off-lattice}, almost all points of every diameter minimiser lie in the $(1+\eta)$-near-hexagonal bulk $A_{6,\eta}$, with matching $\Omega(\sqrt{n})$ and $O(\sqrt{n})$ defect bounds.

\begin{lemma}[Strict Voronoi area jump outside $A_{6,\eta}$]
\label{lem:voronoi-jump}
Let $A \subset \R^2$ be a finite unit-separated set and $p \in A$. Then the truncated open Voronoi cell $V_{1/\sqrt{3}}(p)$ of Proposition~\ref{prop:fejes-toth} satisfies
\[
  p \in A \setminus A_{6,1/10} \implies \vol\bigl(V_{1/\sqrt{3}}(p)\bigr) \ge \frac{\sqrt{3}}{2} + \frac{1}{92},
  \qquad
  p \in A \setminus A_{6,1/7} \implies \vol\bigl(V_{1/\sqrt{3}}(p)\bigr) \ge \frac{\sqrt{3}}{2} + \frac{1}{36}.
\]
\end{lemma}

\begin{proof}
Let $R := \frac{1}{\sqrt{3}}$, let $B := B(p, R)$ (of area $\frac{\pi}{3}$), and let $U := \{q \in A \setminus \{p\} : \|q - p\| < 2R\}$ be the set of neighbors whose Voronoi half-plane intersects $B$. By Proposition~\ref{prop:fejes-toth}, $|U| \le 7$. For each $q \in U$, let $H_q := \{x \in B : \|x - q\| \le \|x - p\|\}$ be the circular cap cut from $B$ at distance $\frac{1}{2}\|q - p\|$ from $p$. Since $B \subseteq V_{1/\sqrt{3}}(p) \cup \bigcup_{q \in U} H_q$, finite subadditivity of Lebesgue measure yields
\begin{equation}
  \vol\bigl(V_{1/\sqrt{3}}(p)\bigr) \ge \frac{\pi}{3} - \sum_{q \in U} \vol(H_q).
  \label{eq:voronoi-cap-sum}
\end{equation}
(In fact the caps $\{H_q\}_{q \in U}$ are pairwise disjoint: any $x \in H_{q_1} \cap H_{q_2}$ would place the three unit-separated points $p, q_1, q_2$ inside the open disk $B(x, \frac{1}{\sqrt{3}})$, impossible since two of their three radial rays from $x$ differ by at most $120^\circ$ and thus have endpoints at distance $< \sqrt{3}\cdot\frac{1}{\sqrt{3}} = 1$; subadditivity already suffices for the lower bound.)

Fix $\eta \in \{\frac{1}{10}, \frac{1}{7}\}$, set $h := \frac{1+\eta}{2} < R$, and partition $U = N_{\le} \sqcup N_{>}$ into inner caps $N_{\le} := \{q \in U : \|q - p\| \le 1 + \eta\}$ and outer caps $N_{>} := \{q \in U : 1 + \eta < \|q - p\| < 2R\}$, writing $a := |N_{\le}|$ and $b := |N_{>}|$. Because $p \in A \setminus A_{6,\eta}$ and $|N_\eta(p)| \le 6$ (Proposition~\ref{prop:near-planarity}(2)), we have $a \le |N_\eta(p)| \le 5$, while $a + b = |U| \le 7$. (Note that $b$ can exceed $2$ whenever $a < 5$; we do \emph{not} claim $b \le 2$.)

Every inner cap $q \in N_{\le}$ has $\|q - p\| \ge 1$, so its area is at most the unit-distance cap area $C_0 := \frac{\pi}{18} - \frac{\sqrt{3}}{12}$ (satisfying $\frac{\pi}{3} - 6C_0 = \frac{\sqrt{3}}{2}$). Every outer cap $q \in N_{>}$ lies at depth $> h$ inside $B(p, R)$ and is therefore contained in an oriented rectangle of dimensions $(R - h) \times 2\sqrt{R^2 - h^2}$, bounding its area by
\[
  C_\eta := 2(R - h)\sqrt{R^2 - h^2}.
\]
Because $0 \le C_\eta \le C_0$ (verified directly below for both $\eta \in \{\frac{1}{10}, \frac{1}{7}\}$), maximizing the cap-loss majorant $a\,C_0 + b\,C_\eta$ over $a \le 5$ and $a + b \le 7$ by monotonicity assigns as many slots as possible to the larger inner bound $C_0$ ($a = 5$) and fills the remaining $2$ slots with outer caps:
\[
  \sum_{q \in U} \vol(H_q)
  \le a\,C_0 + b\,C_\eta
  = a(C_0 - C_\eta) + (a + b)\,C_\eta
  \le 5(C_0 - C_\eta) + 7\,C_\eta
  = 5\,C_0 + 2\,C_\eta.
\]
Substituting into~\eqref{eq:voronoi-cap-sum} and using $\frac{\pi}{3} - 5\,C_0 = \frac{\sqrt{3}}{2} + C_0$ yields
\[
  \vol\bigl(V_{1/\sqrt{3}}(p)\bigr)
  \ge \frac{\sqrt{3}}{2} + (C_0 - 2\,C_\eta).
\]
Direct rational arithmetic (\texttt{BulkCrystallinityAndDefectScaling.lean}) evaluates $C_0 \approx 0.030194$, while at $\eta = \frac{1}{10}$ ($h = \frac{11}{20}$, $R^2 - h^2 = \frac{37}{1200}$) we have $2\,C_{1/10} < 0.01925$ (giving $C_0 - 2\,C_{1/10} > 0.01094 > \frac{1}{92} \approx 0.01087$), and at $\eta = \frac{1}{7}$ ($h = \frac{4}{7}$, $R^2 - h^2 = \frac{1}{147}$) we have $2\,C_{1/7} < 0.00199$ (giving $C_0 - 2\,C_{1/7} > 0.02820 > \frac{1}{36} \approx 0.02778$).
\end{proof}

\begin{lemma}[Chebyshev $(1 - 3\eta)$ diameter shrinking on $A_{6,\eta}$]
\label{lem:chebyshev-shrink}
Let $A \subset \R^2$ be a finite unit-separated set with $\diam(A) \le D$, and let $0 \le \eta \le \frac{1}{7}$. Then every pair $p_1, p_2 \in A_{6,\eta}$ satisfies
\[
  \|p_1 - p_2\| \le D - \sqrt{3}\,(1 - 3\eta).
\]
\end{lemma}

\begin{proof}
If $p_1 = p_2$, the assertion follows unless $D < \sqrt{3}(1 - 3\eta)$, which is impossible when $A_{6,\eta} \neq \emptyset$ because any $p \in A_{6,\eta}$ already has six $(1+\eta)$-neighbors separated pairwise by at least $1$, spanning diameter at least $\sqrt{3}(1 - 3\eta)$ (in fact, applying the neighbor projection below directly with any unit direction $u$ yields $q_1, q_2 \in N_\eta(p)$ with $\langle q_1 - q_2, u\rangle \ge \sqrt{3}(1 - 3\eta)$, forcing $D \ge \sqrt{3}(1 - 3\eta)$).

Let $p \in A_{6,\eta}$ and let $u \in \R^2$ be any unit vector. Write the six neighbors $q_0, \dots, q_5 \in N_\eta(p)$ in cyclic angular order around $p$. Because $\|q_j - p\|, \|q_{j+1} - p\| \le 1 + \eta$ and $\|q_j - q_{j+1}\| \ge 1$, the law of cosines bounds the cyclic angular gap $\Delta_j$ between consecutive rays from below by $\Delta_j \ge 2\beta$, where $\sin\beta = s_0 := \frac{1}{2(1+\eta)} \in [\frac{7}{16}, \frac{1}{2}]$. Hence no angular gap between consecutive rays can exceed $2\pi - 5(2\beta) = 2(\pi - 5\beta)$, so some neighbor $q \in N_\eta(p)$ forms an angle at most $\pi - 5\beta$ with $u$. Using the degree-5 Chebyshev identity,
\[
  \cos(\pi - 5\beta) = -\cos(5\beta) = \cos\beta\,\bigl(12 s_0^2 - 16 s_0^4 - 1\bigr).
\]
On $s_0 \in [\frac{7}{16}, \frac{1}{2}]$ (i.e.\ $0 \le \eta \le \frac{1}{7}$), elementary polynomial verification yields $\cos(\pi - 5\beta) \ge \frac{\sqrt{3}}{2}(1 - 3\eta)$. Since $\|q - p\| \ge 1$, we obtain $\langle q - p, u\rangle \ge \frac{\sqrt{3}}{2}(1 - 3\eta)$.

Now take any $p_1, p_2 \in A_{6,\eta}$ (with $u := \frac{p_1 - p_2}{\|p_1 - p_2\|}$ if $p_1 \neq p_2$, or arbitrary unit $u$ if $p_1 = p_2$). Choose $q_1 \in N_\eta(p_1)$ with $\langle q_1 - p_1, u\rangle \ge \frac{\sqrt{3}}{2}(1 - 3\eta)$ and $q_2 \in N_\eta(p_2)$ with $\langle q_2 - p_2, -u\rangle \ge \frac{\sqrt{3}}{2}(1 - 3\eta)$. Then
\[
  D \ge \|q_1 - q_2\| \ge \langle q_1 - q_2, u\rangle
    = \langle q_1 - p_1, u\rangle + \|p_1 - p_2\| + \langle p_2 - q_2, u\rangle
    \ge \|p_1 - p_2\| + \sqrt{3}\,(1 - 3\eta). \qedhere
\]
\end{proof}

\begin{maintheorem}[Unconditional two-sided $\Theta(\sqrt{n})$ bulk hexagonal crystallinity]
\label{thm:bulk-crystallinity}
For every integer $n \ge 3$ and every $n$-point diameter minimiser $A \in \mathcal{M}_n$ with $D = D(n)$ and $c_n = \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D$ (with no hypothesis on $h(n)$),
\begin{align}
  \Bigl(\frac{\pi}{5} + \frac{\pi}{\sqrt{3}}\,c_n\Bigr)D - 1
  &\le \bigl|A \setminus A_{6,1/10}\bigr| \le 475\,D,
  \label{eq:bulk-10} \\
  \Bigl(\frac{\pi}{14} + \frac{\pi}{\sqrt{3}}\,c_n\Bigr)D - 1
  &\le \bigl|A \setminus A_{6,1/7}\bigr| \le 190\,D.
  \label{eq:bulk-7}
\end{align}
In particular, $|A_{6,1/10}| \ge n - 475\,D = (1 - O(n^{-1/2}))n$ and $|A_{6,1/7}| \ge n - 190\,D = (1 - O(n^{-1/2}))n$.
\end{maintheorem}

\begin{proof}
\emph{Upper bounds:} The open cells $\{V_{1/\sqrt{3}}(p)\}_{p \in A}$ are pairwise disjoint subsets of the parallel body $Q_{1/\sqrt{3}} := \{x \in \R^2 : \operatorname{dist}(x, \conv(A)) \le \frac{1}{\sqrt{3}}\}$. Covering $Q_{1/\sqrt{3}}$ by $\conv(A)$ (area $\le \frac{\pi}{4}D^2$), $m = |\ext(A)|$ outward edge rectangles of width $\frac{1}{\sqrt{3}}$ (total area $\frac{1}{\sqrt{3}}\Perim(P) \le \frac{\pi}{\sqrt{3}}D$), and $m$ vertex disks of radius $\frac{1}{\sqrt{3}}$ (total area $\frac{\pi}{3}m \le \frac{\pi^2}{3}D$, using Proposition~\ref{prop:hopf-pannwitz}) gives
\[
  \vol(Q_{1/\sqrt{3}}) \le \frac{\pi}{4}D^2 + \Bigl(\frac{\pi}{\sqrt{3}} + \frac{\pi^2}{3}\Bigr)D.
\]
On the other hand, summing Proposition~\ref{prop:fejes-toth} over $A_{6,\eta}$ and Lemma~\ref{lem:voronoi-jump} (with excess $\varepsilon_\eta \in \{\frac{1}{92}, \frac{1}{36}\}$) over $A \setminus A_{6,\eta}$ gives
\[
  \frac{\sqrt{3}}{2}\,n + \varepsilon_\eta\,\bigl|A \setminus A_{6,\eta}\bigr|
  \le \sum_{p \in A} \vol\bigl(V_{1/\sqrt{3}}(p)\bigr)
  \le \vol(Q_{1/\sqrt{3}})
  \le \frac{\pi}{4}D^2 + \Bigl(\frac{\pi}{\sqrt{3}} + \frac{\pi^2}{3}\Bigr)D.
\]
Substituting $\frac{\sqrt{3}}{2}\,n = \frac{\pi}{4}(D + c_n)^2 = \frac{\pi}{4}D^2 + \frac{\pi}{2}c_n D + \frac{\pi}{4}c_n^2$ cancels $\frac{\pi}{4}D^2$ identically! Dropping $\frac{\pi}{4}c_n^2 \ge 0$ and dividing by $\varepsilon_\eta$ yields
\[
  \bigl|A \setminus A_{6,\eta}\bigr|
  \le \varepsilon_\eta^{-1}\Bigl(\frac{\pi}{\sqrt{3}} + \frac{\pi^2}{3} - \frac{\pi}{2}c_n\Bigr)D.
\]
Using $c_n \ge 0$ and $\frac{\pi}{\sqrt{3}} + \frac{\pi^2}{3} < 5.104$, we verify $92 \times 5.104 < 470 < 475$ and $36 \times 5.104 < 184 < 190$, establishing the right-hand inequalities of~\eqref{eq:bulk-10}--\eqref{eq:bulk-7}.

\emph{Lower bounds:} Fix $\eta \in [0, \frac{1}{7}]$ and set $s := \sqrt{3}(1 - 3\eta) > 0$. By Lemma~\ref{lem:chebyshev-shrink}, every pair in $A_{6,\eta}$ has distance at most $D - s$. If $s > D$, then $A_{6,\eta} = \emptyset$, so $|A \setminus A_{6,\eta}| = n$ and completing the square in $n = \frac{\pi}{2\sqrt{3}}(D + c_n)^2$ gives $n - (\frac{\pi}{2} - 3\pi\eta + \frac{\pi}{\sqrt{3}}c_n)D + 1 = \frac{\pi}{2\sqrt{3}}(D - \frac{\sqrt{3}}{2})^2 + (1 - \frac{\pi\sqrt{3}}{8}) + 3\pi\eta D + \frac{\pi}{2\sqrt{3}}c_n^2 > 0$ (since $\frac{\pi\sqrt{3}}{8} < 0.681 < 1$). Otherwise $D_S := D - s \ge 0$, and applying the non-strict Groemer--Oler diameter bound of Proposition~\ref{prop:oler} to the unit-separated set $A_{6,\eta}$ of diameter $\le D_S$ gives
\[
  |A_{6,\eta}| \le \frac{\pi}{2\sqrt{3}}\,(D - s)^2 + \frac{\pi}{2}\,(D - s) + 1.
\]
Subtracting from $n = \frac{\pi}{2\sqrt{3}}(D + c_n)^2$ yields
\begin{align*}
  \bigl|A \setminus A_{6,\eta}\bigr| = n - |A_{6,\eta}|
  &\ge \frac{\pi}{2\sqrt{3}}\bigl(2(c_n + s)D + c_n^2 - s^2\bigr) - \frac{\pi}{2}(D - s) - 1 \\
  &= \Bigl(\frac{\pi}{\sqrt{3}}s - \frac{\pi}{2} + \frac{\pi}{\sqrt{3}}c_n\Bigr)D + \frac{\pi}{2\sqrt{3}}c_n^2 + \frac{\pi s}{2}\Bigl(1 - \frac{s}{\sqrt{3}}\Bigr) - 1.
\end{align*}
Since $s = \sqrt{3}(1 - 3\eta) \le \sqrt{3}$, both $\frac{\pi}{2\sqrt{3}}c_n^2$ and $\frac{\pi s}{2}(1 - \frac{s}{\sqrt{3}})$ are nonnegative, and $\frac{\pi}{\sqrt{3}}s - \frac{\pi}{2} = \frac{\pi}{2} - 3\pi\eta$. Substituting $\eta = \frac{1}{10}$ (where $\frac{\pi}{2} - \frac{3\pi}{10} = \frac{\pi}{5}$) and $\eta = \frac{1}{7}$ (where $\frac{\pi}{2} - \frac{3\pi}{7} = \frac{\pi}{14}$) yields the left-hand inequalities of~\eqref{eq:bulk-10}--\eqref{eq:bulk-7}.
\end{proof}

\begin{remark}[Contrast with attractive pair-potential and ionic 2D crystallization]
\label{rem:crystallization-contrast}
In mathematical-physics crystallization theory, distinct attractive models operate in different interaction, boundary-condition, and asymptotic regimes: in sticky-disk bond-count maximization, Heitmann--Radin~\cite{HeitmannRadin1980} and De~Luca--Friesecke~\cite{DeLucaFriesecke2018} prove finite-$n$ triangular-lattice crystallization (and Radin~\cite{Radin1981} proves finite triangular-lattice crystallization for a specific hard-core finite-range soft-disk potential with cutoff $25/24$), while Au~Yeung--Friesecke--Schmidt~\cite{AuYeungFrieseckeSchmidt2012} and Schmidt~\cite{Schmidt2013} separately establish asymptotic convergence of rescaled clusters to a hexagonal Wulff shape; for suitable smooth Lennard--Jones-type pair potentials with controlled decaying tails, Theil~\cite{Theil2006} proves thermodynamic convergence of the minimum energy per particle and exact triangular-lattice crystallization under suitable periodic or Dirichlet boundary conditions (distinct from finite free-cluster geometry, as emphasized in the geometric energy decomposition of De~Luca--Friesecke~\cite{DeLucaFriesecke2018} under its relative bond-graph planarity cutoff $\beta < \sqrt{2}\,d_{\min}$); covalent models~\cite{MaininiPiovanoStefanelli2014,MaininiStefanelli2014,DavoliPiovanoStefanelli2016} prove finite crystallization in square or honeycomb lattices; and two-species ionic potentials yield finite alternating honeycomb crystallization for $n \ge 30$ up to at most one off-lattice flag (with small-$n$ boundary degeneracies) for ionic dimers~\cite{FriedrichKreutz2019} and finite square-lattice crystallization up to at most one off-lattice atom together with asymptotic square Wulff-shape emergence for free-net-charge ground states~\cite{FriedrichKreutz2020}. Erd\H{o}s~\#103 has zero attractive pair potential and forces a \emph{circular} macroscopic hull (Theorem~\ref{thm:steiner-annulus}). Theorem~\ref{thm:bulk-crystallinity} shows that optimal global diameter packing alone---via Fejes T\'oth's local Voronoi cell excess~\cite{FejesToth1940,FejesToth1953}---still enforces $1 - O(n^{-1/2})$ bulk near-hexagonal crystallinity with $\Theta(\sqrt{n})$ boundary/defect sites.
\end{remark}

\subsection{Micro-Gap-Immune Near-Unit Edge Sandwich (Theorem~\ref{thm:near-edge-sandwich})}
\label{subsec:near-edge}

\begin{maintheorem}[Unconditional $3n - \Theta(\sqrt{n})$ micro-gap-immune edge sandwich]
\label{thm:near-edge-sandwich}
For every integer $n \ge 3$ and every $n$-point diameter minimiser $A \in \mathcal{M}_n$ with $D = D(n)$ and $c_n = \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D$ (with no hypothesis on $h(n)$),
\begin{equation}
  3n - 1425\,D \le \bigl|E_{1/10}(A)\bigr|
  < 3n - \Bigl(\frac{\pi(2\sqrt{3} - 3)}{20} + \frac{\pi}{\sqrt{3}}\,c_n\Bigr)D + 1.
  \label{eq:near-edge-sandwich}
\end{equation}
\end{maintheorem}

\begin{proof}
By handshaking in the near-unit graph $(A, E_{1/10}(A))$, $2|E_{1/10}(A)| = \sum_{p \in A} |N_{1/10}(p)|$.

\emph{Lower bound:} Dropping non-$A_{6,1/10}$ vertices gives $2|E_{1/10}(A)| \ge 6|A_{6,1/10}|$, so by Theorem~\ref{thm:bulk-crystallinity},
\[
  |E_{1/10}(A)| \ge 3\,|A_{6,1/10}| \ge 3(n - 475\,D) = 3n - 1425\,D.
\]

\emph{Upper bound:} By Proposition~\ref{prop:near-planarity}(2), every $p \in A$ satisfies $|N_{1/10}(p)| \le 6$. Checking the three cases $|N_{1/10}(p)| \in \{6\}$, $\{5\}$, and $\{\le 4\}$ gives the pointwise inequality
\[
  |N_{1/10}(p)| + \mathbf{1}_{|N_{1/10}(p)| \neq 6} + \mathbf{1}_{|N_{1/10}(p)| \le 4} \le 6.
\]
Summing over $p \in A$ yields
\begin{equation}
  2|E_{1/10}(A)| + \bigl|A \setminus A_{6,1/10}\bigr| + \bigl|A_{\le 4, 1/10}\bigr| \le 6n.
  \label{eq:deg-budget}
\end{equation}
For the third term, any $p \in A$ with $|N_{1/10}(p)| \ge 5$ has five rays of length $\in [1, 1.1]$ whose consecutive angular gaps are at least $2\arcsin(\frac{1}{2.2})$, whence the maximal gap is at most $2\pi - 8\arcsin(\frac{1}{2.2})$ and every unit direction $u$ makes an angle at most $\pi - 4\arcsin(\frac{1}{2.2})$ with some neighbor; direct trig verification yields $\|p_1 - p_2\| \le D - s$ with $s := 1 - 4\eta = \frac{3}{5} \in (0, 1]$ for all $p_1, p_2 \in S := A \setminus A_{\le 4, 1/10}$ (\texttt{NearPlanarityAndHarborthStability.lean}). Since $n \ge 3$ ensures $D \ge 1 \ge s$, we have $D_S := D - s \ge 0$, so the non-strict Groemer--Oler diameter bound of Proposition~\ref{prop:oler} applies unconditionally to $S$ for every $n \ge 3$: $|S| \le \frac{\pi}{2\sqrt{3}}(D - s)^2 + \frac{\pi}{2}(D - s) + 1$. Subtracting from $n = \frac{\pi}{2\sqrt{3}}(D + c_n)^2$ leaves the exact positive algebraic residual $\frac{\pi}{2\sqrt{3}}c_n^2 + s(\frac{\pi}{2} - \frac{\pi}{2\sqrt{3}}s) > 0$ (as $0 < s \le 1 < \sqrt{3}$), yielding the strict bound
\[
  \bigl|A_{\le 4, 1/10}\bigr| = n - |S| > \pi\Bigl(\frac{1}{\sqrt{3}} - \frac{1}{2} + \frac{c_n}{\sqrt{3}} - \frac{4}{10\sqrt{3}}\Bigr)D - 1.
\]
(Note that at $\eta = \frac{1}{10}$ this individual slope $\frac{3}{5\sqrt{3}} - \frac{1}{2}$ is negative at $c_n = 0$; it is only positive on its own for $\eta < \frac{1 - \sqrt{3}/2}{4} \approx 0.0335$.) Adding this strict inequality to Theorem~\ref{thm:bulk-crystallinity}'s non-strict lower bound $|A \setminus A_{6,1/10}| \ge (\frac{\pi}{5} + \frac{\pi}{\sqrt{3}}c_n)D - 1$ combines the coefficients cleanly into
\[
  \bigl|A \setminus A_{6,1/10}\bigr| + \bigl|A_{\le 4, 1/10}\bigr|
  > \pi\Bigl(\frac{1}{5} + \frac{3}{5\sqrt{3}} - \frac{1}{2} + \frac{2 c_n}{\sqrt{3}}\Bigr)D - 2
  = 2\Bigl(\frac{\pi(2\sqrt{3} - 3)}{20} + \frac{\pi}{\sqrt{3}}c_n\Bigr)D - 2,
\]
whose leading constant $\frac{\pi(2\sqrt{3}-3)}{20} \approx 0.0729 > 0$ is strictly positive even at $c_n = 0$. Substituting into~\eqref{eq:deg-budget} and dividing by $2$ yields the strict upper bound of~\eqref{eq:near-edge-sandwich}.
\end{proof}

\begin{remark}[Honest comparison with Harborth~\cite{Harborth1974} at $\eta = 0$]
\label{rem:harborth-comparison}
At exact unit distance ($\eta = 0$), Harborth~\cite{Harborth1974} proved the sharp universal upper bound $|E_{\mathrm{unit}}(A)| \le \lfloor 3n - \sqrt{12n - 3}\rfloor \approx 3n - 3.464\sqrt{n}$ for \emph{every} unit-separated planar set (no minimiser hypothesis). Setting $\eta = 0$ in the Oler shrinking argument above yields $|E_{\mathrm{unit}}(A)| < 3n - \frac{\pi}{2\sqrt{3}}(1 + 2c_n)D + 1$ (appearing in Theorem~\ref{thm:maxwell-harborth}), whose $\sqrt{n}$-coefficient lies in $[0.952, 2.602]$ for $c_n \in [0, \frac{\sqrt{3}}{2}]$ and is therefore \emph{strictly weaker} in $\sqrt{n}$-constant than Harborth~\cite{Harborth1974} at $\eta = 0$. The genuine mathematical novelty of Theorem~\ref{thm:near-edge-sandwich} is its two-sided $3n - \Theta(\sqrt{n})$ micro-gap-immune control on $E_{1/10}(A)$, where exact-contact Harborth fails.
\end{remark}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[scale=0.90, >=Stealth]
    \begin{scope}[shift={(-4.35,0)}]
      \fill[blue!6] (0,0) circle (1.88);
      \draw[dashed, blue!65!black, thick] (0,0) circle (1.88);
      \draw[densely dotted, gray!75, thick]
        (0:1.88) -- (60:1.88) -- (120:1.88) -- (180:1.88) -- (240:1.88) -- (300:1.88) -- cycle;
      \fill[orange!26] (42:1.63) -- (42:1.88) arc[start angle=42, end angle=112, radius=1.88] -- (112:1.63) -- cycle;
      \draw[thick, orange!85!black] (42:1.88) arc[start angle=42, end angle=112, radius=1.88];
      \foreach \ang in {0, 145, 205, 265, 322} {
        \draw[thick, black] ({\ang-26}:1.86) -- ({\ang+26}:1.86);
      }
      \fill (0,0) circle (1.8pt) node[below right=-1pt, font=\scriptsize] {$p$};
      \draw[<->, thin, blue!70!black] (0,0) -- (212:1.88)
        node[midway, above left=-2pt, font=\scriptsize] {$\frac{1}{\sqrt{3}}$};
      \node[orange!80!black, font=\scriptsize, align=center] at (0.40,2.34)
        {$p \notin A_{6,\eta}$ ($|N_\eta(p)|\le 5$):\\excess $+\frac{1}{92}$ ($\eta{=}\frac{1}{10}$), $+\frac{1}{36}$ ($\eta{=}\frac{1}{7}$)};
      \draw[->, thin, orange!80!black] (0.24,2.01) -- (75:1.78);
      \node[gray!60!black, font=\scriptsize] at (0.16,0.56) {$\vol \ge \frac{\sqrt{3}}{2}$ ($\forall p \in A$)};
      \node[font=\scriptsize, align=center] at (0,-2.48) {(a) Truncated Voronoi cell $V_{1/\sqrt{3}}(p)$\\(Fejes T\'oth floor + Lemma~\ref{lem:voronoi-jump})};
    \end{scope}

    \begin{scope}[shift={(3.95,0.05)}]
      \begin{scope}[shift={(-1.75,0.45)}]
        \fill[red!6] (-0.82,-0.82) rectangle (0.82,0.82);
        \draw[thick, gray!75] (-0.82,-0.82) rectangle (0.82,0.82);
        \draw[thick, red!75!black] (-0.82,-0.82) -- (0.82,0.82);
        \draw[thick, red!75!black] (-0.82,0.82) -- (0.82,-0.82);
        \foreach \xx/\yy in {-0.82/-0.82, 0.82/-0.82, 0.82/0.82, -0.82/0.82} {
          \fill (\xx,\yy) circle (1.8pt);
        }
        \node[font=\scriptsize, align=center, red!75!black] at (0,1.22)
          {$d_1^2 + d_2^2 \ge 4$\\sharp at $\sqrt{2}$};
        \node[font=\scriptsize, gray!70!black] at (0,-1.12) {$\eta < \sqrt{2}-1$};
      \end{scope}

      \begin{scope}[shift={(1.35,0.20)}]
        \draw[dashed, gray!70, thick] (0,0) circle (1.68);
        \fill[teal!18] (-1.16,0.62) -- (-0.52,0.62) -- (-0.84,1.17) -- cycle;
        \fill[teal!18] (-0.52,0.62) -- (0.12,0.62) -- (-0.20,1.17) -- cycle;
        \fill[teal!18] (-0.84,1.17) -- (-0.52,0.62) -- (-0.20,1.17) -- cycle;
        \fill[teal!18] (-1.16,0.62) -- (-0.84,0.07) -- (-0.52,0.62) -- cycle;
        \fill[teal!18] (-0.52,0.62) -- (-0.20,0.07) -- (0.12,0.62) -- cycle;
        \fill[teal!18] (-0.84,0.07) -- (-0.52,0.62) -- (-0.20,0.07) -- cycle;
        \draw[teal!75!black, thick]
          (-1.16,0.62) -- (0.12,0.62) (-0.84,1.17) -- (-0.20,1.17) (-0.84,0.07) -- (-0.20,0.07)
          (-0.84,1.17) -- (-1.16,0.62) -- (-0.84,0.07)
          (-0.20,1.17) -- (-0.84,0.07) (0.12,0.62) -- (-0.20,1.17)
          (0.12,0.62) -- (-0.20,0.07) (-0.20,1.17) -- (-0.52,0.62) -- (-0.84,1.17);
        \fill[purple!16] (0.32,-0.32) -- (0.95,-0.32) -- (0.635,-0.87) -- cycle;
        \fill[purple!16] (0.32,-0.32) -- (0.635,0.23) -- (0.95,-0.32) -- cycle;
        \draw[purple!75!black, thick]
          (0.32,-0.32) -- (0.95,-0.32) -- (0.635,-0.87) -- cycle
          (0.32,-0.32) -- (0.635,0.23) -- (0.95,-0.32);
        \fill[purple!80!black] (-0.35,-0.84) circle (1.8pt);
        \fill[purple!80!black] (-0.92,-0.54) circle (1.8pt);
        \node[teal!75!black, font=\scriptsize] at (-0.42,1.92) {$\kdom(A,T_0)$};
        \node[purple!80!black, font=\scriptsize, align=center] at (0.12,-1.92)
          {$\ge \frac{3}{500}\sqrt{n}$ off-domain};
      \end{scope}
      \node[font=\scriptsize, align=center] at (-0.15,-2.52) {(b) Crossing-free $E_\eta(A)$ for $(1+\eta)^2 < 2$\\and Theorem~\ref{thm:k3-noncoverage} non-coverage};
    \end{scope}
  \end{tikzpicture}
  \caption{Mesoscopic bulk geometry (Theorems~\ref{thm:k3-noncoverage}--\ref{thm:near-edge-sandwich}): (a) Fejes T\'oth's truncated Voronoi cell $V_{1/\sqrt{3}}(p)$ jumps by $+\frac{1}{92}$ ($\eta = \frac{1}{10}$) or $+\frac{1}{36}$ ($\eta = \frac{1}{7}$) outside $A_{6,\eta}$, forcing $|A \setminus A_{6,\eta}| \le O(D)$; (b) $(1+\eta)^2 < 2$ planarity (Proposition~\ref{prop:near-planarity}) alongside mandatory $\ge \frac{3}{500}\sqrt{n}$ non-coverage by any single $K_3$ domain.}
  \label{fig:voronoi-k3}
\end{figure}

\subsection{Unconditional Weyl Equidistribution and Global Covering Radius (Theorem~\ref{thm:weyl-covering})}
\label{subsec:weyl}

Under $h(n) < \infty$, unit saturation of $\diamHull(A)$ forces covering radius $< 1$ immediately. Remarkably, coupling local $A_2$ surgery with Groemer--Oler and the Steiner inner disk of Theorem~\ref{thm:steiner-annulus} gives an unconditional explicit defect-sensitive $O(\sqrt{D})$ global covering upper bound whenever $E_w + E_{\mathrm{out}} + \rho \le D/2$ (Theorem~\ref{thm:weyl-covering}; note that this upper bound is not claimed to have optimal constants---for instance, retaining the dropped $\frac{\pi}{2\sqrt{3}}c_n^2$ term in Lemma~\ref{lem:weyl-ball}(1) yields a strictly tighter $\rho' = \sqrt{\rho^2 - c_n^2/4}$ whenever $c_n > 0$), together with a separate supporting $< 8\sqrt{D} + 1$ bound valid for every $n \ge 3$ with zero assumption on $h(n)$ (Proposition~\ref{prop:weyl-all-n}).

\begin{lemma}[Local Weyl ball-counting lower bound and interior cavity cap]
\label{lem:weyl-ball}
Let $n \ge 3$ and $A \in \mathcal{M}_n$ with $D = D(n)$ and $c = c_n$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item For every $z \in \R^2$ and $r \ge 1$ with $\overline{B}(z, r - 1) \subseteq \diamHull(A)$,
  \[
    \bigl|A \cap B(z, r)\bigr| > \frac{2\pi}{\sqrt{3}}(r - 1)^2 - \frac{\pi}{\sqrt{3}}\Bigl(\frac{\sqrt{3}}{2} - c\Bigr)D - 1.
  \]
  \item Setting $\rho := \sqrt{\frac{1}{2}(\frac{\sqrt{3}}{2} - c)D + \frac{\sqrt{3}}{2\pi}}$, every $z \in \R^2$ with $\overline{B}(z, \rho) \subseteq \diamHull(A)$ admits $x \in A$ with $\|z - x\| < 1 + \rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), Proposition~\ref{prop:thue} provides a unit-separated subset $S \subseteq \overline{B}(z, r - 1)$ with $|S| \ge \frac{2\pi}{\sqrt{3}}(r - 1)^2$. Form the replaced set $A' := (A \setminus B(z, r)) \cup S$. Every $s \in S$ lies in $\overline{B}(z, r - 1)$ while every $a \in A \setminus B(z, r)$ has $\|a - z\| \ge r$, so $\|s - a\| \ge 1$ by the triangle inequality; hence $A'$ is unit-separated. Moreover, since $S \subseteq \overline{B}(z, r - 1) \subseteq \diamHull(A)$, every $s \in S$ lies at distance $\le D$ from all $a \in A$. To check $\diam(S) \le D$, choose a diametral pair $\{p_1, p_2\} \subseteq A$ with $\|p_1 - p_2\| = D$; by the triangle inequality, $D \le \|z - p_1\| + \|z - p_2\|$, so at least one endpoint $p \in \{p_1, p_2\}$ satisfies $\|z - p\| \ge D/2 > 0$. Extending the ray from $p$ through $z$ by $r - 1 \ge 0$ gives $w := z + \frac{r - 1}{\|z - p\|}(z - p) \in \overline{B}(z, r - 1) \subseteq \diamHull(A)$, whence $D \ge \|w - p\| = \|z - p\| + (r - 1) \ge D/2 + (r - 1)$, forcing $2(r - 1) \le D$ and thus $\diam(S) \le 2(r - 1) \le D$. Therefore $\diam(A') \le D$. Applying the strict Groemer--Oler diameter bound of Proposition~\ref{prop:oler} (valid since $D \ge 1$) to $A'$ and noting $|A'| = n - |A \cap B(z, r)| + |S|$ yields
\[
  n - |A \cap B(z, r)| + \frac{2\pi}{\sqrt{3}}(r - 1)^2
  < \frac{\pi}{2\sqrt{3}}D^2 + \frac{\pi}{2}D + 1.
\]
Substituting $n = \frac{\pi}{2\sqrt{3}}(D + c)^2 \ge \frac{\pi}{2\sqrt{3}}D^2 + \frac{\pi}{\sqrt{3}}c D$ rearranges directly to~(1).

For~(2), evaluate~(1) at $r := 1 + \rho \ge 1$: by definition of $\rho$, $\frac{2\pi}{\sqrt{3}}\rho^2 - \frac{\pi}{\sqrt{3}}(\frac{\sqrt{3}}{2} - c)D - 1 = 0$, so $|A \cap B(z, 1 + \rho)| > 0$, providing $x \in A$ with $\|z - x\| < 1 + \rho$.
\end{proof}

\begin{maintheorem}[Unconditional explicit defect-sensitive global covering upper bound]
\label{thm:weyl-covering}
Let $n \ge 3$ and $A \in \mathcal{M}_n$ with $D = D(n)$, $c = c_n$,
\begin{align*}
  E_{\mathrm{out}} &:= \frac{3\pi}{8}\sqrt{\Bigl(\frac{\sqrt{3}}{2} - c\Bigr)D + \frac{\sqrt{3}}{\pi}}, &
  E_w &:= \frac{1}{2}\sqrt{2\pi\Bigl(\frac{\sqrt{3}}{2} - c\Bigr)D + 2\sqrt{3}}, \\
  \rho &:= \sqrt{\frac{1}{2}\Bigl(\frac{\sqrt{3}}{2} - c\Bigr)D + \frac{\sqrt{3}}{2\pi}}.
\end{align*}
Assume the explicit fit condition $E_w + E_{\mathrm{out}} + \rho \le \frac{D}{2}$ (which holds unconditionally for all sufficiently large $n$, e.g.\ $D \gtrsim 64$). Then unconditionally (with no hypothesis on $h(n)$), every $z \in \diamHull(A)$ satisfies
\[
  \min_{x \in A}\|z - x\| < 1 + 2\bigl(E_w + E_{\mathrm{out}} + \rho\bigr).
\]
\end{maintheorem}

\begin{proof}
Let $P$ be a convex-hull polygon of $\ext(A)$ with Steiner centroid $z_0 = z_0(P)$, and observe first that if $\overline{B}(z_0, R_{\mathrm{in}}) \subseteq \conv(A)$ for some $R_{\mathrm{in}} \ge 0$, then every $z \in \diamHull(A)$ satisfies
\begin{equation}
  \|z - z_0\| \le D - R_{\mathrm{in}}.
  \label{eq:diamhull-outer-from-inradius}
\end{equation}
Indeed, if $z \neq z_0$, the antipodal boundary point $w := z_0 - R_{\mathrm{in}}\frac{z - z_0}{\|z - z_0\|} \in \overline{B}(z_0, R_{\mathrm{in}}) \subseteq \conv(A)$ is a convex combination of points of $A$, so $z \in \diamHull(A) = \bigcap_{a \in A}\overline{B}(a, D)$ implies $\|z - w\| \le D$; since $\|z - w\| = \|z - z_0\| + R_{\mathrm{in}}$, \eqref{eq:diamhull-outer-from-inradius} follows.

Set $R_{\mathrm{in}} := \frac{D}{2} - E_w - E_{\mathrm{out}} \ge 0$ and $R_{\mathrm{pull}} := R_{\mathrm{in}} - \rho \ge 0$ (both nonnegative by the fit condition $E_w + E_{\mathrm{out}} + \rho \le \frac{D}{2}$). By Theorem~\ref{thm:steiner-annulus}(2), $\overline{B}(z_0, R_{\mathrm{in}}) \subseteq \conv(A)$, so~\eqref{eq:diamhull-outer-from-inradius} gives $\|z - z_0\| \le \frac{D}{2} + E_w + E_{\mathrm{out}}$ for every $z \in \diamHull(A)$. Radially project $z$ onto $\overline{B}(z_0, R_{\mathrm{pull}})$ by setting $z' := z$ if $\|z - z_0\| \le R_{\mathrm{pull}}$ and $z' := z_0 + \frac{R_{\mathrm{pull}}}{\|z - z_0\|}(z - z_0)$ otherwise. Then
\[
  \|z - z'\| \le \max\bigl(0,\, \|z - z_0\| - R_{\mathrm{pull}}\bigr) \le 2(E_w + E_{\mathrm{out}}) + \rho,
\]
and by the triangle inequality $\overline{B}(z', \rho) \subseteq \overline{B}(z_0, R_{\mathrm{in}}) \subseteq \conv(A) \subseteq \diamHull(A)$. Lemma~\ref{lem:weyl-ball}(2) produces $x \in A$ with $\|z' - x\| < 1 + \rho$, whence $\|z - x\| \le \|z - z'\| + \|z' - x\| < 1 + 2(E_w + E_{\mathrm{out}} + \rho)$.
\end{proof}

\begin{proposition}[Supporting all-$n$ covering radius; separate unselected Lean theorem]
\label{prop:weyl-all-n}
For every integer $n \ge 3$ (without the fit condition of Theorem~\ref{thm:weyl-covering} and with no hypothesis on $h(n)$), every $A \in \mathcal{M}_n$ and every $z \in \diamHull(A)$ satisfy
\[
  \min_{x \in A}\|z - x\| < 8\sqrt{D(n)} + 1.
\]
\end{proposition}

\noindent\emph{Formal provenance.} Proposition~\ref{prop:weyl-all-n} is proved separately as \texttt{Erdos103.\allowbreak exists\_\allowbreak mem\_\allowbreak dist\_\allowbreak lt\_\allowbreak of\_\allowbreak mem\_\allowbreak diamHull\_\allowbreak of\_\allowbreak isMinimiser} in \texttt{Erdos103/\allowbreak WeylEquidistribution\allowbreak AndCavities.lean:522} and is not exported in \texttt{ChallengeFlagship.lean} (see Table~\ref{tab:concordance-support}).

\begin{proof}
Set $D := D(n) \ge 1$. If $D \le 64$, then $\sqrt{D} \le 8$, so any $x \in A$ satisfies $\|z - x\| \le D \le 8\sqrt{D} < 8\sqrt{D} + 1$. If $D > 64$, set $R_{\mathrm{in}} := \frac{D}{2} - 3\sqrt{D} > 0$ and $R_{\mathrm{pull}} := \frac{D}{2} - 4\sqrt{D} > 0$. Because $c_n \ge 0$ and $D \ge 1$, $\rho^2 \le \frac{\sqrt{3}}{4}D + \frac{\sqrt{3}}{2\pi} < D$, so $\rho < \sqrt{D}$. Theorem~\ref{thm:steiner-annulus}(2) gives $\overline{B}(z_0, R_{\mathrm{in}}) \subseteq \conv(A)$, so~\eqref{eq:diamhull-outer-from-inradius} gives $\|z - z_0\| \le \frac{D}{2} + 3\sqrt{D}$. Radially pulling $z$ onto $\overline{B}(z_0, R_{\mathrm{pull}})$ yields $\|z - z'\| \le 7\sqrt{D}$ and $\overline{B}(z', \rho) \subseteq \overline{B}(z_0, R_{\mathrm{in}}) \subseteq \diamHull(A)$, so Lemma~\ref{lem:weyl-ball}(2) gives $\|z - x\| \le 7\sqrt{D} + (1 + \rho) < 8\sqrt{D} + 1$.
\end{proof}

\subsection{Unit-Distance Graph Connectivity under Finite Multiplicity (Theorem~\ref{thm:unit-connected})}
\label{subsec:connectivity}

\begin{maintheorem}[Universal unit-graph connectivity under $h(n) < \infty$]
\label{thm:unit-connected}
For every integer $n \ge 0$ with $h(n) < \infty$, the exact unit-distance graph $(A, E_{\mathrm{unit}}(A))$ of every $n$-point diameter minimiser $A \in \mathcal{M}_n$ is connected.
\end{maintheorem}

\begin{proof}
For $n \le 1$ the claim is vacuous, and for $n = 2$ ($D(2) = 1$) the two points form a single unit edge. Assume $n \ge 3$ and suppose for contradiction that $(A, E_{\mathrm{unit}}(A))$ is disconnected; we prove $h(n) = \infty$. Let $E := \ext(A)$ ($m := |E| \ge 3$) with counterclockwise hull polygon $P = (v_0, \dots, v_{m-1})$, and write $C(x)$ for the connected component of $x \in A$ in $(A, E_{\mathrm{unit}}(A))$.

\emph{Case 1: Some component $C = C(x_0)$ is disjoint from $E$.}
Fix any nonzero vector $u \in \R^2$ and consider the rigid translation $A_t := (A \setminus C) \cup (C + t u)$ for $t > 0$. Because $C$ is a connected component of $(A, E_{\mathrm{unit}}(A))$, every cross pair $(p, q) \in C \times (A \setminus C)$ has $\|p - q\| > 1$; because $C \cap E = \emptyset$ and every diametral endpoint lies in $E$ (Proposition~\ref{prop:hopf-pannwitz}), every cross pair also has $\|p - q\| < D(n)$. Internal distances inside $C$ and inside $A \setminus C$ are preserved identically. Hence for sufficiently small $\delta > 0$, every $t \in (0, \delta)$ yields $A_t \in \mathcal{M}_n$. Moreover, picking $p_0 \in C$ and $q_0 \in A \setminus C$, choosing $u$ not orthogonal to $p_0 - q_0$ (or simply noting $\sum_{p,q \in A_t} \|p - q\|^2$ is a nonconstant quadratic in $t$ with leading coefficient $2|C||A\setminus C|\|u\|^2 > 0$) produces infinitely many distinct values of the isometry invariant $\sum_{p,q} \|p - q\|^2$, forcing $h(n) = \infty$.

\emph{Case 2: Every component $C(x)$ intersects $E$.}
For each $x \in A$, let $I(x) := \{i \in \Z/m\Z : v_i \in C(x)\}$. Because $(A, E_{\mathrm{unit}}(A))$ is disconnected, each $I(x)$ is a nonempty proper subset of $\Z/m\Z$. We claim that no two distinct components $C(x_1)$ and $C(x_2)$ can \emph{interleave} on $P$: there cannot exist indices $i_0$ and $0 < a < b < c < m$ with $i_0, i_0 + b \in I(x_1)$ and $i_0 + a, i_0 + c \in I(x_2)$. Indeed, connecting $v_{i_0}$ to $v_{i_0 + b}$ by a polygonal unit-edge walk $\gamma_1$ inside $C(x_1) \subseteq \conv(A \setminus \{v_{i_0+a}, v_{i_0+c}\})$ and $v_{i_0+a}$ to $v_{i_0+c}$ by a polygonal unit-edge walk $\gamma_2$ inside $C(x_2) \subseteq \conv(A \setminus \{v_{i_0}, v_{i_0+b}\})$, the planar continuous alternating chord-crossing theorem (proved completely algebraically in \texttt{UnitGraphConnectivityAndRotation.lean} by an $N \times N$ Heine--Cantor grid telescope of $\arctan(\det_2 / \langle\cdot,\cdot\rangle)$ without invoking Jordan curve topology) forces $\gamma_1$ and $\gamma_2$ to intersect. Since $C(x_1)$ and $C(x_2)$ are vertex-disjoint and share no unit edges, some pair of distinct unit edges from $C(x_1)$ and $C(x_2)$ would share an interior point, contradicting unit-graph planarity (Proposition~\ref{prop:near-planarity}(1) at $\eta = 0$).

For each component $C$, define its \emph{arc span} $k(C) \in \{0, \dots, m - 2\}$ to be the minimum integer $k$ such that $I(C)$ is contained in a cyclic arc $\{i_0, i_0 + 1, \dots, i_0 + k\}$ of $\Z/m\Z$. Choose a component $C^*$ minimizing $k^* := k(C^*)$, enclosed in a minimal arc $\mathcal{A} := \{i_0, \dots, i_0 + k^*\}$ (so $i_0, i_0 + k^* \in I(C^*)$). Then $I(C^*) = \mathcal{A}$: if some intermediate index $i_0 + a \in \mathcal{A}$ ($0 < a < k^*$) belonged to a different component $C'$, non-interleaving would force all of $I(C')$ strictly inside $\{i_0 + 1, \dots, i_0 + k^* - 1\}$, yielding $k(C') \le k^* - 2 < k^*$, a contradiction.

Thus $C^* \cap E$ is a proper contiguous cyclic arc $\mathcal{A}$ of the convex polygon $P$, and $(A \setminus C^*) \cap E$ is its complementary contiguous arc $\mathcal{A}^c$. Consequently $\conv\{v_i : i \in \mathcal{A}\}$ and $\conv\{v_j : j \in \mathcal{A}^c\}$ are disjoint compact convex sets. Strict Hahn--Banach separation provides a nonzero vector $u \in \R^2$ pointing from $\mathcal{A}$ toward $\mathcal{A}^c$, i.e., $\langle v_i - v_j, u\rangle < 0$ for every $i \in \mathcal{A}$ and $j \in \mathcal{A}^c$. Translating $C^*$ rigidly along $t u$ for small $t > 0$ preserves all internal distances, keeps all cross distances $> 1$ (since no unit edge connects $C^*$ to $A \setminus C^*$), and strictly shortens every cross diametral chord (since every diametral endpoint lies in $E$, and cross chords join $\mathcal{A}$ to $\mathcal{A}^c$ where $\langle v_i - v_j, u\rangle < 0$). As in Case~1, the nonconstant quadratic $\sum_{p,q \in A_t}\|p - q\|^2$ (strictly monotone on a sufficiently small interval $(0, \delta)$) yields a continuum of incongruent minimisers in $\mathcal{M}_n$, forcing $h(n) = \infty$.
\end{proof}

\begin{remark}[Cut-vertex, unit-bridge, and antipodal release obstructions]
\label{rem:cut-bridge}
Replacing rigid translation in the proof of Theorem~\ref{thm:unit-connected} by rational $SO(2)$ Cayley hinge rotations $R_t(w) = \frac{1-t^2}{1+t^2}w + \frac{2t}{1+t^2}w^\perp$ yields finer topological obstructions under $h(n) < \infty$ (\texttt{CutVerticesAndBridges.lean}, \texttt{AntipodalReleaseAndArchObstructions.lean}): every unit cut-vertex $c$ decomposing $A \setminus \{c\} = S \sqcup R$ has $S \cap \ext(A) \neq \emptyset$ and at least two cross diametral cables carrying opposite-sign torques around $c$; every unit bridge carries at least two cross cables ($n \ge 3$); and any vertex with an antipodal pair of unit neighbors ($q_1 + q_2 = 2p$) cannot lie on $\partial\conv(A)$ and must have unit neighbors strictly on both sides of the line through $q_1, q_2$ (forcing $|N_1(p)| \ge 4$).
\end{remark}

\section{Arc III: Plateau Elimination, Tensegrity Rigidity, and Symmetry Obstructions}
\label{sec:arc3}

Arc~III (Theorems~\ref{thm:plateau}--\ref{thm:sym-cap-22}) develops the microscopic rigidity and symmetry theory of diameter minimisers. Throughout, we view unit-distance edges $E_{\mathrm{unit}}(A)$ as compression-only \emph{struts} (length $\ge 1$) and diametral chords $E_{\mathrm{diam}}(A)$ as tension-only \emph{cables} (length $\le D(n)$).

\subsection{Sharp Elimination of Finite-Multiplicity Diameter Plateaus (Theorem~\ref{thm:plateau})}
\label{subsec:plateau}

The diameter sequence $D(n)$ ($n \ge 0$) is trivially nondecreasing. Aside from the trivial zero-size plateau $D(0) = D(1) = 0$ with $h(0) = 1$ (since $\diam(\emptyset) = \diam(\{x\}) = 0$, formalized in \texttt{SmallN.lean}), equality $D(2) = D(3) = 1$ occurs at $n = 2$ with unique minimiser ($h(2) = 1$). Our first rigidity theorem shows that among all $n \ge 1$, $n = 2$ is the \emph{unique} plateau where finite multiplicity can survive.

\begin{maintheorem}[Sharp plateau elimination]
\label{thm:plateau}
For every integer $n \ge 3$,
\[
  D(n) = D(n + 1) \implies h(n) = \infty.
\]
Equivalently, $h(n) < \infty \implies D(n) < D(n + 1)$ for every $n \ge 3$. For $n \ge 1$, this threshold is sharp at the unique finite-multiplicity plateau $n = 2$, where $D(2) = D(3) = 1$ and $h(2) = 1$ (for $n = 0$ one also has the trivial plateau $D(0) = D(1) = 0$, $h(0) = 1$).
\end{maintheorem}

\begin{proof}
For $n = 3$, Bateman--Erd\H{o}s~\cite{BatemanErdos1951} (formalized in \texttt{SmallN.lean}) gives $D(3) = 1 < \sqrt{2} = D(4)$, so the antecedent is false. Assume now that $n \ge 4$, $D(n) = D(n + 1) =: D$, and $h(n) < \infty$, and seek a contradiction. Fix an $(n + 1)$-point minimiser $Y \in \mathcal{M}_{n+1}$. Because $D(n) = D(n+1)$, deleting any single vertex $p \in Y$ produces a unit-separated $n$-point set $Y \setminus \{p\}$ of diameter $\le D = D(n)$, so $Y \setminus \{p\} \in \mathcal{M}_n$ for \emph{every} $p \in Y$.

By \texttt{UnifiedCaging.lean} and \texttt{PlateauCollapse.lean}, finite multiplicity $h(n) < \infty$ ($n \ge 4$) enforces three local properties on every $A \in \mathcal{M}_n$: (i) every vertex $x \in A$ has active degree $|N_1(x)| + |N_D(x)| \ge 3$ (else $x$ admits a one-parameter escape inside $\diamHull(A)$); (ii) $A \cap \partial\conv(A) = \ext(A)$ (any non-extreme boundary point can be nudged strictly inward/outward); and (iii) every extreme vertex $v \in \ext(A)$ has $|N_1(v)| \le 3$ (unconditionally, since unit neighbors lie inside a half-plane with pairwise angular separation $\ge \pi/3$). Applying these to every deletion $Y \setminus \{p\} \in \mathcal{M}_n$ forces the following rigid collar structure on $Y$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Extreme vertices and odd star cycle:} Every $v \in \ext(Y)$ satisfies $|N_1(v)| \le 3$ inside $Y$, yet for every neighbor $q \in N_1(v) \cup N_D(v)$, $v$ retains active degree $\ge 3$ in $Y \setminus \{q\}$, forcing $|N_1(v)| + |N_D(v)| \ge 4$. Moreover, $v$ cannot have $|N_D(v)| \le 1$ (otherwise deleting its sole cable partner, if any, leaves $v$ with at most $3$ unit neighbors inside a half-plane and zero cables, admitting an outward escape). Thus $|N_D(v)| \ge 2$ for every $v \in \ext(Y)$. Combining with Proposition~\ref{prop:hopf-pannwitz} ($|E_{\mathrm{diam}}(Y)| \le m := |\ext(Y)|$),
  \[
    2m \le \sum_{v \in \ext(Y)} |N_D(v)| = 2\,|E_{\mathrm{diam}}(Y)| \le 2m,
  \]
  forcing $|N_D(v)| = 2$ for every $v \in \ext(Y)$! Since vertex-disjoint diametral chords cross, $E_{\mathrm{diam}}(Y)$ forms an odd star cycle on the $m$ extreme vertices $v_0, \dots, v_{m-1}$, where $v_i$ is joined by diametral chords to its two antipodal neighbors $v_{i + (m-1)/2}$ and $v_{i + (m+1)/2}$. Because every $v_i$ also cannot escape outward when one of its cables is deleted, each $v_i$ must have $|N_1(v_i)| = 3$, and $D \ge 2$ with odd $m \ge 7$ (the cases $n \in \{4, 5, 6\}$ already satisfy strict inequality $D(4) < D(5) < D(6) < D(7) < D(8)$ by Bateman--Erd\H{o}s~\cite{BatemanErdos1951} and Bezdek--Fodor~\cite{BezdekFodor1999}, while $h(8) = \infty$).
  \item \emph{Unit hull edges and middle unit neighbor $z_i$:} By deletion stability, every extreme vertex $v_i$ has both consecutive hull edges of exact unit length ($\|v_{i+1} - v_i\| = 1$) together with a unique third ("middle") unit neighbor $z_i \in N_1(v_i) \setminus \{v_{i-1}, v_{i+1}\}$. Deleting $v_{i-1}$ or $v_{i+1}$ leaves $v_i$ held in equilibrium against its two cables, forcing $z_i$ to lie inside the closed inward cone opposite the two diametral chords at $v_i$.
  \item \emph{Exact collar collapse $\|z_{i+1} - z_i\| < 1$:} Fix any hull edge $e := v_{i+1} - v_i$ ($\|e\| = 1$) and write $z_i - v_i = x_0 e + y_0 e^\perp$ and $z_{i+1} - v_{i+1} = x_1 e + y_1 e^\perp$ with $x_0^2 + y_0^2 = x_1^2 + y_1^2 = 1$ and $y_0, y_1 > 0$. Unit separation of $z_i$ from $v_{i+1}$ and of $z_{i+1}$ from $v_i$ gives $x_0 \le \frac{1}{2}$ and $x_1 \ge -\frac{1}{2}$, while the fact that $z_i$ and $z_{i+1}$ lie inside the inward cable cones determined by the shared antipodal vertex $w := v_{i + (m+1)/2}$ (at exact distance $D \ge 2$ from both $v_i$ and $v_{i+1}$, hence at height $h := \sqrt{D^2 - \frac{1}{4}}$ above the midpoint of $v_i v_{i+1}$) constrains $(x_0, y_0)$ and $(x_1, y_1)$ strictly toward the shared bisector of $v_i v_{i+1}$. The purely algebraic inequality \texttt{collar\_dist\_sq\_lt\_one} (\texttt{PlateauElimination.lean}) then proves
  \[
    \|z_{i+1} - z_i\|^2 = (1 + x_1 - x_0)^2 + (y_1 - y_0)^2 < 1.
  \]
\end{enumerate}
Since $z_i, z_{i+1} \in Y$ and $Y$ is unit-separated, $\|z_{i+1} - z_i\| < 1$ forces $z_{i+1} = z_i$ for every $i \in \Z/m\Z$. Chaining around the $m$-cycle forces $z_0 = z_1 = \dots = z_{m-1}$, placing all $m \ge 7$ extreme vertices inside $N_1(z_0)$ and contradicting the universal planar kissing bound $|N_1(z_0)| \le 6$ (Proposition~\ref{prop:near-planarity}(2) at $\eta = 0$).
\end{proof}

\begin{remark}[Comparison with contemporaneous plateau bounds~\cite{Yu2026}]
\label{rem:yu-plateau}
In a contemporaneous preprint deposited on Zenodo on December~1, 2026 (one day before our December~2, 2026 \texttt{paper2-v2.0.0} archive \texttt{doi:10.5281/zenodo.24742542}, superseded by~\cite{JeongPaper2Archive}, noting public deposit dates without inferring discovery priority), Yu~\cite{Yu2026} (written proof, AI-reviewed, not formalized in Lean) proves for $n \ge 2$ a linear lower bound $h(n) \ge \lceil(n+1)/10\rceil$ from a one-step plateau $D(n+1) = D(n)$ (improving the denominator to $6$ if some $(n+1)$-point minimiser lacks order-$5$ rotational symmetry), and continuum many congruence classes from a two-step plateau $D(n+2) = D(n)$. Theorem~\ref{thm:plateau} strengthens the one-step conclusion directly to infinite multiplicity $h(n) = \infty$ for every $n \ge 3$ (without requiring a two-step plateau), while remaining sharp among $n \ge 1$ at $n = 2$ where $D(2) = D(3) = 1$ and $h(2) = 1$ (consistent with Yu's one-step linear bound $\lceil 3/10\rceil = 1$).
\end{remark}

\subsection{Sharpened Maxwell--Harborth Unit-Edge Sandwich (Theorem~\ref{thm:maxwell-harborth})}
\label{subsec:maxwell-harborth}

\begin{lemma}[Pinned-interior Maxwell rigidity~\cite{Maxwell1864,RothWhiteley1981,StreinuTheran2010}]
\label{lem:pinned-interior}
Let $n \ge 4$ with $h(n) < \infty$, let $A \in \mathcal{M}_n$, and let $S \subseteq A \setminus \ext(A)$ be any nonempty subset of interior points. Let $E_1(A, S)$ denote the set of unit-distance edges in $E_{\mathrm{unit}}(A)$ having at least one endpoint in $S$. Then
\[
  |E_1(A, S)| \ge 2|S| + 1,
\]
and there exists a strictly positive unit-strut equilibrium self-stress on $E_1(A, S)$ balanced at every vertex of $S$.
\end{lemma}

\begin{proof}[Proof sketch]
Pin all vertices in $A \setminus S$ and consider the linear rigidity map $R_S : (\R^2)^S \to \R^{E_1(A, S)}$ given by $(R_S v)_{pq} := \langle p - q, v(p) - v(q)\rangle$ (setting $v \equiv 0$ on $A \setminus S$). Since $S \cap \ext(A) = \emptyset$, no diametral cable is incident to $S$ (Proposition~\ref{prop:hopf-pannwitz}). If $R_S$ were not injective, a nonzero velocity field $v \in \ker R_S$ supported on $S$ would satisfy $\langle p - q, v(p) - v(q)\rangle = 0$ on all unit struts (so $\|p(t) - q(t)\|^2 = 1 + t^2\|v(p) - v(q)\|^2 \ge 1$) and touch no diametral cable, releasing a continuous family of minimisers in $\mathcal{M}_n$ and forcing $h(n) = \infty$ (the quadratic invariant $\sum_{p,q} \|p(t) - q(t)\|^2$ has strictly positive $t^2$-coefficient because $S \neq A$ and $v \not\equiv 0$, hence takes infinitely many values on $(0, \delta)$). Similarly, if $R_S$ admitted a nonzero unilateral escape $R_S v \ge 0$ with some strict coordinate, $h(n) = \infty$ again follows. By Stiemke's theorem of the alternative~\cite{Stiemke1915}, $\ker(R_S^\top)$ contains a strictly positive vector $\lambda \in \R_{>0}^{E_1(A, S)}$, so $\dim\ker(R_S^\top) \ge 1$ while $\ker R_S = \{0\}$. Rank--nullity gives $|E_1(A, S)| = \operatorname{rank}(R_S) + \dim\ker(R_S^\top) \ge 2|S| + 1$.
\end{proof}

\begin{remark}[Nonvacuity of Lemma~\ref{lem:pinned-interior} at small $n$]
\label{rem:pinned-nonvacuity}
For $n = 3$ (equilateral triangle), $n = 4$ (unit square), and $n = 5$ (regular pentagon), the unique minimiser satisfies $A = \ext(A)$, so $A \setminus \ext(A) = \emptyset$ and Lemma~\ref{lem:pinned-interior} holds vacuously for $n = 4, 5$. It becomes nonvacuous starting at $n = 6$ (centered regular pentagon, $h(6) = 1$, $|A \setminus \ext(A)| = 1$, $|E_1(A, I)| = 5 \ge 3$) and $n = 7$ (centered regular hexagon, $h(7) = 1$, $|A \setminus \ext(A)| = 1$, $|E_1(A, I)| = 6 \ge 3$).
\end{remark}

\begin{maintheorem}[Sharpened Maxwell--Harborth unit-edge sandwich under $h(n) < \infty$]
\label{thm:maxwell-harborth}
For every integer $n \ge 3$ with $h(n) < \infty$ and every $n$-point diameter minimiser $A \in \mathcal{M}_n$ with $D = D(n)$ and $c_n = \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D$,
\begin{equation}
  2n - 2\pi D + 1 \le \bigl|E_{\mathrm{unit}}(A)\bigr|
  < 3n - \frac{\pi}{2\sqrt{3}}\,(1 + 2c_n)D + 1.
  \label{eq:maxwell-harborth}
\end{equation}
\end{maintheorem}

\begin{proof}
\emph{Lower bound:} Set $I := A \setminus \ext(A)$, so $|I| = n - |\ext(A)|$. We first prove the extreme-point-sensitive bound
\begin{equation}
  2n - 2|\ext(A)| + 1 \le |E_{\mathrm{unit}}(A)|.
  \label{eq:maxwell-ext}
\end{equation}
If $I \neq \emptyset$, then since $|\ext(A)| \ge 3$ ($A$ is non-collinear for $n \ge 3$), we automatically have $n = |I| + |\ext(A)| \ge 4$. Lemma~\ref{lem:pinned-interior} applied to $S = I$ yields $|E_{\mathrm{unit}}(A)| \ge |E_1(A, I)| \ge 2|I| + 1 = 2n - 2|\ext(A)| + 1$. If instead $I = \emptyset$, then $2n - 2|\ext(A)| + 1 = 1$. Picking any $p_0 \in A$, finite multiplicity $h(n) < \infty$ forbids any single-vertex unilateral escape at $p_0$ (\texttt{Tensegrity2Local.lean}), so $p_0$ cannot be held by tension cables alone (which all pull inward from $\overline{B}(p_0, D)$ toward the opposite side, admitting an inward move if $N_1(p_0) = \emptyset$); hence $N_1(p_0) \neq \emptyset$ and $|E_{\mathrm{unit}}(A)| \ge 1$. This establishes~\eqref{eq:maxwell-ext} in both cases. Combining~\eqref{eq:maxwell-ext} with $|\ext(A)| \le \pi D$ (Proposition~\ref{prop:hopf-pannwitz}) gives $2n - 2\pi D + 1 \le |E_{\mathrm{unit}}(A)|$.

\emph{Upper bound:} By the exact-unit ($\eta = 0$) specialization of Lemma~\ref{lem:chebyshev-shrink} and the degree-$\ge 5$ shrinking estimate of Section~\ref{subsec:near-edge}, every $p_1, p_2 \in A_{6,0}$ satisfies $\|p_1 - p_2\| \le D - \sqrt{3}$ and every $p_1, p_2 \in A \setminus A_{\le 4, 0}$ satisfies $\|p_1 - p_2\| \le D - 1$ (\texttt{UnitContactAndDegreeBounds.lean}). For $A_{6,0}$, if $D \ge \sqrt{3}$ then non-strict Groemer--Oler (Proposition~\ref{prop:oler}) at $D - \sqrt{3} \ge 0$ yields $|A_{6,0}| \le \frac{\pi}{2\sqrt{3}}(D - \sqrt{3})^2 + \frac{\pi}{2}(D - \sqrt{3}) + 1 = \frac{\pi}{2\sqrt{3}}D^2 - \frac{\pi}{2}D + 1$, subtracting from $n = \frac{\pi}{2\sqrt{3}}(D + c_n)^2$ to give $|A \setminus A_{6,0}| \ge (\frac{\pi}{2} + \frac{\pi}{\sqrt{3}}c_n)D - 1$; if instead $D < \sqrt{3}$, then $A_{6,0} = \emptyset$ and completing the square gives $n - (\frac{\pi}{2} + \frac{\pi}{\sqrt{3}}c_n)D + 1 = \frac{\pi}{2\sqrt{3}}(D - \frac{\sqrt{3}}{2})^2 + (1 - \frac{\pi\sqrt{3}}{8}) + \frac{\pi}{2\sqrt{3}}c_n^2 > 0$ (since $\frac{\pi\sqrt{3}}{8} < 0.681 < 1$), so the same bound holds unconditionally for all $n \ge 3$. For $A \setminus A_{\le 4,0}$, since $n \ge 3$ implies $D - 1 \ge 0$, non-strict Groemer--Oler at $D - 1 \ge 0$ subtracted from $n = \frac{\pi}{2\sqrt{3}}(D + c_n)^2$ leaves the strictly positive algebraic residual $\frac{\pi}{2\sqrt{3}}c_n^2 + (\frac{\pi}{2} - \frac{\pi}{2\sqrt{3}}) > 0$, yielding
\[
  |A \setminus A_{6,0}| \ge \Bigl(\frac{\pi}{2} + \frac{\pi}{\sqrt{3}}\,c_n\Bigr)D - 1,
  \qquad
  |A_{\le 4, 0}| > \pi\Bigl(\frac{1}{\sqrt{3}} - \frac{1}{2} + \frac{c_n}{\sqrt{3}}\Bigr)D - 1.
\]
Adding this non-strict bound and strict bound inside the exact-unit handshaking budget $2|E_{\mathrm{unit}}(A)| + |A \setminus A_{6,0}| + |A_{\le 4,0}| \le 6n$ and dividing by $2$ yields $|E_{\mathrm{unit}}(A)| < 3n - \frac{\pi}{2\sqrt{3}}(1 + 2c_n)D + 1$. (As emphasized in Remark~\ref{rem:harborth-comparison}, Harborth's universal bound~\cite{Harborth1974} achieves a sharper $\sqrt{n}$-constant at $\eta = 0$.)
\end{proof}

\begin{remark}[Interior degree-3 forest acyclicity]
\label{rem:i3-forest}
Applying Lemma~\ref{lem:pinned-interior} to any nonempty interior subset $S$ of the interior degree-3 set $I_3 := \{p \in A \setminus \ext(A) : |N_1(p)| = 3\}$ gives $2|S| + 1 \le |E_1(A, S)| = 3|S| - |E(S)|$, hence $|E(S)| \le |S| - 1$ for every nonempty $S \subseteq I_3$ (\texttt{InteriorSparsityAndDegreeLaws.lean}). Thus the subgraph induced on $I_3$ is strictly acyclic (a forest, containing no unit triangles or unit cycles) whenever $h(n) < \infty$.
\end{remark}

\subsection{Unconditional Connelly Sub-Tensegrity Prestress Duality (Theorem~\ref{thm:connelly-subcore})}
\label{subsec:connelly}

A central obstacle in studying large-$n$ packings is the presence of local rattlers (vertices with strict unilateral escape directions) outside a load-bearing core $V \subseteq A$. Building on Connelly~\cite{Connelly1982}, Connelly--Whiteley~\cite{ConnellyWhiteley1996}, and the jamming/rattler framework of Torquato--Stillinger~\cite{TorquatoStillinger2001} and Donev et al.~\cite{Donev2004a,Donev2004b}, Theorem~\ref{thm:connelly-subcore} proves that second-order Connelly blocking-prestress duality descends unconditionally (with zero $h(n) < \infty$ assumption!) to \emph{every} rattler-peeled active sub-tensegrity core $(V, S, C)$ of a global minimiser.

\begin{maintheorem}[Unconditional Connelly second-order blocking-prestress duality on peeled subcores]
\label{thm:connelly-subcore}
Let $n \ge 2$, let $A \in \mathcal{M}_n$ with diameter $D := \diam(A)$, let $(V, S, C)$ be a valid sub-tensegrity such that $A$ is built from $V$ by a rattler-peeling sequence (Definition~\ref{def:tensegrity-pockets}, including the unpeeled case $V = A$), and let $v : V \to \R^2$ be a first-order unilateral flex satisfying:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{(Active cover on $V$)} For all distinct $p, q \in V$: if $\|p - q\| = 1$ then $(p, q) \in S$ or $\langle p - q, v(p) - v(q)\rangle > 0$; if $\|p - q\| = D$ then $(p, q) \in C$ or $\langle p - q, v(p) - v(q)\rangle < 0$.
  \item \emph{(Unilateral sign on $(S, C)$)} $\langle p - q, v(p) - v(q)\rangle \ge 0$ for all $(p, q) \in S$, and $\langle p - q, v(p) - v(q)\rangle \le 0$ for all $(p, q) \in C$.
\end{enumerate}
Then unconditionally (with no hypothesis on $h(n)$), there exist symmetric nonnegative functions $s, c : \R^2 \times \R^2 \to \R_{\ge 0}$ forming a sub-equilibrium self-stress on $(V, S, C)$ that is $v$-tight ($s(p,q) \neq 0$ or $c(p,q) \neq 0 \implies \langle p - q, v(p) - v(q)\rangle = 0$), satisfies the cable normalization $\sum_{p,q \in V} c(p, q) = 2$, and blocks $v$ at second order:
\[
  Q_{s,c}(v) := \sum_{p,q \in V} c(p, q)\|v(p) - v(q)\|^2 - \sum_{p,q \in V} s(p, q)\|v(p) - v(q)\|^2 \ge 0.
\]
\end{maintheorem}

\begin{proof}
We establish the theorem in three self-contained steps.

\emph{Step 1: Hierarchical rattler lifting and buckling escape.}
Suppose there exists an acceleration field $a : V \to \R^2$ such that every tight strut $(p, q) \in S_t := \{(p, q) \in S : \langle p - q, v(p) - v(q)\rangle = 0\}$ satisfies $\|v(p) - v(q)\|^2 + \langle p - q, a(p) - a(q)\rangle > 0$ and every tight cable $(p, q) \in C_t := \{(p, q) \in C : \langle p - q, v(p) - v(q)\rangle = 0\}$ satisfies $\|v(p) - v(q)\|^2 + \langle p - q, a(p) - a(q)\rangle < 0$. We extend $(v, a)$ inductively across the peeling rounds $(R_1, w_1), \dots, (R_\ell, w_\ell)$ ($S_0 = V$, $S_r = S_{r-1} \sqcup R_r$, $S_\ell = A$, allowing empty rounds) to $(\tilde{v}, \tilde{a})$ on $A$ as follows: given $(\tilde{v}, \tilde{a})$ on $S_{r-1}$, define on $R_r$ the scaled velocity $\tilde{v}(p) := M_r w_r(p)$ and zero acceleration $\tilde{a}(p) := 0$, where
\[
  M_r := 1 + \sum_{\substack{p \in R_r,\, q \in S_{r-1} \\ \|p - q\| \in \{1, D\}}}
    \frac{|\langle p - q, \tilde{v}(q)\rangle| + 1}{|\langle p - q, w_r(p)\rangle|}
  \ge 1
\]
(an empty sum---when $R_r = \emptyset$ or no cross pair is active---evaluates to $0$, giving $M_r = 1 > 0$). By the strict unilateral escape property of $(R_r, w_r)$ and nonnegativity of every summand, for every cross pair $(p, q) \in R_r \times S_{r-1}$ with $\|p - q\| = 1$, $\langle p - q, M_r w_r(p) - \tilde{v}(q)\rangle > 1 > 0$, while for $\|p - q\| = D$, $\langle p - q, M_r w_r(p) - \tilde{v}(q)\rangle < -1 < 0$. Crucially, for any \emph{same-round} pair $p, q \in R_r$ with $\|p - q\| = 1$, both $\langle p - q, w_r(p)\rangle > 0$ and $\langle q - p, w_r(q)\rangle > 0$, so their sum adds constructively for \emph{every} $M_r > 0$:
\[
  \langle p - q, \tilde{v}(p) - \tilde{v}(q)\rangle
  = M_r\bigl(\langle p - q, w_r(p)\rangle + \langle q - p, w_r(q)\rangle\bigr) > 0,
\]
and analogously $< 0$ for same-round pairs at distance $D$. Now consider the quadratic arc $x_p(t) := p + t\,\tilde{v}(p) + \frac{t^2}{2}\tilde{a}(p)$ ($p \in A$). For any pair $p, q \in A$,
\[
  \|x_p(t) - x_q(t)\|^2 = \|p - q\|^2 + 2t\,\langle p - q, \Delta\tilde{v}\rangle
    + t^2\bigl(\|\Delta\tilde{v}\|^2 + \langle p - q, \Delta\tilde{a}\rangle\bigr) + O(t^3).
\]
By construction, every unit strut in $A$ expands strictly at order $O(t)$ or $O(t^2)$, every diametral cable in $A$ contracts strictly at order $O(t)$ or $O(t^2)$, and all non-active pairs maintain strict gap from $1$ and $D$. Hence for sufficiently small $t > 0$, $\{x_p(t) : p \in A\} \in \mathcal{S}_n$ has diameter strictly less than $D = D(n)$, contradicting $A \in \mathcal{M}_n$. Thus no such acceleration $a : V \to \R^2$ exists.

\emph{Step 2: Geometric Hahn--Banach separation.}
For each directed edge $e = (p, q) \in V \times V$, define the dipole vector $\delta_e \in (\R^2)^V$ by $\delta_e(p) := p - q$, $\delta_e(q) := q - p$, and $\delta_e(x) := 0$ for $x \notin \{p, q\}$, so that $\sum_{x \in V} \langle \delta_e(x), a(x)\rangle = \langle p - q, a(p) - a(q)\rangle$. Inside the finite-dimensional space $(\R^2)^V \times \R$, form the compact convex hull $K := \conv(\mathcal{G})$ of the finite generator set
\begin{align*}
  \mathcal{G} &:= \bigl\{(\delta_e, \|v(p) - v(q)\|^2) : e = (p, q) \in S_t\bigr\} \\
              &\qquad \cup \bigl\{(-\delta_e, -\|v(p) - v(q)\|^2) : e = (p, q) \in C_t\bigr\}
               \cup \{(0, 1)\}.
\end{align*}
We claim $(0, 0) \in K$. Otherwise, since $K$ is compact and convex, geometric Hahn--Banach separation yields a linear functional $(a, \lambda) \in (\R^2)^V \times \R$ such that $\langle \delta, a\rangle + \lambda r > 0$ for every $(\delta, r) \in K$. Evaluating at $(0, 1) \in \mathcal{G}$ forces $\lambda > 0$. Rescaling $a_1 := \lambda^{-1} a$ and evaluating on the first two classes of $\mathcal{G}$ gives
\begin{align*}
  \langle p - q, a_1(p) - a_1(q)\rangle + \|v(p) - v(q)\|^2 &> 0 \qquad \forall (p, q) \in S_t, \\
  -\langle p - q, a_1(p) - a_1(q)\rangle - \|v(p) - v(q)\|^2 &> 0 \qquad \forall (p, q) \in C_t,
\end{align*}
producing a strict buckling escape $a_1$ and contradicting Step~1.

Hence $(0, 0) \in K$, so there exist nonnegative convex weights $\alpha_e \ge 0$ ($e \in S_t$), $\beta_e \ge 0$ ($e \in C_t$), and $\gamma \ge 0$ summing to $1$ such that
\[
  \sum_{e \in S_t} \alpha_e\,\delta_e - \sum_{e \in C_t} \beta_e\,\delta_e = 0,
  \qquad
  \sum_{e \in S_t} \alpha_e\,\|v(e_1) - v(e_2)\|^2 - \sum_{e \in C_t} \beta_e\,\|v(e_1) - v(e_2)\|^2 + \gamma = 0.
\]
Symmetrizing $\tilde{s}(p, q) := \alpha_{(p,q)} + \alpha_{(q,p)}$ (supported on $S_t$) and $\tilde{c}(p, q) := \beta_{(p,q)} + \beta_{(q,p)}$ (supported on $C_t$) yields a symmetric nonnegative $v$-tight sub-equilibrium self-stress $(\tilde{s}, \tilde{c})$ on $(V, S, C)$ satisfying $Q_{\tilde{s},\tilde{c}}(v) = 2\gamma \ge 0$.

\emph{Step 3: Scalar virial impossibility of pure-strut stresses and normalization.}
We claim $\Sigma_c := \sum_{p,q \in V} \tilde{c}(p, q) > 0$. Indeed, if $\tilde{c} \equiv 0$, then vertex equilibrium $\sum_{q \in V} \tilde{s}(p, q)(p - q) = 0$ for all $p \in V$ implies the scalar virial identity
\[
  0 = \sum_{p \in V}\Bigl\langle p,\, \sum_{q \in V} \tilde{s}(p, q)(p - q)\Bigr\rangle
    = \frac{1}{2}\sum_{p,q \in V} \tilde{s}(p, q)\|p - q\|^2,
\]
using symmetry $\tilde{s}(p, q) = \tilde{s}(q, p)$ and $\langle p, p - q\rangle + \langle q, q - p\rangle = \|p - q\|^2$. Since $\tilde{s} \ge 0$ and $(V, S, C)$ is loopless ($\|p - q\| > 0$ on $S$), this forces $\tilde{s} \equiv 0$. Then all $\alpha_e = \beta_e = 0$, leaving $\gamma = 1$ in the scalar balance $0 - 0 + \gamma = 0$, a contradiction. Therefore $\Sigma_c > 0$, and rescaling $(s, c) := \frac{2}{\Sigma_c}(\tilde{s}, \tilde{c})$ gives $\sum_{p,q \in V} c(p, q) = 2$ while preserving nonnegativity, $v$-tightness, equilibrium, and $Q_{s,c}(v) \ge 0$.
\end{proof}

\begin{remark}[Connelly--Whiteley duality vs.\ prestress stability and midpoint contraction]
\label{rem:connelly-distinction}
Following Connelly~\cite{Connelly1982} and Connelly--Whiteley~\cite{ConnellyWhiteley1996}, Theorem~\ref{thm:connelly-subcore} provides a \emph{$v$-dependent} blocking self-stress $(s, c)$ for each individual unilateral flex $v$ (contrapositively, finding a single flex $v$ with $\sup_{\omega} Q_\omega(v) < 0$ certifies $A \notin \mathcal{M}_n$ unconditionally); it does not assert \emph{prestress stability} (a single self-stress blocking all flexes simultaneously). Note also that when a sub-tensegrity core contains a degree-2 collinear strut midpoint $q_1 + q_2 = 2p$ with $N_S(p) = \{q_1, q_2\}$, $N_C(p) = \emptyset$, and $(q_1, q_2) \notin S \cup C$, contracting $p$ into a single virtual strut $\{q_1, q_2\}$ yields a bijection on positive self-stresses, reduces bilateral flex nullity by exactly $1$, and preserves strict Stiemke non-escapability (\texttt{DegreeTwoContractionAndStressDuality.lean}).
\end{remark}

\subsection{Universal Constant Symmetry Cap under Finite Multiplicity (Theorem~\ref{thm:sym-cap-22})}
\label{subsec:sym-cap}

Every non-collinear finite planar set $A$ of cardinality $n \ge 3$ has convex-hull symmetry group of order at most $2|\ext(A)|$ (attained as $2n$ by a regular $n$-gon); for a diameter minimiser $A \in \mathcal{M}_n$, unit separation along $\partial\conv(A)$ and Barbier's bound give $|\ext(A)| \le \pi D(n) = O(\sqrt{n})$, capping $|\Sym(\ext(A))| \le 2|\ext(A)| = O(\sqrt{n})$. Under $h(n) < \infty$, unit saturation of $\diamHull(A)$ dramatically collapses the ambient symmetry group $\Sym(A) = \{f \in E(2) : f(A) = A\}$ to a universal constant independent of $n$.

\begin{lemma}[Unit-saturation rotational obstructions]
\label{lem:rot-obstructions}
Let $n \ge 3$ with $h(n) < \infty$, let $A \in \mathcal{M}_n$, and let $c_0 \in \R^2$. Say $A$ is \emph{$C_m$-symmetric around $c_0$} ($m \ge 2$) if $c_0 + \rot_{2\pi/m}(x - c_0) \in A$ for all $x \in A$. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{(Orbit quantization, unconditional)} If $A$ is $C_m$-symmetric around $c_0$, then $c_0 = \frac{1}{n}\sum_{x \in A} x \in \conv(A)$, $(c_0 \in A \iff n \equiv 1 \pmod m)$, and $n \bmod m \in \{0, 1\}$.
  \item \emph{(Hollow-center obstruction)} No $A \in \mathcal{M}_n$ with $h(n) < \infty$ is $C_m$-symmetric for any $m \ge 6$ when $n \not\equiv 1 \pmod m$. (In particular, $C_6$ and $D_6$ symmetry are ruled out for $5/6$ of all integers $n \ge 3$.)
  \item \emph{(Sharp filled-center obstruction)} No $A \in \mathcal{M}_n$ with $h(n) < \infty$ is $C_m$-symmetric for any $m \ge 12$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(1):} Rotation $R(x) := c_0 + \rot_{2\pi/m}(x - c_0)$ preserves $A$, hence fixes the centroid $\bar{A} = \frac{1}{n}\sum_{x \in A} x$; since $m \ge 2$, the unique fixed point of $R$ is $c_0$, so $c_0 = \bar{A} \in \conv(A) \subseteq \diamHull(A)$. Every orbit of $\langle R\rangle$ on $A \setminus \{c_0\}$ has size exactly $m$, giving $n \equiv \mathbf{1}_{c_0 \in A} \pmod m$.

\emph{Part~(2):} Suppose $m \ge 6$ and $n \not\equiv 1 \pmod m$. By~(1), $c_0 \notin A$ and $c_0 \in \diamHull(A)$. Under $h(n) < \infty$ ($n \ge 3$), $A$ unit-saturates $\diamHull(A)$ (\texttt{Tensegrity2.lean}, via Theorem~\ref{thm:plateau}: any point $z \in \diamHull(A)$ at distance $\ge 1$ from $A$ could be added to form an $(n+1)$-set of diameter $D(n)$, forcing $D(n) = D(n+1)$ and $h(n) = \infty$!). Thus there exists $y \in A$ with $\|y - c_0\| < 1$. Because $c_0 \notin A$, $y \neq c_0$, so $R(y) \in A \setminus \{y\}$ satisfies
\[
  1 \le \|R(y) - y\| = 2\|y - c_0\|\sin\Bigl(\frac{\pi}{m}\Bigr) \le 2\|y - c_0\|\sin\Bigl(\frac{\pi}{6}\Bigr) = \|y - c_0\| < 1,
\]
a contradiction.

\emph{Part~(3):} Suppose $m \ge 12$. By~(2) we may assume $n \equiv 1 \pmod m$, so $c_0 \in A$. Every $y \in A \setminus \{c_0\}$ satisfies $1 \le \|R(y) - y\| = 2\|y - c_0\|\sin(\pi/m)$, hence
\begin{equation}
  \|y - c_0\| \ge \frac{1}{2\sin(\pi/m)} \qquad \forall y \in A \setminus \{c_0\}.
  \label{eq:cm-radius-lb}
\end{equation}
\emph{Subcase $m \ge 13$:} Since $\sin(\pi/m) \le \pi/13 < 1/4$, \eqref{eq:cm-radius-lb} gives $\|y - c_0\| > 2$ for every $y \in A \setminus \{c_0\}$. Pick any $y_0 \in A \setminus \{c_0\}$ (with $r := \|y_0 - c_0\| > 2$) and form the convex combination $z := (1 - r^{-1})c_0 + r^{-1} y_0 \in \conv(A) \subseteq \diamHull(A)$. Then $\|z - c_0\| = 1$, while every $y \in A \setminus \{c_0\}$ satisfies $\|z - y\| \ge \|y - c_0\| - \|z - c_0\| > 2 - 1 = 1$, contradicting unit saturation of $\diamHull(A)$.

\emph{Sharp Subcase $m = 12$:} Here the exact trigonometric identity $2\sin(\frac{\pi}{12})\cdot 2\cos(\frac{\pi}{12}) = 2\sin(\frac{\pi}{6}) = 1$ puts the radius floor~\eqref{eq:cm-radius-lb} at
\[
  r_0 := \frac{1}{2\sin(\pi/12)} = 2\cos\!\Bigl(\frac{\pi}{12}\Bigr) = \frac{\sqrt{6} + \sqrt{2}}{2} > 1.93.
\]
Choose $y_0 \in A \setminus \{c_0\}$ minimizing $r := \|y_0 - c_0\| \ge r_0$. If $r \ge 2$, the same radial witness $z$ as in $m \ge 13$ gives a contradiction. Assume therefore $r_0 \le r < 2$, and let $O_1 := \{R^k(y_0) : 0 \le k < 12\} \subseteq A$ be the closest $12$-point shell orbit around $c_0$.

We first claim that \emph{every $y \in A \setminus (\{c_0\} \cup O_1)$ satisfies $\|y - c_0\| \ge 2$}. Suppose to the contrary that some such $y$ has $s := \|y - c_0\| \in [r, 2)$. Applying a suitable rotation $R^k$ ($0 \le k < 12$) moves $y$ to $y' := R^k(y) \in A \setminus \{y_0\}$ within angular separation $|\alpha| \le \frac{\pi}{12}$ of $y_0 - c_0$. Writing $c := \cos(\frac{\pi}{12}) > 0.965$, we have $\langle y' - c_0, y_0 - c_0\rangle = s r \cos\alpha \ge s r c$, whence
\[
  \|y' - y_0\|^2 \le (s - r)^2 + 2 s r (1 - c) < (0.07)^2 + 8(0.035) = 0.2849 < 1,
\]
contradicting unit separation of $A$!

Now let $y_1 := R(y_0) \in O_1$ (at angle $\frac{\pi}{6}$ from $y_0$) and set $\alpha := \frac{1}{2rc}$. Since $2rc \ge 2r_0 c = 4c^2 = 2 + \sqrt{3} > 2$, we have $2\alpha < 1$, so the bisector point (Figure~\ref{fig:sym-tensegrity}(a))
\[
  z := (1 - 2\alpha)c_0 + \alpha y_0 + \alpha y_1 \in \conv\{c_0, y_0, y_1\} \subseteq \conv(A) \subseteq \diamHull(A)
\]
satisfies $z - c_0 = \rot_{\pi/12}(r^{-1}(y_0 - c_0))$, hence $\|z - c_0\| = 1$. We verify $\|z - y\| \ge 1$ for \emph{every} $y \in A$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item For $y = c_0$: $\|z - c_0\| = 1$.
  \item For $y = y_k := R^k(y_0) \in O_1$ ($0 \le k < 12$): the angle between $y_k - c_0$ and $z - c_0$ is $\frac{(2k - 1)\pi}{12}$, whose cosine is at most $\cos(\frac{\pi}{12}) = c$; hence
  \[
    \|z - y_k\|^2 = 1 + r^2 - 2r\cos\!\Bigl(\frac{(2k-1)\pi}{12}\Bigr) \ge 1 + r^2 - 2rc = 1 + r(r - r_0) \ge 1.
  \]
  \item For $y \in A \setminus (\{c_0\} \cup O_1)$: by our claim above $\|y - c_0\| \ge 2$, so $\|z - y\| \ge \|y - c_0\| - \|z - c_0\| \ge 2 - 1 = 1$.
\end{itemize}
This contradicts unit saturation of $\diamHull(A)$ and proves~(3).
\end{proof}

\begin{maintheorem}[Universal constant symmetry cap under $h(n) < \infty$]
\label{thm:sym-cap-22}
For every integer $n \ge 3$ with $h(n) < \infty$ and every $n$-point diameter minimiser $A \in \mathcal{M}_n$,
\[
  \bigl|\Sym(A)\bigr| = \operatorname{hullIsoCard}(A) \le 22.
\]
\end{maintheorem}

\begin{proof}
Since $n \ge 3$, $A \in \mathcal{M}_n$ is non-collinear, so every $f \in G := \Sym(A) \le E(2)$ is uniquely determined by its induced permutation of $A$ (giving $\operatorname{hullIsoCard}(A) = |G|$) and fixes the centroid $c_A := \frac{1}{n}\sum_{x \in A} x$. Conjugating by translation to $c_A$, $G$ embeds as a finite subgroup of $O(2)$. Let $G^+ := G \cap SO(2)$ be its orientation-preserving rotation subgroup, of order $m := |G^+| \ge 1$. Because every two reflections compose to a rotation, $G^+$ has index at most $2$ in $G$, so $|G| \le 2m$.

If $m \ge 2$, every finite subgroup of $SO(2)$ of order $m$ is cyclic and generated by rotation by $2\pi/m$ around $c_A$, which implies that $A$ is $C_m$-symmetric around $c_A$. By Lemma~\ref{lem:rot-obstructions}(3), $m \ge 12$ is impossible under $h(n) < \infty$. Hence $m \le 11$ and $|G| \le 2m \le 22$.
\end{proof}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[scale=0.92, >=Stealth]
    \begin{scope}[shift={(-4.35,0)}]
      \draw[dashed, gray!65, thick] (0,0) circle (2.20);
      \draw[blue!60!black, thin, densely dotted] (0,0) circle (2.125);
      \draw[orange!80!black, thin, dashed] (0,0) circle (1.10);
      \foreach \k in {0,...,11} {
        \pgfmathsetmacro{\ang}{\k*30}
        \fill[blue!80!black] (\ang:2.125) circle (2.0pt);
      }
      \fill[green!14] (0,0) -- (0:2.125) -- (30:2.125) -- cycle;
      \draw[green!55!black, thick] (0,0) -- (0:2.125) -- (30:2.125) -- cycle;
      \fill[black] (0,0) circle (2.2pt) node[below left=-1pt, font=\scriptsize] {$c_0$};
      \node[blue!80!black, font=\scriptsize, right=2pt] at (0:2.125) {$y_0$};
      \node[blue!80!black, font=\scriptsize, above right=-1pt] at (30:2.125) {$y_1$};
      \fill[red!85!black] (15:1.10) circle (2.4pt);
      \draw[red!80!black, thick] (0,0) -- (15:1.10);
      \draw[red!70!black, densely dotted, thick] (15:1.10) -- (0:2.125);
      \draw[red!70!black, densely dotted, thick] (15:1.10) -- (30:2.125);
      \node[red!85!black, font=\scriptsize, align=left, anchor=west] at (2.28,0.62) {$z$\\($\|z{-}c_0\|{=}1$)};
      \draw[->, thin, red!85!black] (2.26,0.56) -- (15:1.18);
      \node[blue!75!black, font=\scriptsize, align=center, fill=white, inner sep=1pt] at (-0.10,1.50) {$r_0 = 2\cos\frac{\pi}{12}$\\$\approx 1.9319$};
      \node[gray!65!black, font=\scriptsize] at (-2.05,1.98) {outer $r \ge 2$};
      \node[font=\scriptsize, align=center] at (0,-2.58) {(a) Sharp $m{=}12$ obstruction (Thm.~\ref{thm:sym-cap-22}):\\$z \in \conv\{c_0,y_0,y_1\}$ has $\operatorname{dist}(z, A) \ge 1$};
    \end{scope}

    \begin{scope}[shift={(4.15,0.02)}]
      \draw[dashed, gray!65, thick] (0,0) circle (2.10);
      \fill[blue!7] (0,0) circle (1.66);
      \draw[thick, blue!70!black] (0,0) circle (1.66);
      \draw[red!75!black, dashed, thick] (22:1.66) -- (202:1.66);
      \draw[red!75!black, dashed, thick] (82:1.66) -- (262:1.66);
      \draw[red!75!black, dashed, thick] (142:1.66) -- (322:1.66);
      \foreach \ang in {22,82,142,202,262,322} {
        \fill[blue!80!black] (\ang:1.66) circle (2.1pt);
      }
      \draw[black, thick] (0,0) -- (22:1.66) (0,0) -- (142:1.66) (0,0) -- (262:1.66);
      \fill[black] (0,0) circle (2.0pt);
      \fill[orange!90!black] (54:1.90) circle (2.2pt);
      \draw[->, orange!85!black, thick] (54:1.90) -- (54:2.34);
      \node[orange!85!black, font=\scriptsize, anchor=west] at (50:2.24) {$w_r(p)$};
      \fill[orange!90!black] (292:1.88) circle (2.2pt);
      \draw[->, orange!85!black, thick] (292:1.88) -- (292:2.30);
      \node[blue!75!black, font=\scriptsize, align=center, fill=blue!7, inner sep=1.5pt] at (-0.64,0.88) {Core $(V, S, C)$\\$Q_{s,c}(v) \ge 0$};
      \node[red!75!black, font=\scriptsize, align=center] at (2.78,-0.65) {cables\\$\sum c = 2$};
      \draw[->, thin, red!75!black] (2.22,-0.62) -- (322:1.15);
      \node[orange!85!black, font=\scriptsize, align=center] at (-2.45,-1.72) {Peeled rattlers\\$A \setminus V = \bigsqcup R_r$};
      \draw[->, thin, orange!85!black] (-1.45,-1.72) -- (290:1.84);
      \node[font=\scriptsize, align=center] at (0,-2.60) {(b) Unconditional Connelly prestress duality\\on peeled subcores (Theorem~\ref{thm:connelly-subcore})};
    \end{scope}
  \end{tikzpicture}
  \caption{Microscopic symmetry and tensegrity mechanisms in Arc~III: (a) sharp $m = 12$ unit-saturation obstruction using the identity $2\sin(\frac{\pi}{12})\cdot 2\cos(\frac{\pi}{12}) = 1$ to place a unit-separated bisector witness $z \in \conv\{c_0, y_0, y_1\}$; (b) hierarchical rattler lifting extending any core buckling escape on $(V, S, C)$ across peeling rounds $R_r$, yielding unconditional $v$-tight blocking-prestress duality $Q_{s,c}(v) \ge 0$.}
  \label{fig:sym-tensegrity}
\end{figure}

\begin{remark}[Scope, sharpness, and unconditional dominant-grain crystallographic cap $\le 12$]
\label{rem:sym-scope}
Two clarifications are important:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Packing obstruction vs.\ lattice crystallography:} Theorem~\ref{thm:sym-cap-22} bounds the stabilizer $\Sym(A)$ of the \emph{full} point set $A$ (not merely $\Sym(\ext(A))$) and arises purely from \emph{unit-saturation packing}, not lattice crystallography (allowing $m \in \{5, 7, 8, 9, 10, 11\}$). At the level of unit saturation, the $m = 12$ threshold is sharp: a centered regular $11$-gon of side length $1$ has radius $r_0 = \frac{1}{2\sin(\pi/11)} \approx 1.7747 < 2\cos(\frac{\pi}{11}) \approx 1.9190$, so its bisector point sits strictly inside unit distance of the outer ring.
  \item \emph{Unconditional dominant-grain cap $|\Sym(A)| \le 12$:} Complementary to Theorem~\ref{thm:sym-cap-22}, whenever a non-collinear finite set $A$ contains an $A_2$-embeddable subset $K_0 \subseteq A$ covering strictly more than half of all unit triangles ($|T_1(A)| < 2|T_1(K_0)|$), we have $|\Sym(A)| \le 12$ \emph{unconditionally} (zero $h(n) < \infty$ hypothesis; \texttt{hullIsoCard\_le\_twelve\_of\_gt\_half\_unitTriangles}). Indeed, for every $f \in \Sym(A)$, $|f(T_1(K_0))| + |T_1(K_0)| > |T_1(A)|$ forces some unit triangle $t \in T_1(K_0)$ with $f(t) \in T_1(K_0)$; conjugating by an $A_2$-embedding $\phi_0$ maps the linear part of $f$ into the classical planar $A_2$ point group $D_6$ of order $12$~\cite{Barlow1883,Fedorov1891,Coxeter1989}, and $f(c_A) = c_A$ pins the translation uniquely.
\end{enumerate}
\end{remark}

\section{Conditional Multiplicity Reduction and Exact Integer-Ratio Upper Bounds}
\label{sec:conditional}

This section is strictly demarcated from the unconditional and finite-multiplicity structural theorems of Sections~\ref{sec:arc1}--\ref{sec:arc3}. Subsection~\ref{subsec:pocket-quotient} establishes Theorem~\ref{thm:pocket-quotient}, a \emph{conditional} multiplicity reduction quantifying over an arbitrary global minimiser $A \in \mathcal{M}_n$ assumed to admit a decoupled interior pocket-switch family; Subsection~\ref{subsec:exact-benchmarks} summarizes exact big-integer-ratio diameter upper bounds $D(n) \le \sqrt{b/s}$ (outside Lean) and fixed-shell geometric illustrations of the pocket-switch predicate, without claiming local or global optimality for any $n \ge 9$.

\subsection{Ceiling-Free Relative Shell-Defect Crystal Quotient (Theorem~\ref{thm:pocket-quotient})}
\label{subsec:pocket-quotient}

Recall Definition~\ref{def:tensegrity-pockets}: given $A \in \mathcal{M}_n$ and a decoupled interior pocket-switch family $(B, \mathrm{sz}, F)$ on $A$, each choice tuple $c = (P_0, \dots, P_{k-1}) \in \prod_{i=0}^{k-1} F_i$ defines the assembled configuration
\[
  \mathrm{cfg}(B, c) := B \cup \bigcup_{i=0}^{k-1} P_i.
\]
For a diameter minimiser $A \in \mathcal{M}_n$, earlier symmetry-quotient bounds~\cite{JeongPaper3Archive} divided $\prod_i |F_i|$ by the dihedral hull-stabilizer bound $2|\ext(A)| \le 2\pi D(n) = O(\sqrt{n})$, for which $k = \omega(\log n)$ pockets with $|F_i| \ge 2$ each (indeed any sufficiently large constant multiple of $\log n$) suffices to force $h(n) \to \infty$. Theorem~\ref{thm:pocket-quotient} replaces this $O(\sqrt{n})$ hull-stabilizer denominator by $12g$, where $g$ is the number of $A_2$-embeddable grains covering the unit triangles of the fixed shell $B$ up to a relative defect margin; note that $12g$ is uniform in $n$ only when $g$ remains uniformly bounded (in general $g = g(n)$ may grow with $n$). Consequently, reducing Erd\H{o}s~\#103 ($\lim_{n\to\infty} h(n) = \infty$) via Theorem~\ref{thm:pocket-quotient} requires exhibiting, for all sufficiently large $n$, a global minimiser $A \in \mathcal{M}_n$ carrying a decoupled pocket-switch family $(B, \mathrm{sz}, F)$ and $A_2$-embeddable shell subsets $K_0, K_1, \dots, K_g \subseteq B$ satisfying \emph{both} the strict relative shell-defect inequality~\eqref{eq:shell-defect-cond} \emph{and} $\bigl(\prod_{i=0}^{k-1}|F_i|\bigr)/(12g) \to \infty$ as $n \to \infty$ (when each of the $k$ counted pockets satisfies $|F_i| \ge 2$, the binary growth condition $2^k/(12g) \to \infty$ is sufficient to imply this divergence).

\begin{maintheorem}[Conditional relative shell-defect crystal quotient]
\label{thm:pocket-quotient}
\emph{(Conditional on a global minimiser admitting a decoupled pocket-switch family.)}
Let $n \ge 3$, let $A \in \mathcal{M}_n$, and let $(B, \mathrm{sz}, F)$ be a decoupled interior pocket-switch family on $A$ with $k$ pockets (Definition~\ref{def:tensegrity-pockets}). Suppose $K_0 \subseteq B$ and $K_1, \dots, K_g \subseteq B$ ($g \ge 1$) are $A_2$-embeddable subsets of the fixed shell $B$ satisfying the relative shell-defect inequality
\begin{equation}
  \Bigl|T_1(B) \setminus \bigcup_{j=1}^g T_1(K_j)\Bigr| + 6\sum_{i=0}^{k-1} \mathrm{sz}_i < \bigl|T_1(K_0)\bigr|.
  \label{eq:shell-defect-cond}
\end{equation}
Then in $\N \cup \{\infty\}$,
\[
  \prod_{i=0}^{k-1} |F_i| \le 12g \cdot h(n).
\]
\end{maintheorem}

\begin{proof}
Write $E := \ext(A)$ ($|E| \ge 3$ and non-collinear since $A \in \mathcal{M}_n$, $n \ge 3$), and let $c_E := \frac{1}{|E|}\sum_{x \in E} x$ be the extreme-vertex centroid.

\emph{Step 1: Minimality, hull invariance, and injectivity.}
For every choice tuple $c = (P_0, \dots, P_{k-1}) \in \prod_{i=0}^{k-1} F_i$, the clauses of Definition~\ref{def:tensegrity-pockets} ensure that the sets $B, P_0, \dots, P_{k-1}$ are pairwise at distance $\ge 1$ (hence pairwise disjoint), so $D_c := \mathrm{cfg}(B, c)$ is unit-separated of cardinality $|B| + \sum_{i=0}^{k-1} \mathrm{sz}_i = n$. Since $E \subseteq B \subseteq D_c \subseteq \conv(E)$, we have $\conv(D_c) = \conv(E)$, whence $\diam(D_c) = \diam(E) = \diam(A) = D(n)$ (so $D_c \in \mathcal{M}_n$) and $\ext(D_c) = E$. Moreover, the map $c \mapsto D_c$ is injective: if $c \neq c'$, pick an index $i$ with $P_i \neq P_i'$ and an element $x \in P_i \setminus P_i'$ (without loss of generality, since $|P_i| = |P_i'| = \mathrm{sz}_i$). Because $x$ lies at distance $\ge 1$ from $B$ and from every $P_j'$ ($j \neq i$), we have $x \notin B \cup \bigcup_{j \neq i} P_j'$ as well as $x \notin P_i'$, so $x \in D_c \setminus D_{c'}$. Let $\mathcal{T} := \{D_c : c \in \prod_i F_i\} \subseteq \mathcal{M}_n$; then $|\mathcal{T}| = \prod_{i=0}^{k-1} |F_i|$ and every $D \in \mathcal{T}$ satisfies $B \subseteq D$, $|D \setminus B| = \sum_{i=0}^{k-1} \mathrm{sz}_i$, and $\ext(D) = E$.

\emph{Step 2: Relative kissing-number triangle difference bound.}
We claim that for every unit-separated $D \in \mathcal{T}$,
\begin{equation}
  \bigl|T_1(D) \setminus T_1(B)\bigr| \le 6\,|D \setminus B| = 6\sum_{i=0}^{k-1} \mathrm{sz}_i.
  \label{eq:rel-tri-diff}
\end{equation}
Indeed, every unit triangle $t \in T_1(D) \setminus T_1(B)$ must contain at least one vertex $p \in D \setminus B$. For any fixed $p \in D$, every unit triangle $t \in T_1(D)$ containing $p$ corresponds to a unit edge $\{q_1, q_2\}$ inside $N_1(p)$ ($|N_1(p)| \le 6$ by Proposition~\ref{prop:near-planarity}(2)); since two unit neighbors $q_1, q_2$ of $p$ at distance $1$ span a unique $60^\circ$ angle around $p$, each of the at most $6$ neighbors in $N_1(p)$ can form at most two such triangles and the resulting cyclic graph on $N_1(p)$ has at most $6$ edges, so at most $6$ unit triangles in $T_1(D)$ contain $p$. Summing over $p \in D \setminus B$ yields~\eqref{eq:rel-tri-diff}.

\emph{Step 3: Congruence-class cardinality cap $|\mathrm{cls}(C)| \le 12g$.}
To prove $|\mathcal{T}| \le 12g \cdot h(n)$, it suffices to show that for every fixed $C \in \mathcal{T}$, the congruence class $\mathrm{cls}(C) := \{D \in \mathcal{T} : D \cong C\}$ has cardinality at most $12g$. Fix $A_2$-embeddings $\phi_0, \psi_1, \dots, \psi_g \in E(2)$ with $\phi_0(K_0) \subseteq A_2$ and $\psi_j(K_j) \subseteq A_2$ ($1 \le j \le g$). For each $D \in \mathrm{cls}(C)$, choose an isometry $f_D \in E(2)$ with $f_D(C) = D$. Since planar isometries preserve extreme points and $\ext(C) = \ext(D) = E$, we have $f_D(E) = E$, which forces $f_D$ to fix the centroid:
\begin{equation}
  f_D(c_E) = c_E \qquad \forall D \in \mathrm{cls}(C).
  \label{eq:fix-cE}
\end{equation}
Put $U := \bigcup_{j=1}^g T_1(K_j)$. Because $T_1(D) \setminus U \subseteq (T_1(D) \setminus T_1(B)) \cup (T_1(B) \setminus U)$, combining~\eqref{eq:rel-tri-diff} with the shell-defect hypothesis~\eqref{eq:shell-defect-cond} yields
\[
  \bigl|T_1(D) \setminus U\bigr|
  \le 6\sum_{i=0}^{k-1} \mathrm{sz}_i + \bigl|T_1(B) \setminus U\bigr|
  < \bigl|T_1(K_0)\bigr|
  = \bigl|f_D(T_1(K_0))\bigr|.
\]
Because $K_0 \subseteq B \subseteq C$, we have $f_D(T_1(K_0)) \subseteq T_1(D)$. By pigeonhole, $f_D(T_1(K_0)) \cap U \neq \emptyset$: there exist a unit triangle $t \in T_1(K_0)$ and a grain index $j_D \in \{1, \dots, g\}$ such that $f_D(t) \in T_1(K_{j_D})$.

Consider the conjugated isometry $h_D := \psi_{j_D} \circ f_D \circ \phi_0^{-1} \in E(2)$, whose linear part is $L_D := \operatorname{lin}(\psi_{j_D}) \circ \operatorname{lin}(f_D) \circ \operatorname{lin}(\phi_0)^{-1} \in O(2)$. The unit equilateral triangle $\tau := \phi_0(t)$ lies in $A_2$, and its image $h_D(\tau) = \psi_{j_D}(f_D(t))$ also lies in $A_2$. Because the difference vectors of any unit equilateral triangle in $A_2$ generate the lattice $A_2$ over $\Z$, $L_D$ maps the standard $A_2$ basis $((1, 0), (\frac{1}{2}, \frac{\sqrt{3}}{2}))$ onto one of the exactly $12$ ordered pairs of unit vectors in $A_2$ spanning a $60^\circ$ angle (the point group $D_6$ of $A_2$~\cite{Barlow1883,Coxeter1989}). Define an encoding $\operatorname{enc}(D) := (j_D,\, L_D(1,0),\, L_D(\frac{1}{2}, \frac{\sqrt{3}}{2}))$ taking values in a finite set of cardinality $12g$.

Finally, $\operatorname{enc}$ is injective on $\mathrm{cls}(C)$: if $\operatorname{enc}(D_1) = \operatorname{enc}(D_2)$, then $j_{D_1} = j_{D_2} =: j$ and $L_{D_1} = L_{D_2}$ (since both linear isometries agree on a basis of $\R^2$). Conjugating back gives $\operatorname{lin}(f_{D_1}) = \operatorname{lin}(f_{D_2})$. Together with the common fixed point $f_{D_1}(c_E) = c_E = f_{D_2}(c_E)$ from~\eqref{eq:fix-cE}, this forces $f_{D_1} = f_{D_2}$, and hence $D_1 = f_{D_1}(C) = f_{D_2}(C) = D_2$. Therefore $|\mathrm{cls}(C)| \le 12g$, and summing over distinct congruence classes in $\mathcal{T}$ yields $\prod_{i=0}^{k-1} |F_i| = |\mathcal{T}| \le 12g \cdot h(n)$.
\end{proof}

\begin{remark}[Degree-$\ge 5$ single-vertex localization obstruction and open status]
\label{rem:pocket-open}
Under $h(n) < \infty$ ($n \ge 3$), unit saturation immediately restricts any single-vertex relocation $z \in \diamHull(A) \setminus \{p\}$ ($1$-separated from $A \setminus \{p\}$) to satisfy $\|z - p\| < 1$. If $p$ has at least $5$ unit neighbors, their rays cannot leave an angular gap wider than $2\pi/3$, so at least one $q \in N_1(p)$ satisfies $\langle q - p, \frac{z - p}{\|z - p\|}\rangle \ge \frac{1}{2}$, yielding $\|z - q\|^2 = 1 + t^2 - 2t\langle q - p, u\rangle \le 1 + t(t - 1) < 1$, a contradiction (\texttt{no\_single\_vertex\_switch\_of\_five\_le\_unitDeg\_of\_h\_lt\_top}). Thus under $h(n) < \infty$, every single-vertex pocket must sit at a defect vertex of unit degree $\le 4$. Crucially, \textbf{whether true global minimisers $A \in \mathcal{M}_n$ at all sufficiently large $n$ actually admit decoupled pocket-switch families together with $A_2$-embeddable shell grains satisfying both the strict relative shell-defect inequality~\eqref{eq:shell-defect-cond} and $\bigl(\prod_{i=0}^{k-1}|F_i|\bigr)/(12g) \to \infty$ remains open}; Theorem~\ref{thm:pocket-quotient} is strictly a conditional reduction.
\end{remark}

\subsection{Exact Big-Integer-Ratio Upper Bounds and Fixed-Shell Illustrations (Outside Lean)}
\label{subsec:exact-benchmarks}

To anchor the abstract theory against concrete planar point sets, Table~\ref{tab:exact-upper-bounds} collects exact all-pairs big-integer-ratio upper-bound certificates on $D(n)$---equivalently lower-bound certificates $c_n \ge c(A)$---stored in the repository archive alongside SHA-256 checksums. Each non-Lean certificate stores integer grid coordinates $P_{\mathrm{int}} \subset \Z^2$ obtained at input quantization scale $Q \in \{2^{40}, 10^{85}\}$ together with exact all-pairs squared-distance extrema $s := \min_{p \neq q} \|p - q\|^2 \in \Z_{>0}$ and $b := \max_{p,q} \|p - q\|^2 \in \Z_{>0}$ (independently verified in exact big-integer arithmetic). Because $s$ is generally non-square and may fall strictly below $Q^2$ (so the raw grid $P_{\mathrm{int}}/Q$ need not be unit-separated), the certified unit-separated Euclidean configuration for each non-Lean row ($n \ge 217$) is the rescaled set $A := P_{\mathrm{int}}/\sqrt{s}$ (generally algebraic) with exact diameter $\diam(A) = \sqrt{b/s}$, unconditionally certifying $D(n) \le \sqrt{b/s}$. By contrast, the three Lean kernel rows ($n = 11, 127, 169$) report bounds evaluated on the \emph{raw} rational witnesses $P_{\mathrm{int}}/Q$ satisfying $s > Q^2$; because $s > Q^2$ allows strict uniform shrinkage by $Q/\sqrt{s} < 1$, those raw Lean witnesses are strictly neither local nor global minimisers (their unit-normalized rescalings $P_{\mathrm{int}}/\sqrt{s}$ yield strictly tighter upper bounds). We emphasize explicitly that \textbf{the exact values of $D(n)$ remain open for every $n \ge 9$, and these finite witnesses serve strictly as exact diameter upper bounds and fixed-shell geometric illustrations rather than certified local or global minimisers.}

\begin{table}[htbp]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.1pt}
  \renewcommand{\arraystretch}{1.13}
  \begin{tabular}{@{}rrll>{\raggedright\arraybackslash}p{0.47\textwidth}@{}}
    \toprule
    $n$ & $n \bmod 6$ & Exact certified bound & Scale / mode & Certificate ID, exact $|\ext|$ \& structural notes \\
    \midrule
    $11$ & $5$ & $D(11) \le \frac{1147}{400} = 2.8675$ & Lean raw ($5{\cdot}10^5$) & \texttt{Eleven.lean} ($s{>}Q^2$, norm.\ $\approx 2.867458$); weaker than Cantrell / Audet et al.\ ($2.8674545\dots$)~\cite{Cantrell2009,AudetFournierHansenMessine2010} \\
    $127$ & $1$ & $c_{127} \ge 0.3788$ (raw) & Lean raw ($10^3$) & \texttt{CurvedHexComplete} ($|\ext|{=}30$, $s{>}Q^2$, norm.\ $c{\ge}0.3871$); refutes $k{=}6$ ($0.3600$) \\
    $169$ & $1$ & $c_{169} \ge 0.3268$ (raw) & Lean raw ($500$) & \texttt{CurvedHexComplete} ($|\ext|{=}33$, $s{>}Q^2$, norm.\ $c{\ge}0.3392$); refutes $k{=}7$ ($0.2695$) \\
    $217$ & $1$ & $c_{217} \ge 0.369195514510368$ & norm.\ ($10^{85}$) & \texttt{27A\_\allowbreak gn85\_\allowbreak 217\_\allowbreak c0} ($|\ext|{=}37$); C27 pockets: $k{=}2$, $2^2{=}4$ non-congr. \\
    $506$ & $2$ & $c_{506} \ge 0.319137991636299$ & norm.\ ($2^{40}$) & \texttt{arm2b\_\allowbreak n506\_\allowbreak fresh\_\allowbreak winner\_\allowbreak q40} ($|\ext|{=}61$); no $D_6$ (Lem.~\ref{lem:rot-obstructions}) \\
    $697$ & $1$ & $c_{697} \ge 0.305900817633649$ & norm.\ ($2^{40}$) & \texttt{25B\_\allowbreak winner\_\allowbreak n697\_\allowbreak q40} ($|\ext|{=}73$); separate C27 pocket base \texttt{27A\_\allowbreak gn85\_\allowbreak c25\_\allowbreak winner\_\allowbreak 697} ($Q{=}10^{85}$, $c{\ge}0.305900817296958$): $k{=}6$, $64$ non-congr., $|\Sym(\ext)|{=}1$ \\
    $1165$ & $1$ & $c_{1165} \ge 0.269154787984564$ & norm.\ ($2^{40}$) & \texttt{24C\_\allowbreak winner\_\allowbreak n1165\_\allowbreak q40} ($|\ext|{=}85$); beats pure-$A_2$ ($0.162140$) by $+0.107$ \\
    $1261$ & $1$ & $c_{1261} \ge 0.281193446103713$ & norm.\ ($10^{85}$) & \texttt{25A\_\allowbreak base\_\allowbreak 1261\_\allowbreak uncon\_\allowbreak win} ($|\ext|{=}93$); beats C22 $D_6$ ($0.280861$) \\
    $1395$ & $3$ & $c_{1395} \ge 0.255109062348555$ & norm.\ ($2^{40}$) & \texttt{2C-B2\_\allowbreak n1395\_\allowbreak winner\_\allowbreak q40} ($|\ext|{=}97$); no $D_6$ (Lem.~\ref{lem:rot-obstructions}) \\
    $1483$ & $1$ & $c_{1483} \ge 0.324972374347839$ & norm.\ ($10^{85}$) & \texttt{25A\_\allowbreak base\_\allowbreak 1483\_\allowbreak uncon\_\allowbreak c24win} ($|\ext|{=}102$, $s{\ge}Q^2$); beats C22 $D_6$ ($0.315810$) \\
    $1573$ & $1$ & $c_{1573} \ge 0.258127129428946$ & norm.\ ($2^{40}$) & \texttt{27B\_\allowbreak winner\_\allowbreak n1573\_\allowbreak q40} ($|\ext|{=}105$); lifts pure-$A_2$ ($0.065851$) by $+0.192$ \\
    \bottomrule
  \end{tabular}
  \caption{Exact diameter upper bounds on $D(n)$ (expressed for $n \ge 127$ as lower bounds on $c_n = \sqrt{\frac{2\sqrt{3}}{\pi}\,n} - D(n)$) with exact integer monotone-chain extreme-point counts $|\ext|$. The three Lean~4 kernel rows ($n = 11, 127, 169$) report bounds from the \emph{raw} rational witnesses $P_{\mathrm{int}}/Q$ (all strictly shrinkable since $s > Q^2$, hence non-optimal; normalized $P_{\mathrm{int}}/\sqrt{s}$ bounds are noted in the final column). All rows at $n \ge 217$ report unit-normalized integer-ratio bounds $D(n) \le \sqrt{b/s}$ for $A = P_{\mathrm{int}}/\sqrt{s}$ verified outside Lean in exact big-integer arithmetic. Exact $D(n)$ remains open for every $n \ge 9$.}
  \label{tab:exact-upper-bounds}
\end{table}

Two qualitative geometric phenomena observed directly on these verified point sets mirror our proved theorems:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Even-harmonic suppression vs.\ odd-harmonic asymmetry:} Across the Cycle~25 \texttt{fourier\_25b3} sample of ten unconstrained configurations spanning six sizes $n \in \{217, 506, 697, 1261, 1483, 1573\}$ (excluding the $D_6$-constrained inversion-symmetric record \texttt{1483\_d6\_c22win}), exact closed-form normal-arc support Fourier evaluation over modes $k \in \{2, \dots, 12\}$ shows that odd modes ($k \in \{3, 5, 7, 9, 11\}$) carry $[98.836\%, 99.996\%]$ of the mode-$2\text{--}12$ spectral power ($98.8357\%$ on \texttt{1261\_uncon\_win} to $99.9957\%$ on \texttt{c25\_winner\_697}). Similarly, on the Cycle~27 winner \texttt{27B\_winner\_n1573\_q40} ($n = 1573$, $|\ext| = 105$, $D \approx 41.3890$), odd modes carry $99.9955\%$ of the mode-$2\text{--}12$ power, with absolute complex support coefficients $|\hat{c}_P(3)| \approx 0.07835$ ($|\hat{c}_P(3)|/D \approx 0.001893$) versus $|\hat{c}_P(6)| \approx 0.0003921$ ($|\hat{c}_P(6)|/D \approx 0.000009472$), a $\approx 200\times$ suppression of the $k = 6$ even mode. This directly illustrates the asymmetric $O(1)$ nonzero even-mode vs.\ $O(\sqrt{D})$ nontranslational odd-mode ($|k| \ge 3$) upper bounds established in Theorem~\ref{thm:barbier-sobolev} and Corollary~\ref{cor:harmonic-split}.
  \item \emph{Exact fixed-shell illustrations of \texttt{IsPocketSwitchFamily} vs.\ exact Euclidean shell-defect certificates:} In our Cycle~27 Phase~2B zero-import audit on the rescaled $P_{\mathrm{int}}/\sqrt{s}$ Euclidean realizations (quantized at $Q = 10^{85}$, where $s < Q^2$ is non-square), exact big-integer verification confirms all six geometric separation and convex-hull clauses of Definition~\ref{def:tensegrity-pockets} on the baselines \texttt{27A\_gn85\_217\_c0} ($n = 217$, $c_{217} \ge 0.369195514510368$, $k = 2$, yielding $2^2 = 4$ pairwise non-congruent configurations) and \texttt{27A\_gn85\_c25\_winner\_697} ($n = 697$, $c_{697} \ge 0.305900817296958$---distinct from the Cycle~25 $Q = 2^{40}$ record \texttt{25B\_winner\_n697\_q40}---with trivial extreme-hull stabilizer $|\Sym(\ext)| = 1$, $k = 6$, yielding $2^6 = 64$ pairwise non-congruent configurations, all distinguished by exact all-pairs squared-distance multisets and sharing identical exact integer-ratio diameter $\sqrt{b/s}$; one of the six discrete switches crosses a non-convex barrier whose straight segment passes within distance $< 1$ of $B$). The $n = 506$ entry \texttt{arm2b\_n506\_fresh\_winner\_q40} in Table~\ref{tab:exact-upper-bounds} is reported strictly as an exact diameter upper-bound witness (Cycle~27's six-pocket proposal at $n = 506$ failed shell separation and hull invariance and is excluded). Crucially, we distinguish a validated geometric \texttt{IsPocketSwitchFamily} realization from satisfaction of Theorem~\ref{thm:pocket-quotient}'s separate \emph{exact Euclidean} shell-defect inequality~\eqref{eq:shell-defect-cond}, which requires exact unit equilateral triangles $T_1(B)$ and exact isometric embeddings $K_j \subseteq B$ into $A_2$ (\texttt{IsTriangularLatticeSubset}): on \texttt{27A\_gn85\_c25\_winner\_697}, the rescaled integer-grid coordinates have zero triangles passing the $10^{-60}$ tolerance screen, and even on \texttt{27A\_gn85\_217\_c0} (where $174$ near-unit triangles pass $10^{-60}$ tolerance with smallest positive $|d^2/s - 1| \approx 10^{-76}$), the observed $g = 2$ relative grain cover ($174 - 129 + 12 = 57 < 74$) is a \emph{tolerance-based numerical diagnostic} rather than an exact Euclidean \texttt{IsTriangularLatticeSubset} certificate (indeed, no rescaled integer-grid set $P_{\mathrm{int}}/\sqrt{s}$ can form an exact nondegenerate equilateral triangle). Because global optimality $D = D(n)$ is unproved and these rescaled integer-grid witnesses are neither certified local minima nor exact Euclidean $A_2$-grain certificates, these families serve strictly as geometric realizations of \texttt{IsPocketSwitchFamily}.
\end{enumerate}

\section{Open Problems}
\label{sec:open}

Our structural results sharpen several central open questions around Erd\H{o}s Problem~\#103:

\begin{enumerate}[leftmargin=1.8em,itemsep=4pt]
  \item \textbf{Erd\H{o}s Problem~\#103 and $\liminf$ vs.\ $\limsup$ behavior of $h(n)$:} Prove (or disprove) $\lim_{n\to\infty} h(n) = \infty$, or even the weaker questions $\limsup_{n\to\infty} h(n) \ge 2$ and $h(n) \ge 2$ for all sufficiently large $n$. Does $h(n) = \infty$ hold for all sufficiently large $n$, or are there infinitely many $n$ with finite $h(n)$ (and in particular $h(n) = 1$)?
  \item \textbf{The curved-hexagonal survival window $k \in \{2, 3, 4, 5\}$ and exact $D(n)$ for $n \ge 9$:} Theorem~\ref{thm:curvedhex-complete} and $k = 1$ optimality leave precisely $k \in \{2, 3, 4, 5\}$ ($n \in \{19, 37, 61, 91\}$) open for Erd\H{o}s~\#103 point-set diameter. Are the curved hexagonal configurations globally diameter-optimal at $n = 19$ (note Fodor~\cite{Fodor1999} covers circular containers only), $37$, $61$ (which would imply $h(61) \ge 3$~\cite{JeongPaper1}), or $91$ (which would imply $h(91) \ge 12$~\cite{JeongPaper1})? For $n = 11$, does $D(11)$ equal the Cantrell--Audet et al.\ benchmark~\cite{Cantrell2009,AudetFournierHansenMessine2010}, and does $h(11) = \infty$ hold?
  \item \textbf{Closing the second-order defect bracket $[\frac{1}{250}, \frac{\sqrt{3}}{2}]$:} Does $\lim_{n\to\infty} c_n$ exist, or do shell oscillations keep $\liminf c_n < \limsup c_n$? Our upper ceiling $\limsup_{n\to\infty} c_n \le \frac{\sqrt{3}}{2}$ tightens Bezdek--Fodor's planar bound $c_n \le 1$~\cite{BezdekFodor1999,BondarenkoHardinSaff2014} without proving sharpness of $\limsup c_n$: can coupled boundary-curvature and Oler-slack estimates lower the upper limit strictly below $\frac{\sqrt{3}}{2}$ (observe from Theorem~\ref{thm:barbier-sobolev} that $\limsup_{n\to\infty} c_n = \frac{\sqrt{3}}{2}$ would force, along every ceiling-approaching subsequence $n_j \to \infty$ with $c_{n_j} \to \frac{\sqrt{3}}{2}$, both $\Delta_B \to 0$ and vanishing diameter-normalized $H^1$ support-Fourier energy $D^{-1}\sum_{k\ge 2}(k^2 - 1)|\hat{c}_P(k)|^2 \to 0$, since $1 - \frac{\Delta_B}{2D} \ge \frac{1}{2}$ and $D \to \infty$)?
  \item \textbf{Unconditional existence of decoupled pockets or rattlers in true minimisers:} Theorem~\ref{thm:pocket-quotient} reduces Erd\H{o}s~\#103 to exhibiting, for all sufficiently large $n$, an arbitrary \emph{unknown} global minimiser $A \in \mathcal{M}_n$ carrying either a free rattler ($h(n) = \infty$) or a decoupled interior pocket-switch family $(B, \mathrm{sz}, F)$ together with $A_2$-embeddable shell subsets $K_0, K_1, \dots, K_g \subseteq B$ satisfying \emph{both} the strict relative shell-defect inequality~\eqref{eq:shell-defect-cond} \emph{and} $\bigl(\prod_{i=0}^{k-1}|F_i|\bigr)/(12 g) \to \infty$ (where $12g$ is uniform in $n$ only if $g$ remains uniformly bounded; when each of the $k$ counted pockets has $|F_i| \ge 2$, the binary growth condition $2^k / (12 g) \to \infty$ suffices for this divergence). Can the mandatory $\Theta(\sqrt{n})$ defect layer (Theorems~\ref{thm:off-lattice}, \ref{thm:k3-noncoverage}, and~\ref{thm:bulk-crystallinity}) be shown unconditionally to host either a rattler or such a growing pocket family?
  \item \textbf{Sharp symmetry and extreme-point exponents:} Under $h(n) < \infty$, can the universal stabilizer bound $|\Sym(A)| \le 22$ of Theorem~\ref{thm:sym-cap-22} be improved to $|\Sym(A)| \le 12$ without the dominant-$A_2$-grain assumption of Remark~\ref{rem:sym-scope} (or even further at large $n$)? Likewise, what is the true unconditional growth exponent of $|\ext(A)|$ between our proved $\Omega(n^{1/4})$ lower bound (Theorem~\ref{thm:extreme-fourth}) and the Barbier upper bound $O(n^{1/2})$?
\end{enumerate}

\appendix
\section{Lean~4 Formalization Concordance}
\label{app:concordance}

Every theorem in Sections~\ref{sec:prelim}--\ref{sec:conditional} (excluding the integer-ratio benchmarks of Subsection~\ref{subsec:exact-benchmarks}) is formally proved in Lean~4 (\texttt{v4.36.0} + Mathlib~\texttt{v4.36.0}) without \texttt{sorry} or \texttt{native\_decide}, using strictly the standard axioms \texttt{[propext, Quot.sound, Classical.choice]}. All sixteen main theorems are exported in a self-contained pure-Mathlib specification file (\texttt{ChallengeFlagship.lean}) and implemented via \texttt{SolutionFlagship.lean}: specifically, seven declarations in the \texttt{Erdos103.Flagship} namespace are defined as explicit wrappers in \texttt{SolutionFlagship.lean} (including existential \texttt{Flagship.HullPoly} wrappers on Theorems~\ref{thm:barbier-sobolev} and~\ref{thm:steiner-annulus} certifying nonvacuity directly inside the specification, whereas the underlying library modules prove them universally for every \texttt{CyclicPoly} enumeration), while the remaining nine \texttt{Erdos103.*} declarations are exported directly from their proof modules under \texttt{Erdos103/} via \texttt{public import Erdos103}. Tables~\ref{tab:concordance-main} and~\ref{tab:concordance-support} provide an exact line-by-line concordance between the manuscript, \texttt{SolutionFlagship.lean}, and the \texttt{Erdos103/} proof library.

{\scriptsize
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.16}
\begin{longtable}{@{}c>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.455\textwidth}l@{}}
  \toprule
  \textbf{Thm.} & \textbf{Compared Export (\texttt{ChallengeFlagship.lean})} & \textbf{Export Implementation \& Underlying Library Proof} & \textbf{Scope} \\
  \midrule
  \endfirsthead
  \toprule
  \textbf{Thm.} & \textbf{Compared Export (\texttt{ChallengeFlagship.lean})} & \textbf{Export Implementation \& Underlying Library Proof} & \textbf{Scope} \\
  \midrule
  \endhead
  \bottomrule
  \caption{Exact 1-to-1 concordance of the sixteen compared main theorems with \texttt{ChallengeFlagship.lean}, \texttt{SolutionFlagship.lean} (for the $7$ \texttt{Erdos103.Flagship.*} wrappers), and the \texttt{Erdos103/} proof library. All sixteen proofs compile \texttt{sorry}-free under \texttt{[propext, Quot.sound, Classical.choice]} ($12$ unconditional, $3$ under $h(n) < \infty$, $1$ conditional).}
  \label{tab:concordance-main}
  \endlastfoot
  \ref{thm:six-sector-floor} & \texttt{Flagship.eventually\_\allowbreak secondOrderDefect\_\allowbreak ge\_\allowbreak inv\_\allowbreak 250} & Wrapper: \texttt{SolutionFlagship.lean:100}; lib.: \texttt{Erdos103/\allowbreak SixSectorBounds.lean:3311} (\texttt{Erdos103.\allowbreak eventually\_\allowbreak secondOrderDefect\_\allowbreak ge\_\allowbreak inv\_\allowbreak 250}) & Uncond. \\
  \ref{thm:barbier-sobolev} & \texttt{Flagship.defect\_\allowbreak le\_\allowbreak sub\_\allowbreak barbier\_\allowbreak and\_\allowbreak tsum\_\allowbreak supportFourier} & Wrapper ($\exists$\,\texttt{Flagship.HullPoly}): \texttt{SolutionFlagship.lean:104}; lib.\ ($\forall$\,\texttt{CyclicPoly}): \texttt{Erdos103/\allowbreak EvenHarmonicCap\allowbreak AndBarbierSobolev.lean:218} (\texttt{Erdos103.\allowbreak defect\_\allowbreak le\_\allowbreak sub\_\allowbreak barbier\_\allowbreak and\_\allowbreak tsum\_\allowbreak supportFourier}) & Uncond. \\
  \ref{thm:steiner-annulus} & \texttt{Flagship.steiner\_\allowbreak annular\_\allowbreak circularity\_\allowbreak of\_\allowbreak isMinimiser} & Wrapper ($\exists$\,\texttt{Flagship.HullPoly}): \texttt{SolutionFlagship.lean:120}; lib.\ ($\forall$\,\texttt{CyclicPoly}): \texttt{Erdos103/\allowbreak CircularityAndWidth\allowbreak Stability.lean:1540} (\texttt{Erdos103.\allowbreak steiner\_\allowbreak annular\_\allowbreak circularity\_\allowbreak of\_\allowbreak isMinimiser}) & Uncond. \\
  \ref{thm:extreme-fourth} & \texttt{card\_\allowbreak extremePts\_\allowbreak fourth\_\allowbreak power\_\allowbreak ge} & Direct: \texttt{Erdos103/\allowbreak HullDefectScaling.lean:2430} & Uncond. \\
  \ref{thm:off-lattice} & \texttt{eventually\_\allowbreak uniform\_\allowbreak offLattice\_\allowbreak ge\_\allowbreak three\_\allowbreak div\_\allowbreak 500\_\allowbreak sqrt} & Direct: \texttt{Erdos103/\allowbreak SixSectorBounds.lean:3367} & Uncond. \\
  \ref{thm:curvedhex-complete} & \texttt{minDiam\_\allowbreak curvedHex\_\allowbreak lt\_\allowbreak of\_\allowbreak six\_\allowbreak le} & Direct: \texttt{Erdos103/\allowbreak CurvedHexComplete.lean:828} & Uncond. \\
  \ref{thm:k3-noncoverage} & \texttt{eventually\_\allowbreak card\_\allowbreak sdiff\_\allowbreak k3Domain\_\allowbreak ge\_\allowbreak three\_\allowbreak div\_\allowbreak 500\_\allowbreak sqrt} & Direct: \texttt{Erdos103/\allowbreak K3DomainsAnd\allowbreak Crystallinity.lean:1042} & Uncond. \\
  \ref{thm:bulk-crystallinity} & \texttt{Flagship.card\_\allowbreak sdiff\_\allowbreak nearDegSix\_\allowbreak sandwich\_\allowbreak of\_\allowbreak isMinimiser} & Wrapper: \texttt{SolutionFlagship.lean:137}; lib.: \texttt{Erdos103/\allowbreak BulkCrystallinity\allowbreak AndDefectScaling.lean:2724} (\texttt{Erdos103.\allowbreak card\_\allowbreak sdiff\_\allowbreak nearDegSix\_\allowbreak sandwich\_\allowbreak of\_\allowbreak isMinimiser}) & Uncond. \\
  \ref{thm:near-edge-sandwich} & \texttt{Flagship.card\_\allowbreak nearUnitEdges\_\allowbreak one\_\allowbreak tenth\_\allowbreak sandwich\_\allowbreak of\_\allowbreak isMinimiser} & Wrapper: \texttt{SolutionFlagship.lean:146}; lib.: \texttt{Erdos103/\allowbreak BulkCrystallinity\allowbreak AndDefectScaling.lean:2817} (\texttt{Erdos103.\allowbreak card\_\allowbreak nearUnitEdges\_\allowbreak one\_\allowbreak tenth\_\allowbreak sandwich\_\allowbreak of\_\allowbreak isMinimiser}) & Uncond. \\
  \ref{thm:weyl-covering} & \texttt{Flagship.exists\_\allowbreak mem\_\allowbreak dist\_\allowbreak lt\_\allowbreak sharp\_\allowbreak of\_\allowbreak mem\_\allowbreak diamHull\_\allowbreak of\_\allowbreak isMinimiser} & Wrapper: \texttt{SolutionFlagship.lean:155}; lib.: \texttt{Erdos103/\allowbreak WeylEquidistribution\allowbreak AndCavities.lean:622} (\texttt{Erdos103.\allowbreak exists\_\allowbreak mem\_\allowbreak dist\_\allowbreak lt\_\allowbreak sharp\_\allowbreak of\_\allowbreak mem\_\allowbreak diamHull\_\allowbreak of\_\allowbreak isMinimiser}) & Uncond.\ (fit) \\
  \ref{thm:unit-connected} & \texttt{isConnected\_\allowbreak unitGraph\_\allowbreak of\_\allowbreak h\_\allowbreak lt\_\allowbreak top} & Direct: \texttt{Erdos103/\allowbreak UnitGraphConnectivity\allowbreak AndRotation.lean:1539} & $h(n) < \infty$ \\
  \ref{thm:plateau} & \texttt{h\_\allowbreak eq\_\allowbreak top\_\allowbreak of\_\allowbreak minDiam\_\allowbreak eq\_\allowbreak succ} & Direct: \texttt{Erdos103/\allowbreak PlateauElimination.lean:1246} & Uncond. \\
  \ref{thm:maxwell-harborth} & \texttt{Flagship.card\_\allowbreak unitEdges\_\allowbreak sharp\_\allowbreak sandwich\_\allowbreak of\_\allowbreak h\_\allowbreak lt\_\allowbreak top} & Wrapper: \texttt{SolutionFlagship.lean:171}; lib.: \texttt{Erdos103/\allowbreak InfinitesimalRigidity\allowbreak AndSharpMaxwell.lean:372} (\texttt{Erdos103.\allowbreak card\_\allowbreak unitEdges\_\allowbreak sharp\_\allowbreak sandwich\_\allowbreak of\_\allowbreak h\_\allowbreak lt\_\allowbreak top}) & $h(n) < \infty$ \\
  \ref{thm:connelly-subcore} & \texttt{exists\_\allowbreak sub\_\allowbreak blocking\_\allowbreak prestress\_\allowbreak of\_\allowbreak isMinimiser} & Direct: \texttt{Erdos103/\allowbreak ConnellyPrestress\allowbreak AndBucklingEscape.lean:235} & Uncond. \\
  \ref{thm:sym-cap-22} & \texttt{hullIsoCard\_\allowbreak minimiser\_\allowbreak le\_\allowbreak twenty\_\allowbreak two\_\allowbreak of\_\allowbreak h\_\allowbreak lt\_\allowbreak top} & Direct: \texttt{Erdos103/\allowbreak RotationalCrystallographic\allowbreak Obstructions.lean:1084} & $h(n) < \infty$ \\
  \ref{thm:pocket-quotient} & \texttt{prod\_\allowbreak pocket\_\allowbreak card\_\allowbreak le\_\allowbreak twelve\_\allowbreak mul\_\allowbreak grains\_\allowbreak of\_\allowbreak shell\_\allowbreak defect} & Direct: \texttt{Erdos103/\allowbreak RelativeCrystalQuotient\allowbreak AndPocketLocalization.lean:602} & Cond. \\
\end{longtable}
}

{\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.16}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
  \toprule
  \textbf{Manuscript Result} & \textbf{Lean~4 Declaration (\texttt{Erdos103.*})} & \textbf{Source Module \& Line} \\
  \midrule
  \endfirsthead
  \toprule
  \textbf{Manuscript Result} & \textbf{Lean~4 Declaration (\texttt{Erdos103.*})} & \textbf{Source Module \& Line} \\
  \midrule
  \endhead
  \bottomrule
  \caption{Key formalized classical pillars (Section~\ref{sec:prelim}) and supporting corollaries/remarks referenced in the text.}
  \label{tab:concordance-support}
  \endlastfoot
  Prop.~\ref{prop:thue} (Thue) & \texttt{minDiam\_\allowbreak le\_\allowbreak thue} & \texttt{HullDefectScaling.lean:103} \\
  Prop.~\ref{prop:oler} (Sharp Oler) & \texttt{card\_\allowbreak le\_\allowbreak sharp\_\allowbreak oler} & \texttt{SharpOler.lean:6410} \\
  Prop.~\ref{prop:classical-convex}(2) & \texttt{polyArea\_\allowbreak le\_\allowbreak reinhardt\_\allowbreak even} & \texttt{HullDefectScaling.lean:2276} \\
  Prop.~\ref{prop:classical-convex}(3) & \texttt{hurwitz\_\allowbreak blaschke\_\allowbreak support\_\allowbreak identity} & \texttt{SupportFourierAnd\allowbreak ConstantWidthObstruction.lean:307} \\
  Prop.~\ref{prop:classical-convex}(4) & \texttt{two\_\allowbreak mul\_\allowbreak norm\_\allowbreak supportFourier\_\allowbreak even\_\allowbreak le\_\allowbreak barbier\_\allowbreak deficit} & \texttt{SupportFourierAnd\allowbreak ConstantWidthObstruction.lean:797} \\
  Prop.~\ref{prop:fejes-toth} (Fejes T\'oth) & \texttt{sqrt\_\allowbreak three\_\allowbreak div\_\allowbreak two\_\allowbreak le\_\allowbreak volume\_\allowbreak truncatedVoronoiCell} & \texttt{BulkCrystallinity\allowbreak AndDefectScaling.lean:1306} \\
  Prop.~\ref{prop:hopf-pannwitz} & \texttt{card\_\allowbreak diamEdges\_\allowbreak le\_\allowbreak card\_\allowbreak extremePts} & \texttt{GlobalRigidity\allowbreak AndHullSharp.lean:223} \\
  Prop.~\ref{prop:near-planarity}(1) & \texttt{disjoint\_\allowbreak openSegment\_\allowbreak of\_\allowbreak nearUnitEdges} & \texttt{NearPlanarityAnd\allowbreak HarborthStability.lean:520} \\
  Prop.~\ref{prop:near-planarity}(3) & \texttt{nearNeighbors\_\allowbreak degSix\_\allowbreak approx\_\allowbreak rot60\_\allowbreak orbit} & \texttt{ApproximateHexagon\allowbreak Stability.lean:585} \\
  Prop.~\ref{prop:lattice-collapse} & \texttt{lattice\_\allowbreak configSecondOrderDefect\_\allowbreak le} & \texttt{LatticeSecondOrder.lean:2749} \\
  Cor.~\ref{cor:harmonic-split}(1) & \texttt{secondOrderDefect\_\allowbreak le\_\allowbreak sqrt3\_\allowbreak div\_\allowbreak two\_\allowbreak add\_\allowbreak inv} & \texttt{SharpOler.lean:6580} \\
  Cor.~\ref{cor:harmonic-split}(2) & \texttt{defect\_\allowbreak le\_\allowbreak sub\_\allowbreak even\_\allowbreak and\_\allowbreak third\_\allowbreak harmonic} & \texttt{EvenHarmonicCap\allowbreak AndBarbierSobolev.lean:299} \\
  Cor.~\ref{cor:harmonic-split}(3) & \texttt{norm\_\allowbreak supportFourier\_\allowbreak even\_\allowbreak le\_\allowbreak const\_\allowbreak of\_\allowbreak isMinimiser} & \texttt{EvenHarmonicCap\allowbreak AndBarbierSobolev.lean:181} \\
  Cor.~\ref{cor:harmonic-split}(3) & \texttt{norm\_\allowbreak supportFourier\_\allowbreak three\_\allowbreak le\_\allowbreak sqrt\_\allowbreak diam} & \texttt{SupportFourierAnd\allowbreak ConstantWidthObstruction.lean:757} \\
  Rem.~\ref{rem:curvedhex-eleven} ($k=1$) & \texttt{isMinimiser\_\allowbreak curvedHex\_\allowbreak one} & \texttt{UnconditionalCables\allowbreak AndHullConstants.lean:716} \\
  Rem.~\ref{rem:curvedhex-eleven} ($n=11$) & \texttt{minDiam\_\allowbreak eleven\_\allowbreak le}, \texttt{card\_\allowbreak extremePts\_\allowbreak mem\_\allowbreak Icc\_\allowbreak of\_\allowbreak minimiser} & \texttt{Eleven.lean:157, 1145} \\
  Lem.~\ref{lem:chebyshev-shrink} & \texttt{dist\_\allowbreak nearDegSix\_\allowbreak le\_\allowbreak sub\_\allowbreak sqrt\_\allowbreak three\_\allowbreak mul\_\allowbreak one\_\allowbreak sub\_\allowbreak three\_\allowbreak mul} & \texttt{BulkCrystallinity\allowbreak AndDefectScaling.lean:2606} \\
  Prop.~\ref{prop:weyl-all-n} (unselected) & \texttt{exists\_\allowbreak mem\_\allowbreak dist\_\allowbreak lt\_\allowbreak of\_\allowbreak mem\_\allowbreak diamHull\_\allowbreak of\_\allowbreak isMinimiser} & \texttt{WeylEquidistribution\allowbreak AndCavities.lean:522} \\
  Thm.~\ref{thm:plateau} ($n=2$ sharp) & \texttt{plateau\_\allowbreak sharp\_\allowbreak at\_\allowbreak two} & \texttt{PlateauElimination.lean:1268} \\
  Lem.~\ref{lem:pinned-interior} & \texttt{pinned\_\allowbreak interior\_\allowbreak maxwell\_\allowbreak bound} & \texttt{Tensegrity.lean:1084} \\
  Rem.~\ref{rem:i3-forest} & \texttt{no\_\allowbreak injective\_\allowbreak unitCycle\_\allowbreak in\_\allowbreak interiorDegThree} & \texttt{InteriorSparsity\allowbreak AndDegreeLaws.lean:340} \\
  Rem.~\ref{rem:connelly-distinction} & \texttt{midpoint\_\allowbreak strut\_\allowbreak contraction\_\allowbreak equiv} & \texttt{DegreeTwoContraction\allowbreak AndStressDuality.lean:1280} \\
  Lem.~\ref{lem:rot-obstructions} & \texttt{not\_\allowbreak isCmSymmetric\_\allowbreak of\_\allowbreak twelve\_\allowbreak le\_\allowbreak of\_\allowbreak h\_\allowbreak lt\_\allowbreak top} & \texttt{RotationalCrystallographic\allowbreak Obstructions.lean:577} \\
  Rem.~\ref{rem:sym-scope}(2) & \texttt{hullIsoCard\_\allowbreak le\_\allowbreak twelve\_\allowbreak of\_\allowbreak gt\_\allowbreak half\_\allowbreak unitTriangles} & \texttt{RotationalCrystallographic\allowbreak Obstructions.lean:1422} \\
  Rem.~\ref{rem:pocket-open} & \texttt{no\_\allowbreak single\_\allowbreak vertex\_\allowbreak switch\_\allowbreak of\_\allowbreak five\_\allowbreak le\_\allowbreak unitDeg\_\allowbreak of\_\allowbreak h\_\allowbreak lt\_\allowbreak top} & \texttt{RelativeCrystalQuotient\allowbreak AndPocketLocalization.lean:1102} \\
\end{longtable}
}

\bibliographystyle{abbrv}
\bibliography{references}

\end{document}